\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor}
\usepackage[margin=1.03in]{geometry}

\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{theorem}[lemma]{Theorem}
\newcommand{\F}{\mathbb F}
\newcommand{\NEXP}{\mathrm{NEXP}}
\newcommand{\TC}{\mathrm{TC}^{0}_{\mathrm{nu}}}
\newcommand{\NCone}{\mathrm{NC}^{1}_{\mathrm{nu}}}

\newcommand{\poly}{\operatorname{poly}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\allowdisplaybreaks[2]
\title{\(\NEXP\not\subseteq\TC\)\\
\(\mathrm{NSUBEXP}\not\subseteq\NCone\)}

\author{{Shiva Kintali}\footnote{Email: \texttt{shiva.kintali@gmail.com}\ \ \ \ \ Homepage: \href{https://shivakintali.github.io/}{\nolinkurl{shivakintali.github.io}}  }}

\date{December 27, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that $\mathrm{NEXP} \not\subseteq \mathrm{TC}^0_{nu}$, where $\mathrm{TC}^0_{nu}$ is the class of nonuniform polynomial-size constant-depth majority circuits. Our main ingredient is a deterministic algorithm that counts the satisfying assignments of an $n$-input circuit in $2^{n-\lfloor\sqrt n\rfloor}\operatorname{poly}(n)$ time. The bound holds for these majority circuits and for polynomial-size bounded-fan-in circuits of logarithmic depth. A number-on-the-forehead protocol expresses the circuit output as a sum of products of local checks. Ranked subset convolution and a recursive correction evaluate the sum. An easy-witness argument converts the resulting SAT algorithm into a nondeterministic speedup that contradicts a time hierarchy proved by delayed diagonalization.

We then extend our argument to prove $\mathrm{NSUBEXP} \not\subseteq \mathrm{NC}^1_{nu}$, where $\mathrm{NC}^1_{nu}$ consists of nonuniform polynomial-size bounded-fan-in circuits of logarithmic depth. A computable cutoff lets the SAT algorithm handle growing size and depth parameters. We adapt the witness construction and diagonalization to the resulting subexponential time bound.
\end{abstract}

\noindent {\bf Use of AI}: The author used Codex to prove structural properties and impossibility results. Several GPT models including GPT 5.5, GPT 5.6 Sol, GPT 6 Astra, GPT 6.2 Astra, and GPT 6.3 Astra made progress and contributed positive and negative results in the last 6 months.

\section*{Introduction}
\pdfbookmark[1]{Introduction}{nt1-introduction}

A nonuniform circuit family has a separate circuit for each input
length. We consider two classes of polynomial-size circuits.
The class \(\TC\) uses constant-depth circuits with unbounded-fan-in
majority, AND, and OR gates, together with negation and constants.
The class \(\NCone\) uses circuits of depth \(O(\log n)\) with
gates of fan-in at most two. The subscript \(\mathrm{nu}\) denotes
nonuniformity. To place a language outside either class, one must show
that for every fixed choice of the allowed size and depth bounds there
are arbitrarily large lengths at which no circuit within those bounds
computes the language on all inputs of that length. Finitely many
exceptional lengths can be handled by enlarging a family's fixed bounds.
The majority basis also supports arithmetic operations including
division and iterated multiplication under uniformity
requirements~\cite{hesse-allender-barrington}. Formula balancing
and unfolding identify \(\NCone\) with polynomial-size bounded-fan-in
Boolean formulas, and Barrington's theorem identifies it with
polynomial-length width-five branching programs.
A language outside \(\NCone\) therefore has neither
representation~\cite{bonet-buss,barrington}.

\newpage

We prove
\[
\NEXP\not\subseteq\TC
\qquad\text{and}\qquad
\mathrm{NSUBEXP}\not\subseteq\NCone.
\]
The first statement is Theorem~\ref{thm:main-exponential} and the
second is Theorem~\ref{thm:main-subexponential}.
Here \(\NEXP\) is the union of \(\operatorname{NTIME}(2^{n^a})\)
over positive integers \(a\), and \(\mathrm{NSUBEXP}\) is the
intersection of \(\operatorname{NTIME}(2^{n^\varepsilon})\) over all
fixed \(\varepsilon>0\). The machine may depend on \(\varepsilon\).

\begin{samepage}
Both separations use the same counting algorithm.
For any fixed positive integers \(A,B\), it counts the satisfying
assignments of a circuit on \(n\ge2\) inputs with fan-in at most two, size at
most \((n+1)^A\) and depth at most \(B\lceil\log n\rceil\) in time
\(2^{n-\lfloor\sqrt n\rfloor}\poly(n)\) on a fixed number of
tapes. Polynomial-size constant-depth majority circuits reduce to
this model while keeping the same \(n\) inputs
(Theorem~\ref{thm:circuit-sat}).
The saving over exhaustive search lets the proof check a
succinct description of an accepting computation within the
time budget needed for diagonalization.\par
\end{samepage}

\subsection*{Earlier lower bounds and circuit analysis}

Classical restriction and algebraic methods established strong
lower bounds for bounded-depth Boolean and prime-modulus circuits,
including Smolensky's exponential lower bounds~\cite{smolensky}.
For formulas, H\aa stad's shrinkage theorem yielded a near-cubic
De Morgan formula lower bound for an explicit function
\cite{hastad-shrinkage}. Such bounds exclude specified size ranges.
A separation from \(\NCone\) requires excluding polynomial-size
formulas with every fixed size exponent.

Williams developed the algorithmic connection between faster
circuit analysis and superpolynomial lower bounds and used it
to separate \(\NEXP\) from nonuniform
\(\mathrm{ACC}^0\)~\cite{williams-search,williams-acc}.
An \(\mathrm{ACC}^0\) family uses polynomial-size constant-depth
circuits with unbounded-fan-in AND, OR, and modular counting
gates, together with negation. The modulus is fixed across
input lengths. Beigel and Tarui gave a
structural theorem for \(\mathrm{ACC}^0\)~\cite{beigel-tarui}.
Williams extended exact counting to circuits with an
\(\mathrm{ACC}^0\) circuit over a bottom layer of linear
threshold gates~\cite{williams-threshold}.
Vyas and Williams obtained lower bounds for circuit classes
with an additional sparse symmetric output gate~\cite{vyas-williams}.

Chen and Williams developed connections using probabilistically
checkable proofs of proximity~\cite{chen-williams-pcp}.
Chen and Ren obtained strong average-case lower bounds, and
Chen, Lyu, and Williams obtained almost-everywhere lower bounds
\cite{chen-ren,chen-lyu-williams}.

For threshold circuits, Kane and Williams obtained gate and
wire lower bounds for restricted depths~\cite{kane-williams}.
Alman, Chan, and Williams used polynomial representations to
obtain faster satisfiability algorithms and lower bounds for
classes with restricted arrangements or numbers of threshold
gates~\cite{alman-chan-williams}. Tell and Chen--Tell identified
quantified derandomization tasks for sparse threshold circuits
with consequences for larger circuit classes~\cite{tell,chen-tell}.
Chen, Tal, and Wang used a faster acceptance-probability
algorithm to obtain a superquadratic gate lower bound for
depth-two linear threshold circuits for a language in
\(\mathrm{E}^{\mathrm{NP}}\)~\cite{chen-tal-wang}.
Here \(\mathrm{E}^{\mathrm{NP}}\) is deterministic
single-exponential time with an \(\mathrm{NP}\) oracle.
Ren and Williams obtained near-maximum general circuit lower
bounds with a promise-\(\mathrm{MA}\) oracle and one bit of
advice~\cite{ren-williams}. The separations here concern
worst-case exact computation for the oracle-free, advice-free
language classes defined in Sections~\ref{sec:conventions} and~\ref{sec:nsubexp}.

Faster satisfiability algorithms for Boolean formulas include
Santhanam's algorithms for linear-size formulas and the work of
Seto and Tamaki over the full binary basis~\cite{santhanam,seto-tamaki}.
Impagliazzo, Matthews, and Paturi obtained faster zero-error
randomized satisfiability and exact counting for \(\mathrm{AC}^0\)
by partitioning inputs into restrictions
\cite{impagliazzo-matthews-paturi}. Santhanam and Williams
related stronger algorithms for quantified satisfiability to
lower bounds against logarithmic-depth circuits
\cite{santhanam-williams}. Bathie and Williams showed how faster
exact counting for subcubic De Morgan formulas would yield
stronger depth lower bounds~\cite{bathie-williams}. In our
argument the counting input can have any fixed polynomial size.
Bounded fan-in and logarithmic depth allow us to group the
circuit into a tree of wide truth-table gates.

\subsection*{Communication and proof verification}

Chandra, Furst, and Lipton introduced the multiparty
number-on-the-forehead model~\cite{chandra-furst-lipton}.
H\aa stad and Goldmann used multiparty protocols to study
small-depth threshold circuits~\cite{hastad-goldmann}.
In our construction, every factor in the transcript identity is a
Boolean check that omits one block of the assignment. Summing
products of these checks over proposed transcripts is an integer
identity for the circuit output. The counting algorithm evaluates
the corresponding table sum over a residue ring using ranked
subset convolution, due to
Bj\"orklund, Husfeldt, Kaski, and Koivisto~\cite{subset-convolution},
and a recursive subtraction. The protocol uses an identity on
disjoint matchings. Its proof constructs the coefficients by filling
cycles in a colored matching complex, related to the chessboard
and matching complexes studied in~\cite{matching-complexes}.

The transfer from a fast counting algorithm uses the easy-witness
method of Impagliazzo, Kabanets, and Wigderson
\cite{impagliazzo-kabanets-wigderson}. Murray and Williams
extended the easy-witness approach to smaller nondeterministic
time classes~\cite{murray-williams}. We use polynomial-space
interactive verification in the tradition of Shamir~\cite{shamir}
and test the randomized verifier by combining low-degree
reconstruction with a set-design generator
\cite{sudan-trevisan-vadhan,nisan-wigderson}. A rearrangeable
permutation network certifies the reordering of the trace
records~\cite{benes}. Delayed diagonalization then supplies
the time-hierarchy contradiction~\cite{seiferas-fischer-meyer}.
The subexponential argument needs a computable cutoff for the
SAT algorithm as the bounds on circuit size and depth increase
with the input length.

\subsection*{Proof strategy}

\paragraph{A product of local checks.}
Group the logarithmic-depth circuit into a constant-height tree whose
gates are given by truth tables. Partition the input into private
blocks \(x_1,\ldots,x_T\), a public block \(z\), and a short
public remainder. Player \(i\) sees the public bits and every
private block except \(x_i\). The referee identity and the disjoint
matching identity let players propagate XOR shares of gate values up
the tree. For each fixed input, the deterministic schedule has
exactly one transcript that passes every message check. One
additional check requires the published root shares to XOR to one.
Thus the sum of the products of local checks is one on an accepting
input and zero on a rejecting input
(Lemma~\ref{lem:transcript}).

\paragraph{Exact counting with a shared index.}
Fix an assignment to the short remainder and combine the public
block \(z\) and the proposed transcript \(\pi\) into the shared
summation index \(\lambda=(z,\pi)\). Each local-check table omits
one private block. The summation algorithm pairs the blocks and
combines their factors by ranked subset convolution. At each pairing
step, a selector specifies how to interleave the suffix bits in a
pair. For an admissible output selector, every contribution to the
convolution uses the same \(\lambda\) in both factors. A recursive
correction subtracts contributions in which the two factors use
different selectors (Lemma~\ref{lem:sum}).
By the transcript identity, each subtotal counts the choices of
\(z\) that make the circuit accept at the fixed private and remainder
assignment. Summing over the \(\lfloor\sqrt n\rfloor\) bits of \(z\)
in bulk leaves \(2^{n-\lfloor\sqrt n\rfloor}\) subtotals.
The omitted blocks save time when tabulating the checks. The total
work of the summation is the number of subtotals times a polynomial
in \(n\) on a fixed number of tapes. The modulus exceeds the largest
possible subtotal. Taking the least nonnegative representative of
each output residue and adding these integers gives the exact count.

\paragraph{From faster SAT to the separations.}
For the first separation, assume \(\NEXP\subseteq\TC\).
The bounded-fan-in simulation gives
\(\NEXP\subseteq\mathrm P/\mathrm{poly}\), so on each yes-input
the witness lemma gives a polynomial-size circuit that returns any
requested bit of an accepting computation's trace certificate.
If no polynomial witness bound existed, then at arbitrarily large
lengths one could choose a yes-instance whose accepting witness tables
all exceed a prescribed polynomial circuit bound. A nondeterministic
machine could guess and verify such a table and use it to test a
randomized proof for a polynomial-space language. Fixing the machine
and the chosen instance in the circuits for a universal nondeterministic
language would then give circuits for the polynomial-space language at
those lengths. The proof chooses that language to require larger
circuits than these restrictions can supply.

The speedup guesses this circuit and a helper circuit that reports
gate values for the local trace test. A test index specifies which
local constraint of the certificate to check.
Using the guesses, build a circuit whose satisfying assignments
are indices that expose a failed trace test or an inconsistent
helper value. If that circuit is unsatisfiable, the helper is
correct at every index and all trace tests pass. Evaluating the
gate-value query is a polynomial-time task, so the same circuit
assumption supplies a correct helper with the required depth on
yes-inputs. The trace horizon is \(2^{n+O(1)}\), and the local test
index has only \(n+O(\log n)\) bits. The SAT saving absorbs this
index overhead. Thus every language in \(\operatorname{NTIME}(2^n)\)
would have a binary-branching decider running within
\(2^{n-\lfloor n^{1/3}\rfloor}\) steps on every branch for all
sufficiently large \(n\), with a common tape count and alphabet.
Delayed diagonalization gives a language in \(\operatorname{NTIME}(2^n)\)
with no decider in that model meeting the improved time bound
(Section~\ref{sec:transfer}). On a long interval of unary input lengths,
agreement with the diagonal machine would force a candidate decider to
give the same answer at consecutive lengths. At the far endpoint, the
diagonal machine has enough time to enumerate all branches of the
candidate's capped computation at the first length and return its
opposite answer. Agreement would force the two endpoint answers to
be both equal and opposite.

For the second separation, assume
\(\mathrm{NSUBEXP}\subseteq\NCone\) and use the same local
trace tests and helper checks. The SAT algorithm has a computable
input-width cutoff \(H(k)\) for the promised size and depth bounds
at each parameter \(k\). These cutoffs govern how quickly \(k\) can
grow with the input length while SAT still has a guaranteed saving.
They also determine a clock \(2^{a(n)}\), where \(a(n)=n^{o(1)}\).
Padding the honest strategy queries puts their language in
\(\mathrm{NSUBEXP}\), so the new circuit assumption supplies the
strategy circuits needed in the proof of the witness lemma. At this
clock the speedup gives a bound of \(2^{a(n)-\lfloor a(n)^{1/4}\rfloor}\)
on every branch for all sufficiently large \(n\). Delayed
diagonalization constructs a language in
\(\operatorname{NTIME}(2^{a(n)})\) and excludes deciders in the common
machine model with the faster bound (Section~\ref{sec:nsubexp}).

\subsection*{Organization}

Section~\ref{sec:conventions} states the \(\NEXP\) separation and
fixes the computational models. Section~\ref{sec:referee} proves
the referee identity. Section~\ref{sec:transcript} constructs the
transcript checks, and Section~\ref{sec:matching} proves the matching
identity used in the construction. Section~\ref{sec:summation} gives
the table-summation algorithm, and Section~\ref{sec:sat} proves the
exact counting and SAT bounds. Section~\ref{sec:witness} proves the
accepting-witness lemma, and Section~\ref{sec:transfer} completes the
\(\NEXP\) separation. Section~\ref{sec:nsubexp} states and proves
the \(\mathrm{NSUBEXP}\) separation using the effective SAT cutoff,
the adapted witness construction, and the subexponential speedup.

\section{The \texorpdfstring{\(\NEXP\) versus \(\TC\)}{NEXP versus nonuniform TC0}
separation}\label{sec:conventions}

\begin{samepage}
\paragraph{Time classes.}
For a time bound \(t\), a language belongs to
\(\operatorname{NTIME}(t(n))\) if it is decided by a nondeterministic
multitape Turing machine that runs in \(O(t(n))\) steps on every branch
on inputs of length \(n\). The constant in this bound may depend on the
machine. The machine accepts an input exactly when some branch accepts,
and it halts on all branches at every input length. Its number of
tapes and its tape alphabet are fixed for that machine. We use the
ordinary model without oracles or nonuniform advice and define
\[
\NEXP=\bigcup_{a\in\mathbb Z_{\ge1}}\operatorname{NTIME}(2^{n^a}).
\]
\par
\end{samepage}

\paragraph{Circuit classes.}
A nonuniform family for a language \(L\subseteq\{0,1\}^*\) consists of
one \(n\)-input Boolean circuit \(C_n\) for each \(n\), with
\(C_n(x)=1\) exactly when \(x\in L\) on inputs of length \(n\). The
circuits may be chosen independently at each length. A circuit has
input nodes and gates joined by directed wires with no directed cycles.
One node is designated as the output. The fan-in of a gate is its
number of incoming wires. Size counts gates and wires, including each
wire when several have the same endpoints. Depth is the maximum number
of gates along a directed path from an input or a constant to the
output. A circuit whose output is an input has depth zero.

We write \(\TC\) for the nonuniform class of polynomial-size,
constant-depth circuits over unbounded-fan-in majority, AND,
and OR, together with negation and constants. For \(d\ge1\), a
majority gate on \(d\) incoming wires outputs one exactly when at least
\(\lceil d/2\rceil\) wire values are one. Thus a tie at even fan-in
outputs one. Negation is unary. An AND or OR gate with no inputs can
be treated as the constant one or zero, respectively.

\begin{theorem}\label{thm:main-exponential}
\(\NEXP\not\subseteq\TC\).
\end{theorem}

The theorem asserts that a single language in \(\NEXP\) escapes every
fixed polynomial size bound and constant depth bound. More precisely,
for each fixed pair of positive integers \(A,H\), there are
arbitrarily large lengths \(n\) at which no circuit over this basis
of size at most \((n+1)^A\) and depth at most \(H\) decides the
language on all \(n\)-bit inputs. If some pair of bounds worked at
every sufficiently large length, the finitely many smaller truth
tables could be implemented by circuits and included by enlarging
the bounds. Section~\ref{sec:transfer} proves the theorem by combining
the nondeterministic speedup with delayed diagonalization.

The counting and witness arguments also use two bounded-fan-in models.
Write \(\mathrm P/\mathrm{poly}\) for languages with polynomial-size
nonuniform circuits over binary AND, binary OR, and unary NOT with
constants and unrestricted depth. Write \(\NCone\) for the class of
languages with polynomial-size nonuniform circuits of fan-in at most
two and depth \(O(\log n)\). For a two-input gate, write one conjunction
of literals for each of the at most four assignments on which it
outputs one, and take their disjunction. This implements the gate
over the binary basis using a constant number of gates and wires and
constant depth. Constant and unary gates also have constant-size
implementations. Thus the choice between arbitrary gates of fan-in at
most two and the stated binary basis changes size and depth by at most
constant factors. In particular, \(\NCone\subseteq\mathrm P/\mathrm{poly}\).
Section~\ref{sec:sat} proves \(\TC\subseteq\NCone\) by replacing
unbounded-fan-in gates with bounded-fan-in circuits.

In the binary AND, OR, and NOT basis, fixing input bits gives a
circuit on the remaining inputs of size at most the original size
or one, whichever is larger. Process the gates in topological
order and substitute the fixed values. A gate with a constant
argument either becomes constant or can be replaced by its
remaining input. When bypassing a gate, redirect each of its
outgoing wires to start at that input. This preserves the count
of those wires and removes the bypassed gate and its incoming wires.
If the entire output becomes constant, one constant gate suffices.

\paragraph{Algebraic conventions.}
All logarithms are to base two unless a different base is indicated.
Write \([m]=\{1,\ldots,m\}\) for a positive integer \(m\), and set
\([0]=\varnothing\). In the communication argument, bit sums are XORs
and bit products are ANDs. These are the operations of \(\F_2\), in
which every bit satisfies \(b^2=b\). The transcript identity sums products
of Boolean checks over the integers. The counting algorithm evaluates its
table sums in the residue ring \(\mathbb Z/M\mathbb Z\) for a specified
integer modulus \(M\ge2\).

\begin{samepage}
\begin{lemma}[Finite fields]\label{lem:field-construction}
Let \(K\) be a finite field of size \(q\), with arithmetic available
on its elements indexed by \(0,\ldots,q-1\). For every positive
integer \(r\), there is a monic irreducible polynomial \(P\in K[X]\)
of degree \(r\). A deterministic search finds such a \(P\) using
\(q^{O(r)}\) operations in \(K\), with enumeration and indexing overhead
polynomial in \(q^r\). The quotient \(K[X]/(P)\) is a degree-\(r\)
extension with basis \(1,\bar X,\ldots,\bar X^{r-1}\) over \(K\), where
\(\bar X\) denotes the residue class of \(X\). Starting from \(\F_2\),
the fields and successive pairs of fields used below can be constructed
in time polynomial in the number of elements of the largest field.
\end{lemma}
\end{samepage}

\begin{proof}
\textit{A field with \(q^r\) elements.}
A nonzero polynomial of degree \(d\) has at most \(d\) distinct roots.
In fact, at a root \(a\) one can divide out \(X-a\), and every other
root is still a root of the quotient. Repeating this argument gives
the bound. We also use the fact that every element \(x\) of a field
of size \(Q\) satisfies \(x^Q=x\). For \(x\ne0\), multiplication by
\(x\) permutes the \(Q-1\) nonzero elements. Multiplying their images
and cancelling their original product gives \(x^{Q-1}=1\), and hence
\(x^Q=x\). For \(x=0\), the equality \(x^Q=x\) holds directly.

Let \(p\) be the characteristic of \(K\), the additive order of
\(1\). This order is finite because \(K\) is finite, and it is prime
because a nontrivial factorization of \(p\) would give two nonzero
elements whose product is zero. Thus \(K\) is a vector space over
its prime subfield of size \(p\), so \(q\) is a power of \(p\).
Consider the polynomial \(X^{q^r}-X\). To obtain a field in which it
splits, repeatedly choose an irreducible factor of the remaining
polynomial, adjoin a root by taking the quotient by that factor, and
divide out the resulting linear factor. Each quotient by an
irreducible polynomial is a field. Every nonzero remainder has
smaller degree than the irreducible polynomial and is coprime to it.
The Euclidean algorithm writes \(1\) as a linear combination of
the two polynomials, which gives the remainder's inverse in the
quotient.

Let \(E\) be the set of roots in the resulting field. The derivative
of \(X^{q^r}-X\) is \(-1\) in characteristic \(p\). A repeated root
would also be a root of the derivative, so there are exactly \(q^r\)
distinct roots. The map \(x\mapsto x^{q^r}\) preserves addition and
multiplication by iteration of \((x+y)^p=x^p+y^p\) and
\((xy)^p=x^py^p\). Its fixed points contain \(0,1\) and are closed
under addition, additive inverses, multiplication, and inverses of
nonzero elements. Thus \(E\) is a field. Iterating \(x^q=x\) on \(K\)
shows that \(E\) contains \(K\). Since a \(K\)-vector space of
dimension \([E:K]\) has \(q^{[E:K]}\) elements, \([E:K]=r\).

\smallskip\noindent\textit{An irreducible polynomial of degree \(r\).}
For \(x\in E\), let \(d=[K(x):K]\). A basis of \(E\) over \(K(x)\)
multiplied by a basis of \(K(x)\) over \(K\) gives a basis of \(E\)
over \(K\). Indeed, expanding successively in the two bases gives a
unique expansion in their pairwise products. Thus \(d\) divides \(r\).
If \(d<r\), then \(d\le\lfloor r/2\rfloor\). In that case \(K(x)\)
has \(q^d\) elements, so \(x\) is a root of \(X^{q^d}-X\).
For \(r\ge2\), the root bound and the geometric sum give
\[
\sum_{d=1}^{\lfloor r/2\rfloor}q^d
=\frac{q^{\lfloor r/2\rfloor+1}-q}{q-1}<q^r,
\]
using \(q\ge2\) and \(\lfloor r/2\rfloor+1\le r\). Therefore some
\(x\in E\) lies outside the union of these root sets and satisfies
\([K(x):K]=r\).

Choose a monic polynomial \(P\) of least positive degree with
\(P(x)=0\), which exists since \(x^{q^r}=x\). If \(P\) factored
into two polynomials of smaller positive degree, one factor would
vanish at \(x\). Rescaling that factor to be monic would contradict
minimality. A nonzero remainder of smaller degree cannot vanish at
\(x\). Thus division by \(P\) shows
that a polynomial vanishes at \(x\) exactly when it is a multiple of
\(P\).
Hence evaluation at \(x\) identifies the field \(K[X]/(P)\) with
its image, which equals \(K(x)\) because it is a field containing
\(K\) and \(x\) and consists of polynomials in \(x\). In the quotient,
division gives a unique representative of degree less than \(\deg P\).
Therefore its dimension over \(K\) is \(\deg P\), so \(\deg P=r\).
For \(r=1\), one may take any monic linear polynomial and use the
same quotient representation.

\smallskip\noindent\textit{Search and arithmetic.}
Enumerate the \(q^r\) monic degree-\(r\) candidates by their \(r\)
coefficients below the leading term. For each candidate, test
divisibility by every monic polynomial of degrees \(1\) through
\(\lfloor r/2\rfloor\). If a candidate is reducible, the smaller
factor in a factorization into two nonconstant polynomials can be
made monic and has degree at most \(\lfloor r/2\rfloor\). Conversely,
each successful divisibility test supplies a proper factor. Return
the first candidate that passes all tests. Existence guarantees
termination, and for \(r=1\) the list of divisibility tests is empty.
Each division takes \(\poly(r)\) field operations. The number of
potential divisors per candidate is \(\sum_{j=1}^{\lfloor r/2\rfloor}q^j\),
so the total number of field operations is \(q^{O(r)}\). The
enumerations use tuples of \(r\) or fewer element indices and can
be implemented by counters in base \(q\).

Represent a quotient element by the \(r\) coefficients of its unique
remainder. Addition is coordinatewise, multiplication forms the
polynomial product and reduces it modulo \(P\), and inversion of a
nonzero element can be done by testing the \(q^r-1\) nonzero
coefficient vectors. The vectors supply an indexing of the extension,
and the embedding of \(K\) uses constant polynomials. If operations in
\(K\) take time polynomial in \(q\), both the search and quotient
arithmetic take time polynomial in \(q^r\). The later applications
start from \(\F_2\) and use at most two successive extensions, so
applying these bounds at each step gives the asserted polynomial
time in the number of elements of the largest field.
\end{proof}

\paragraph{Example of a four-element field.}
Over \(\F_2\), the polynomial \(X^2+X+1\) takes the value one at
both zero and one. Any reducible quadratic over a field has a linear
factor, so these two evaluations rule out reducibility. In the quotient,
write \(\omega\) for the residue of \(X\). The equation
\(\omega^2+\omega+1=0\) gives \(\omega^2=\omega+1\) in characteristic
two. The basis \(1,\omega\) gives each element a unique form
\(a+b\omega\) with \(a,b\in\F_2\), so the four elements are
\(0,1,\omega,1+\omega\). For example,
\[
\omega(1+\omega)=\omega+\omega^2=\omega+(\omega+1)=1.
\]
Thus \(\omega\) and \(1+\omega\) are inverses. The same basis
represents a pair of bits \((a,b)\) by one field element
\(a+b\omega\), with both bits recovered as its unique coefficients.
Section~\ref{sec:transcript} uses the same basis argument to pack
tuples of polynomial coefficients over a base field into elements
of an extension field.

\section{The referee identity}\label{sec:referee}

The referee identity \eqref{eq:referee} decomposes a Boolean function
into an XOR of terms, one computable from each recipient's view.
We first build bilinear maps whose masked outputs let the recipients
rewrite certain monomials as visible terms and errors. We then show
how to reduce the degree of the errors until all terms can be assigned
to recipients. Section~\ref{sec:transcript} uses the identity after
substituting functions for the formal input bits.

For a tuple \(z\) of bits or bit-valued functions on a common domain,
let \([z]\) consist of the functions \(f(z)\) as \(f\) ranges over
Boolean functions on tuples of that length. Thus two inputs with the
same tuple \(z\) give the same value to every function in \([z]\).
It is an \(\F_2\)-vector space closed under products. Write
\(z^S=\prod_{i\in S}z_i\), including \(z^\varnothing=1\).
For independent bits, the square-free monomials \(z^S\) form a
basis. If \(c_S\) is the coefficient of \(z^S\), the value at the
indicator vector of \(U\) is \(\sum_{S\subseteq U}c_S\). Solving for
\(c_U\) in increasing order of \(|U|\) determines the coefficients
uniquely and gives the required value at every input.
When taking degree in one tuple of independent bits, we use this
expansion in that tuple and allow arbitrary functions of the other
bits as coefficients.

\subsection{Bilinear maps that expose products}
Fix a bilinear map \(A\) on independent bit tuples \(x,y\), and let
\(w\) be an independent bit tuple of the length of its output. A
function of \((x,y,w)\) is \emph{visible} if it belongs to
\([y,w+A(x,y)]\). Some of the functions below take values in a
polynomial ring in formal variables \(Y\). Their coefficients are
bit-valued functions on \((x,y,w)\). Visibility and \(y\)-degree then
apply coefficient by coefficient. The bit relations such as \(b^2=b\)
apply to the bit inputs and the values of the coefficients.

For a nonnegative integer \(d\), call \(F\) \emph{good at \(d\)} if
for each \(d\)-element set \(S\) of \(y\)-coordinates there are a
visible \(V_S\) and an error \(E_S\) satisfying
\[
 Fy^S=V_S+E_S,\qquad \deg_y E_S\le d.
\]
The error coefficients in the square-free expansion in \(y\) may be
arbitrary functions of \((x,w)\). The definition also applies when
\(F\) is a single bit-valued function.

\smallskip
\noindent\textit{Example with one masked product.}
Take \(x\) to be one bit, \(y=(y_1,y_2)\), and
\(A(x,y)=xy_1\). The available bits are \(y_1,y_2\) and
\(w+xy_1\). For \(F=xy_1\) and \(S=\{2\}\), the required
decomposition is
\[
xy_1y_2=y_2(w+xy_1)+wy_2 .
\]
The first term is visible. The second has \(y\)-degree one,
with coefficient \(w\) on \(y_2\). Replacing \(y_2\) by \(y_1\)
in this calculation gives the decomposition for \(S=\{1\}\),
so \(F\) is good at \(1\).

Adding decompositions preserves goodness at the same \(d\). A fixed
\(\F_2\)-linear map on the formal polynomials also preserves goodness
because it combines coefficients by fixed linear combinations. To
pass from \(d\) to \(d'\ge d\), take a \(d\)-subset of a given
\(d'\)-element set \(S\) and multiply its decomposition by the product
of the remaining \(y\)-bits. That product is visible and increases the
error degree by at most \(d'-d\). If \(S\) cannot be formed, there is
no condition to check.

\begin{lemma}[Short bilinear maps]\label{lem:short}
For each positive integer \(N_*\) and each pair of positive input
lengths at most \(N_*\), there exists a bilinear map with at most \(N_*^{1+o(1)}\) output
bits for which every product \(x_i y_j\) is good at \(\gamma-1\)
for the same positive integer \(\gamma=N_*^{o(1)}\).
The output length and \(\gamma\) admit effective upper bounds.
\end{lemma}
\begin{proof}
Use \(N_*\ge16\), increasing the parameter to 16 for the
bounded cases. Set
\[
 b=\lceil\log\log N_*\rceil^2,\quad
 q=\lceil(\log N_*)/b\rceil,\quad
 b'=b+\lceil\log q\rceil,\quad
 N=2^{b'},\quad h_0=64(b'+1).
\]
Place \(x\) and \(y\) in the coefficient arrays
\(\{0,\ldots,2^b-1\}^q\) of two polynomials in formal variables
\(Y=(Y_1,\ldots,Y_q)\). There is room because \(2^{bq}\ge N_*\).
For the argument, first take the padded arrays to consist
of independent bits and specialize the padding to zero at the end.
Write \(X_0(Y)\) and \(Y_0(Y)\) for the two polynomials.

For a polynomial \(P(Y)\) and a nonnegative integer \(j\), define its
\(j\)-sections by
\[
 P(Y)=\sum_{\rho\in\{0,\ldots,2^j-1\}^q}
       Y^\rho P_\rho(Y_1^{2^j},\ldots,Y_q^{2^j}).
\]
Here \(Y^\rho=\prod_iY_i^{\rho_i}\). To form \(P_\rho\), keep the
monomials whose exponent vector is \(\rho\) modulo \(2^j\) and replace
each exponent vector \(\rho+2^j\alpha\) by \(\alpha\). This groups
each original monomial into one section. For example,
in one variable the \(1\)-sections of \(P(Y)=1+Y+Y^2+Y^5\) are
\(P_0(U)=1+U\) and \(P_1(U)=1+U^2\), since
\[
 P(Y)=P_0(Y^2)+Y P_1(Y^2)=(1+Y^2)+Y(1+Y^4).
\]
Over \(\F_2\), the derivative gives \(P_1(Y^2)=1+Y^4\),
and \(\mathrm{Id}+Y\,\partial/\partial Y\) gives \(P_0(Y^2)=1+Y^2\),
where \(\mathrm{Id}\) is the identity operator.
The section index records the exponent modulo \(2^j\). When
each individual exponent is below \(2^b\), the \(b\)-sections
are therefore single coefficients.

Write \(\partial^S=\prod_{i\in S}\partial/\partial Y_i\), with
\(\partial^\varnothing\) the identity.
Let \(E_{j,S}\) apply \(\partial^S\) to each \(j\)-section
and reassemble the polynomial using the displayed expression.
These fixed linear operators never increase an individual degree.
For every choice of the sets \(S_j\), the bilinear map \(A\) lists
the coefficients of
\[
Y_0 E_{0,S_0}\cdots E_{b-1,S_{b-1}} X_0
       \qquad (|S_j|\le h_0\ \text{for all }j).
\]
The operators act from right to left. The transformed \(X_0\)
is linear in \(x\) and \(Y_0\) is linear in \(y\), so their
product has bilinear coefficients. Each factor has individual
degrees below \(2^b\), so a product uses at most
\(2^{(b+1)q}\) coefficient slots.
There are at most \((q+1)^{h_0}\) choices at each derivative
position, by encoding a subset as a sorted list padded with
zeros. The total number of outputs is at most
\[
(q+1)^{b h_0}\,2^{(b+1)q}
 \ \le\ N_*\,2^{b+q+bh_0\log(q+1)}
 \ \le\
N_*\,2^{O(\log N_*/\log\log N_*+(\log\log N_*)^5)}.
\]
For the estimate use \(bq\le\log N_*+b\),
\(q=O(\log N_*/(\log\log N_*)^2)\), and
\(b,h_0=O((\log\log N_*)^2)\).
Each listed polynomial is good at zero, since adding its
mask makes its coefficients visible and the mask has degree
zero in \(y\). We next show that taking sections preserves
goodness with controlled loss.

\paragraph{A determinant step.}
Fix \(j\). Let \(u_a,v_a\) for \(1\le a\le2N-1\) and \(\mu\) be
functions taking values in the formal polynomials in \(Y\), with
each \(u_a\) linear in \(y\) alone. Suppose that
\(u_av_{a'}+\ind_{a=a'}\mu\) is good at \(d\) for each
\(1\le a,a'\le 2N-1\), and that \(u_0v_{a'}\) is good
at \(d\) for every \(j\)-section \(u_0\) of \(Y_0\) and
every \(a'\). Then \(\mu\) is good at \(2Nd+1\).

The column operations rewrite the visible determinant as
\(P(Z+\mu)\). Extracting the coefficient of \(Z^{N-1}\)
isolates the term containing \(\mu^N\) up to a
bounded-degree error. A projection in \(Y\) then recovers the
selected bit \(\xi\) and brings the power \(\mu^N\) back to \(\mu\).

\smallskip
\noindent\textit{Construct the shifted determinant.}
To test goodness at \(2Nd+1\), take any product of \(2Nd+1\)
distinct \(y\)-bits. Split it as \(\xi\prod_{a=0}^{2N-1}m_a\),
where \(\xi\) is a single bit and each \(m_a\) is a product of
\(d\) bits. The conclusion is vacuous when there are fewer
than \(2Nd+1\) coordinates.
Choose a \(j\)-section \(u_0\) and a monomial \(Y^\nu\) whose
coefficient in \(u_0\) is \(\xi\). Such a coefficient exists
by the placement of the bits in \(Y_0\) and the definition of
sections. Choose errors \(\epsilon_{aa'}\) of \(y\)-degree
at most \(d\) so that
\(m_a(u_av_{a'}+\ind_{a=a'}\mu)+\epsilon_{aa'}\)
is visible. In row \(a=0\) this uses the hypothesis for the chosen
section \(u_0\), and the indicator is zero. Introduce a formal
indeterminate \(Z\) and form the matrix \(D(Z)\) with rows and
columns numbered \(0,\ldots,2N-1\), with entries
\[
\begin{aligned}
D_{a0}(Z)&=m_a u_a,\\
D_{aa'}(Z)&=m_a u_av_{a'}+\epsilon_{aa'}
             +\ind_{a=a'}m_a(Z+\mu)\qquad (a'\ge1).
\end{aligned}
\]
The first column is a function of \(y\) alone, and every other
column consists of the chosen visible expressions plus the visible
terms \(\ind_{a=a'}m_a Z\). Thus the determinant is visible
coefficient by coefficient. Subtract \(v_{a'}\) times the
first column from column \(a'\). By multilinearity, the
change in the determinant is a multiple of the determinant
with column \(a'\) replaced by the first column. That determinant
is zero because it has two equal columns. This is an algebraic
equality on the underlying bit assignments, so it holds even
when the multiplier \(v_{a'}\) is unavailable to the viewer.
The transformed determinant is visible because it equals the
original determinant. In the new matrix those columns have entries
\(\epsilon_{aa'}+\ind_{a=a'}m_a(Z+\mu)\).
Consequently \(\det D(Z)=P(Z+\mu)\), where \(P(Z)\) is the
determinant with first column \(m_a u_a\) and entries
\(\epsilon_{aa'}+\ind_{a=a'}m_aZ\) in the other columns.
Its \(Z\)-degree is at most \(2N-1\).
Each coefficient has \(y\)-degree at most
\((d+1)+(2N-1)d=2Nd+1\). Choosing \(Z\) from all the
diagonal entries in columns \(1,\ldots,2N-1\) leaves row zero
for column zero, so the coefficient of \(Z^{2N-1}\) is
\(u_0\prod_a m_a\).

\smallskip
\noindent\textit{Extract the coefficient of \(Z^{N-1}\).}
Since \(N\) is a power of two,
\(\binom{i}{N-1}\) is odd for \(0\le i\le 2N-1\) exactly
when \(i=N-1\) or \(i=2N-1\). Indeed,
\((1+Z)^i\) over \(\F_2\) factors as the product of
\(1+Z^{2^b}\) over the set bits \(b\) of \(i\), and the
exponent \(N-1\) requires all the lower \(\log N\) bits.
Thus the visible coefficient of \(Z^{N-1}\) is
\[
 [Z^{N-1}]P(Z)+\mu^N u_0\prod_a m_a.
\]
\noindent\textit{Example of coefficient extraction for \(N=4\).}
Write \(P(Z)=\sum_{i=0}^{7}p_iZ^i\). The contribution of
\(p_i(Z+\mu)^i\) to the coefficient of \(Z^3\) is
\(p_i\binom{i}{3}\mu^{i-3}\) when \(i\ge3\).
Only \(3=(011)_2\) and \(7=(111)_2\) have both low binary bits
set among \(0,\ldots,7\). Thus the coefficient is
\(p_3+\mu^4p_7\) over \(\F_2\). The projection below acts on
the contribution with \(\mu^4\) in this example.

\noindent\textit{Project to the selected bit.}
Apply the fixed linear map on the \(Y\)-polynomials which keeps
monomials with exponent vector congruent to \(\nu\) modulo \(N\),
subtracts \(\nu\) from their exponents, and divides the exponents
by \(N\). The section \(u_0\) has individual degrees below \(N\).
Also \(\mu(Y)^N=\mu(Y_1^N,\ldots,Y_q^N)\) pointwise,
since its coefficients take values in \(\F_2\). The map sends the
second term to \(\mu\,\xi\prod_a m_a\). Indeed, in each coordinate
\(\mu(Y)^N\) adds a multiple of \(N\) to the exponent, so only
\(Y^\nu\) from \(u_0\) survives. The image of the visible coefficient
remains visible, and the image of \([Z^{N-1}]P(Z)\) still has
\(y\)-degree at most \(2Nd+1\). Adding these two images gives the
required decomposition of \(\mu\,\xi\prod_a m_a\).

\smallskip
\noindent\textit{Example of the projection in one variable.}
For the projection alone, take \(N=4\), \(\nu=2\),
\(u_0(Y)=a+bY^2\), and \(\mu(Y)=c+dY\), with bit coefficients
\(a,b,c,d\). Over \(\F_2\),
\[
\mu(Y)^4u_0(Y)=(c+dY^4)(a+bY^2)
              =ac+bcY^2+adY^4+bdY^6.
\]
Keeping exponents congruent to \(2\) modulo \(4\) leaves
\(bcY^2+bdY^6\). Subtracting \(2\) and dividing by \(4\) in
the two exponents gives \(bc+bdY=b\mu(Y)\). Thus the projection
extracts the coefficient \(b\) of \(Y^2\) in \(u_0\) and restores
the first power of \(\mu\). The factor \(\prod_a m_a\) passes
through unchanged because it does not depend on the formal
variable \(Y\).

\paragraph{Extending the derivative orders.}
Fix a \(j\)-section \(v\) of a polynomial obtained from \(X_0\).
Suppose \(u\partial^T v\) is good at \(d\) for all \(j\)-sections
\(u\) of \(Y_0\) and all \(|T|\le h\), where \(h\ge h_0\).
Put \(\kappa=\lfloor h/64\rfloor\). We show that all
products \(u\partial^T v\) with \(|T|\le h+\kappa\) are good at
\(2Nd+1\). The previously covered orders remain good by monotonicity
in the goodness parameter.

Fix \(h<|T|\le h+\kappa\) and a section \(u\).
Choose independent uniformly random linear maps
\(\Gamma_a:\F_2^\kappa\to\F_2^T\) for \(1\le a\le2N-1\).
Index their images by \((a,z)\) with \(z\ne0\). For two
distinct indices, the two image bits in each coordinate are
independent fair bits. For two inputs to the same map this
uses the linear independence of distinct nonzero binary
vectors. Different coordinates are independent because they
use independently chosen rows of the maps. Thus the size \(Z_0\)
of either directed difference of their supports is a sum of
\(|T|\) independent Bernoulli variables of mean \(1/4\).
By applying Markov's inequality to \(2^{-Z_0}\), we obtain
\[
 \Pr[Z_0\le 4\kappa]\le 2^{4\kappa}(7/8)^{|T|}
                     \le 2^{-4\kappa}.
\]
The last inequality uses \(|T|\ge64\kappa\) and
\((7/8)^8<1/2\). Since \(h\ge h_0=64(b'+1)\), we have
\(\kappa\ge b'+1\) and \(2N\le 2^\kappa\). There are
\((2N-1)(2^\kappa-1)<2^{2\kappa}\) indices. The union bound
over their ordered pairs gives probability strictly less than one
that any directed difference has size at most \(4\kappa\).
Fix a choice of maps for which all these differences are larger.

For each \(a\) let \(\mathcal F_a\) be the resulting family
of supports. They are distinct, and every support has size
at least \(\kappa\) by the directed difference bound.
Each family has \(2^\kappa-1\) members. For a nonempty set
\(R\subseteq T\) of size less than \(\kappa\), the number
of supports in \(\mathcal F_a\) containing \(R\) is even. The
constraints \(\Gamma_a(z)|_R=\mathbf{1}\) form a linear system with
at most \(|R|\) independent equations. If consistent, the solution
set is a translate of the kernel and has size a power of two with
exponent at least \(\kappa-|R|\ge1\). The right-hand side excludes
the all-zero input, and all the remaining inputs have distinct
supports in this family, so this is the desired count.

Now set
\[
 u_a=\sum_{c\in\mathcal F_a}\partial^c u,\qquad
 v_a=\sum_{c\in\mathcal F_a}\partial^{T\setminus c}v,\qquad
 \mu=u\partial^T v.
\]
Every \(u_0v_a\) for a \(j\)-section \(u_0\) is good at \(d\),
because \(|T\setminus c|\le h\).
For a set of derivative coordinates \(c\), the product rule
in characteristic two gives
\[
 (\partial^c u)v'
  =\sum_{R\subseteq c}\partial^R(u\,\partial^{c\setminus R}v').
\]
To see this identity, expand each summand by the product rule. For
each \(B\subseteq c\), the term
\((\partial^B u)(\partial^{c\setminus B}v')\) appears for all
\(R\) with \(B\subseteq R\subseteq c\), a total of
\(2^{|c\setminus B|}\) times. Only \(B=c\) survives in
characteristic two.

Take \(v'=\partial^{T\setminus c'}v\). The two sets of inner
derivatives on \(v\) are \(T\setminus c'\) and \(c\setminus R\).
An overlap repeats a derivative, which is zero because
\(j(j-1)=0\) in \(\F_2\) for every exponent \(j\). When the
sets are disjoint, their union is the support of the inner
derivative and omits all of \(c'\setminus c\).

\smallskip
\noindent\textit{Example of off-diagonal derivative supports.}
To illustrate these two derivative cases, take
\(T=\{1,2,3,4\}\), \(c=\{1,2\}\), and \(c'=\{2,3\}\).
The set \(T\setminus c'\) is \(\{1,4\}\). For \(R=\varnothing\),
the other set is \(\{1,2\}\), so coordinate \(1\) is differentiated
twice and the term vanishes. For \(R=\{1\}\), the other set is
\(\{2\}\), giving the support \(\{1,2,4\}\), which omits the
coordinate \(3\) in \(c'\setminus c\).

For distinct supports \(c,c'\) from the construction, the
directed difference has at least \(\kappa\) coordinates.
Thus the inner derivative either vanishes or has order at
most \(\lvert T\rvert-\kappa\le h\).
The entire term is then good at \(d\), even after applying
the outer fixed linear operator \(\partial^R\).
For \(c=c'\), the product is
\(\sum_{R\subseteq c}\partial^R(u\partial^{T\setminus R}v)\).
In a product \(u_av_{a'}\) these diagonal terms occur only when
\(a=a'\), since the support families are disjoint. When summed
over a family \(\mathcal F_a\), the terms
with \(0<|R|<\kappa\) cancel by the even-count property.
The term \(R=\varnothing\) has odd multiplicity and equals
\(\mu\). Terms with \(|R|\ge\kappa\) are good at \(d\)
by the derivative-order bound. Therefore
\(u_av_{a'}+\ind_{a=a'}\mu\) is good at \(d\)
for all \(a,a'\). The determinant step applies.

\paragraph{The section induction.}
At step \(j\), fix \(S_{j+1},\ldots,S_{b-1}\) and put
\(P=E_{j+1,S_{j+1}}\cdots E_{b-1,S_{b-1}}X_0\).
The induction hypothesis is that every product of a \(j\)-section
of \(Y_0\) and a \(j\)-section of \(E_{j,S_j}P\) is good at a
common \(d\), for all \(|S_j|\le h_0\) and all choices of the
later sets. For \(j=0\) these are the listed polynomials,
good at zero. The \(j\)-sections of \(E_{j,S_j}P\)
are \(\partial^{S_j}v\) for the corresponding sections \(v\)
of \(P\). Thus the derivative-order extension applies to
each such \(v\). At every application, \(h\) grows by a
factor at least \(1+1/128\), since \(h\ge h_0\ge128\), and
the goodness parameter satisfies
\(d_{\rm new}+1=2Nd+2\le2N(d+1)\).
In at most \(128\lceil\log q\rceil\) applications all orders
up to \(q\) are available, as \((1+1/128)^{128}>2\). If \(h_0\ge q\),
the initial bound already covers all orders.
The product-rule identity also gives goodness for products
\((\partial^C u)(\partial^{C'}v)\), since the inner
derivatives either repeat and vanish or use at most \(q\)
coordinates.

Within a \(j\)-section, the next section choice records whether
each quotient exponent is even or odd. In coordinate \(Y_i\),
\(\mathrm{Id}+Y_i\partial_i\) retains the even part and \(\partial_i\)
retains the odd part with one factor of \(Y_i\) removed. Both outputs
have only even powers of \(Y_i\). Operators in different coordinates
commute. Apply the chosen operators to \(u\) and \(v\) and multiply.
Expanding the operators gives a sum of fixed monomial multiples of
the products \((\partial^C u)(\partial^{C'}v)\) just proved good.
Thus the sum is good at the same parameter. It has even exponents
in all coordinates, so its exponents can be divided by two to obtain
the product of the desired \((j+1)\)-sections. On the entire polynomial
space, use the linear map that sends \(Y^{2\beta}\) to \(Y^\beta\)
and every other monomial to zero. This definition lets the map act
on both the visible term and the error, which may individually have
odd exponents. It therefore preserves goodness and completes the
induction step.

After \(b\) steps the sections are individual coefficients.
All products of those coefficients are good at \(\gamma-1\),
where one can take \(\gamma=(2N)^{128b\lceil\log q\rceil}\).
This is \(2^{O((\log\log N_*)^5)}\).
Finally fix the padding bits to zero. For any tested set of original
\(y\)-coordinates, restrict the corresponding padded decomposition
to these assignments. Its visible term depends only on the shortened
\(y\) and the masked output of the restricted bilinear map, and its
error has at most the same degree in \(y\).
\end{proof}

\subsection{Fractional degree reduction}
For a positive integer \(g\), call \(A\) \emph{exposing with parameter
\(g\)} if for all sets of
coordinates \(I,S\) with \(|S|\ge g|I|\), the monomial \(x^Iy^S\)
is the sum of a visible function and a function of \(y\)-degree
at most \((1-1/g)|S|\).

\begin{lemma}[Degree reduction]\label{lem:degree-reduction}
If every product \(x_i y_j\) is good at \(\gamma-1\) for a positive
integer \(\gamma\), then
\(A\) is exposing with \(g=32\gamma\), and with every larger
integer \(g\).
\end{lemma}
\begin{proof}
It suffices to prove the assertion at \(32\gamma\), since a
larger \(g\) restricts the set of monomials and increases the
allowed degree. If \(I=\varnothing\) the monomial is visible.
Otherwise let \(\mu=\lfloor|S|/\gamma\rfloor\) and
\(e=\lfloor\mu/32\rfloor\). We use a binary linear encoding of
\(|I|\) bits into \(\mu\) bits with minimum Hamming distance greater
than \(2e\). To obtain one, choose the rows of a linear map
independently and uniformly. A fixed nonzero message has independent
fair output bits. If \(V_0\) is its Hamming weight, then
\(\mathbb E\,4^{-V_0}=((1+1/4)/2)^\mu=(5/8)^\mu\).
The probability that any nonzero message yields weight
at most \(2e\) is at most
\[
 2^{|I|}4^{2e}(5/8)^\mu<1,
\]
by Markov's inequality and a union bound. The last inequality uses
\(32|I|\le\mu\), which follows from \(|S|\ge32\gamma|I|\),
as well as \(e\le\mu/32\) and \(2^{5/32}(5/8)<1\). Fix a map
with no such low-weight image of a nonzero message. It is injective,
and linearity then gives the stated distance between distinct
codewords.

Partition \(S\) into \(\mu\) groups of \(\gamma\) coordinates
and a remainder. Let \(a_j\) be the \(j\)-th group product
and \(c_j(x)\) the \(j\)-th code bit for \(x|_I\).
In each group, single out one bit \(y_b\). Apply goodness at
\(\gamma-1\) to \(x_i y_b\) and the set of the other
\(\gamma-1\) coordinates in the group. This gives the decomposition
of \(a_j x_i\). Taking the linear combination
defining \(c_j\), obtain a visible function
\(v_j=a_j c_j(x)+\epsilon_j\), where
\(\deg_y\epsilon_j\le\gamma-1\).

Define a table \(f\) on all of \(\F_2^\mu\). On the ball of
Hamming radius \(e\) around each codeword it returns the product
of that codeword's message bits, and it returns zero outside
the balls. The distance between codewords makes these balls
disjoint.
Consider the visible expression
\[
 \sum_{\xi\in\F_2^\mu} f(\xi)
       \prod_{j=1}^\mu\bigl(v_j+a_j(1+\xi_j)\bigr).
\]
After substituting \(v_j=a_jc_j(x)+\epsilon_j\), group the
expansion by the set \(R\) of positions where the error factor is
chosen. The term for \(R\) is
\[
 \left(\sum_{\xi:\,\xi_j=c_j(x)\ \text{for }j\notin R} f(\xi)\right)
 \prod_{j\in R}\epsilon_j\prod_{j\notin R}a_j.
\]
This follows because \(c_j(x)+1+\xi_j\) is the indicator that
\(\xi_j=c_j(x)\). The coefficient in parentheses depends only on
\(x|_I\). For \(R=\varnothing\), the sole string in the sum is
the true codeword, so the coefficient is \(x^I\).

For example, take \(R=\{j\}\) and \(e\ge1\). The two strings
agreeing with the true codeword outside \(j\) are the codeword
itself and the string obtained by flipping its \(j\)-th bit.
Both decode to \(x|_I\), so their two contributions of
\(x^I\) sum to zero over \(\F_2\). For any \(0<|R|\le e\),
all \(2^{|R|}\) completions lie within the same decoding ball,
so the same cancellation applies.

Multiply the visible expression by the product of the remainder
bits. The main term becomes \(x^Iy^S\). The coefficient of a term for \(R\)
depends only on \(x|_I\), so it adds no \(y\)-degree. Each
error factor replaces one group product of degree \(\gamma\)
by a factor of degree at most \(\gamma-1\). With the remainder
included, the term therefore has degree at most
\[
 (|S|-\mu\gamma)+(\mu-|R|)\gamma+|R|(\gamma-1)=|S|-|R|.
\]
The remaining error terms all have \(|R|\ge e+1\), so their
\(y\)-degree is at most
\[
 |S|-(e+1)\ \le\ (1-1/(32\gamma))|S|.
\]
Here \(32(e+1)\ge \mu+1>|S|/\gamma\). Adding the surviving error
terms to the visible expression therefore gives the required
decomposition of \(x^Iy^S\).
\end{proof}

\subsection{Dividing a function among the referee and the players}

The identity below writes any Boolean function of the short lists
\(x,y_1,\ldots,y_{k_{\mathrm{ref}}}\) as an XOR of a referee term
and one term per player. Each term is a function only of what
its recipient sees.
The two kinds of views are as follows.
\begin{center}
\begin{tabular}{@{}lp{0.70\linewidth}@{}}
\textbf{Recipient} & \textbf{Available information} \\
\hline
Referee & All the \(y_i\) lists and the transformed masks
\(\zeta,\zeta_1,\ldots,\zeta_{k_{\mathrm{ref}}}\). \\
Player \(i\) & The list \(x\), the original masks
\(w,w_1,\ldots,w_{k_{\mathrm{ref}}}\), and every \(y_j\) with \(j\ne i\).
\end{tabular}
\end{center}
The spaces \(H_0,H_1,\ldots,H_{k_{\mathrm{ref}}}\) in the lemma are the spaces of
Boolean functions of these views.

\begin{lemma}[Uniform referee identity]\label{lem:uniform-referee}
For sufficiently large \(n\), put
\[
 \ell=\lceil\log n\rceil,\qquad
 s_0=\max(1,\lfloor\sqrt{\lfloor\log\ell\rfloor}\rfloor),
 \qquad V=2^{\lceil\ell/s_0\rceil},\qquad U=V^8.
\]
There is a single number of players \(k_{\mathrm{ref}}\le U\)
that works for every integer \(1\le\lambda\le n^{1/8}\).
For each such \(\lambda\) there are bilinear maps \(A,A'\), each
with at most \(\lambda U\) output bits, satisfying the following
identity.
Let \(x,y_1,\ldots,y_{k_{\mathrm{ref}}}\) have length \(\lambda\) each and
put \(y=(y_1,\ldots,y_{k_{\mathrm{ref}}})\). The map \(A\) takes
\((x,y)\), and the same map \(A'\) takes \((y_i,(x,w))\) for each
\(i\).
Take arbitrary masks \(w,w_1,\ldots,w_{k_{\mathrm{ref}}}\) of the
corresponding output lengths. Write \(w_*=(w_1,\ldots,w_{k_{\mathrm{ref}}})\),
\(v=(x,w)\), \(\zeta=w+A(x,y)\), and
\(\zeta_i=w_i+A'(y_i,v)\).

\begin{samepage}
With \(y_{-i}\) denoting \(y\) with block \(i\) removed, define
\[
 H_0=[y,\zeta,(\zeta_i)_{i=1}^{k_{\mathrm{ref}}}],
 \qquad H_i=[x,w,w_*,y_{-i}]\quad(1\le i\le k_{\mathrm{ref}}).
\]
The referee identity is
\[
 [x,y]\ \subseteq\ H_0+\sum_{i=1}^{k_{\mathrm{ref}}} H_i.
 \tag{1}\label{eq:referee}
\]
That is, for each function of \((x,y)\) there is a choice of one
function from each \(H_i\), including \(H_0\), whose sum agrees with
it on every assignment of \((x,y,w,w_*)\). The same equality holds
after substituting arbitrary Boolean functions for these bits.\par
\end{samepage}
\end{lemma}

\begin{proof}
\textit{Choosing the maps.}
Let \(k_{\mathrm{ref}}=18V^2(2\ell)^2\). Since \(s_0\) has order
\(\sqrt{\log\ell}\), we have \(\log V=\Theta(\ell/\sqrt{\log\ell})\).
In particular, \(V\) grows faster than any fixed power of \(\ell\),
and both \(V\) and \(U=V^8\) are \(n^{o(1)}\).
Thus \(k_{\mathrm{ref}}\le V^3\le U\) for
sufficiently large \(n\). Uniformly for maximum input
lengths up to \(n^2\), the overhead in Lemma~\ref{lem:short}
has logarithm \(O(\ell/\log\ell+(\log\ell)^5)\), and
\(\log (32\gamma)=O((\log\ell)^5)\).
For the first estimate the function \(t/\log t\) is
increasing beyond a constant, so it may be evaluated at
\(2\ell\), with a constant bound for the initial interval.
Both log bounds are \(o(\log V)\), so for sufficiently large \(n\)
the output overhead and \(32\gamma\) are each at most \(V\).
Use the short maps with \(N_*\) equal to the greater input
length, followed by Lemma~\ref{lem:degree-reduction}.
For \((x,y)\) the greater input length is
\(k_{\mathrm{ref}}\lambda\le n^{1/8}V^3<n^2\) for large \(n\).
Denote the output length by \(|A|\). It satisfies
\(|A|\le V k_{\mathrm{ref}}\lambda\le\lambda V^4\).
For \(A'\) the greater input length is
\(\lambda+|A|\le n^{1/8}(1+V^4)<n^2\) for large \(n\).
Its output length is at most \(V(\lambda+|A|)\le\lambda V^6\).
Thus both lengths are at most \(\lambda U\), and both maps
are exposing with \(g=V\). The two tuples whose degrees we track
below, \(y\) and \(v\), have length less than \(2^{2\ell}\).

\smallskip\noindent\textit{Form of the remaining terms.}
We work on independent \(x,y,w,w_*\). Starting with a monomial
in \(x,y\), repeatedly reduce expressions of the form
\[
 \psi\,y^S v^T,\qquad
 \psi\in[(y_j,\zeta_j)_{j\in J}],
\]
where \(J\subseteq[k_{\mathrm{ref}}]\) records the players used along that
branch of the reduction. The degree bounds below track the displayed
monomial \(y^Sv^T\), keeping \(\psi\) as a separate factor. Start with
\(J=\varnothing\) and
\(\psi=1\). The referee can evaluate \(\psi\), and a player
\(i\notin J\) can evaluate it as well, since that player can
compute \(\zeta_j=w_j+A'(y_j,v)\) for every \(j\in J\).
If \(S=\varnothing\), the term lies in \(H_i\) for any
unused \(i\). If \(T=\varnothing\), it lies in \(H_0\).

Let \(G=3g\). When both degrees are positive, the reduction
assigns visible terms to a recipient and shrinks one degree
in the remaining terms. A referee reduction can increase the
\(v\)-degree, so we bound the length of each run of player
reductions separately.
\begin{center}
\begin{tabular}{@{}p{0.20\linewidth}p{0.22\linewidth}p{0.48\linewidth}@{}}
\textbf{Case} & \textbf{Visible term} & \textbf{Remaining terms} \\
\hline
\(|S|\ge G|T|\) & Referee, in \(H_0\). &
The \(y\)-degree is at most \((1-1/G)|S|\). The \(v\)-degree
may increase and \(J\) stays fixed. \\
\(|S|<G|T|\) & Unused player \(i\), in \(H_i\). &
The \(v\)-degree is at most \((1-1/g)|T|\), and the \(y\)-degree
does not increase. Add \(i\) to \(J\).
\end{tabular}
\end{center}

\noindent\textit{Referee reduction.}
If \(|S|\ge G|T|\), replace each selected coordinate of \(w\) in
\(v^T\) by \(\zeta+A(x,y)\), leaving \(\psi\) as a factor.
The expansion has terms of the form
\(\psi\,\zeta^E x^{T'}y^{S'}\), with
\[
 |E|,|T'|\le |T|,\qquad |S|\le |S'|\le |S|+|T|.
\]
The inclusion \(S\subseteq S'\) follows because these
original \(y\)-factors remain after reducing repeated powers.
Apply exposure for \(A\) to \(x^{T'}y^{S'}\), since
\(|S'|\ge g|T'|\). The visible part, multiplied by
\(\psi\zeta^E\), lies in \(H_0\). In the error use
\(\zeta=w+A(x,y)\) again. Since each factor in \(\zeta^E\)
has \(y\)-degree at most one, the resulting degree in \(y\)
apart from \(\psi\) is at most
\[
 (1-1/g)|S'|+|E|
 \ \le\ (1-1/g)|S|+2|T|
 \ \le\ (1-1/G)|S|.
\]
Expanding the error in square-free \(y\)-monomials and expanding
their coefficients in the Boolean monomial basis in \(v\) give
new terms of the required form. The factor \(\psi\) and the set
\(J\) stay fixed.

\smallskip\noindent\textit{Player reduction.}
Suppose \(|S|<G|T|\). If at least \(G^2\) players are unused,
averaging over their disjoint blocks gives an unused \(i\) whose
part \(S_i\) of \(S\) has size at most \(|S|/G^2\). In
particular, \(g|S_i|\le g|S|/G^2<|T|\). Apply exposure for \(A'\)
to \(y_i^{S_i}v^T\), treating \(y_i\) as the first tuple and
\(v\) as the second. Then substitute \(\zeta_i\) for the mask
in that identity, which holds for every assignment of the mask.
The visible tuple in this application is
\((v,\zeta_i+A'(y_i,v))=(v,w_i)\).
Thus its visible part, multiplied by
\(\psi y^{S\setminus S_i}\), lies in \(H_i\).
Before the mask substitution the error is a sum of \(v\)-monomials
of degree at most \((1-1/g)|T|\), with coefficients depending on
\(y_i\) and the mask. After substitution each such coefficient
depends on \((y_i,\zeta_i)\). Absorb it into \(\psi\), keep the
corresponding \(v\)-monomial, and replace \(S\) by
\(S\setminus S_i\) and \(J\) by \(J\cup\{i\}\). This maintains
the invariant even when \(\zeta_i\) itself depends on \(v\).

\smallskip\noindent\textit{Termination and the supply of players.}
Set \(B_0=2G\ell\). We bound the number of each type of reduction
on every branch, including any partially expanded branch.
Each application of the first reduction shrinks \(|S|\)
by a factor at most \(1-1/G\), and the second reduction
does not increase \(|S|\). There can be at most \(B_0\)
first reductions on any branch, since the initial degree is
less than \(2^{2\ell}\) and \((1-1/G)^G<1/2\). The latter
inequality follows by expanding \((1+1/(G-1))^G\), whose first
two terms already sum to more than two.
If a branch reaches \(B_0\) first reductions, its
\(y\)-degree is zero at the last one. Each consecutive run
of second reductions also has length at most \(B_0\),
because it starts with \(|T|<2^{2\ell}\) and shrinks \(|T|\)
by a factor at most \(1-1/G\) at each step. A run can occur
before the first referee reduction or between two of them. If
fewer than \(B_0\) referee reductions occur, there is also room
for a final run. If exactly \(B_0\) occur, the last one leaves
\(S=\varnothing\) and the branch stops. In either case, there
are at most \(B_0\) runs using at most \(B_0^2\) players in all.
The same bound holds for every partial branch on which the
reductions have been carried out, so it justifies the next
step inductively. Indeed \(k_{\mathrm{ref}}=2B_0^2\), leaving at least
\(B_0^2\ge G^2\) unused players. Every expansion has finite
branching and this bounds its depth. Summing the terms
collected in the \(H_i\)'s gives the desired decomposition
for each monomial, hence for each member of \([x,y]\).
The substitutions used in subsequent sections preserve the
identity because it holds pointwise for all independent bits.
\end{proof}

\section{The constant-height transcript lemma}\label{sec:transcript}

We use a public board on which a single designated player sends
each bit. A fixed schedule specifies the sender and a deterministic
rule for computing the bit from that player's input view and the
preceding board bits. The rule is defined for every assignment to
those preceding bits. A value is \emph{visible} to a player if it can
be computed from that input view and the available board. A team's
input view consists of the coordinates seen by every member. When a
computed value is declared visible to the team, every member can
evaluate it from its own view and the board. Thus any designated
member can send a message that uses only data visible to the team.

\begin{samepage}
\begin{lemma}[Constant-height transcripts]\label{lem:transcript}
Fix positive integers \(h,B\). Let \(F\) be a Boolean tree on
\(n\) input positions, of height at most \(h\) and with at most
\(n^B\) vertices. Its leaves are input variables or constants,
and its gates are given by truth tables and have fan-in at most
\(m\), where \(1\le m\le n^{1/10}\).
Let \(T=2^{\lfloor(\log n)/64\rfloor}\), and
partition the input coordinates into pairwise disjoint blocks
\(x_1,\ldots,x_T\) and a public block \(z\). Player \(i\)
sees \(z\) and \(x_{-i}=(x_j)_{j\ne i}\).

For all sufficiently large \(n\), a deterministic compiler
produces a fixed schedule of \(p\le n^{1/3}\) public bits and
local checks \(Y_i(x_{-i},z,\pi)\in\{0,1\}\) on proposed
transcripts \(\pi\in\{0,1\}^p\). For every fixed input,
\[
 \sum_{\pi\in\{0,1\}^p}\prod_{i=1}^T
        Y_i(x_{-i},z,\pi)=F(x,z)
 \tag{2}\label{eq:transcript}
\]
over the integers. The compiler and each full local check
take at most \(2^{\sqrt n}\) time on multitape Turing machines.
The schedule depends only on the tree and the coordinate partition.
\end{lemma}
\end{samepage}

The construction supplies a fixed schedule and one local bit per
player for each requested gate. For the board produced by following
the schedule, the gate value equals the XOR of these bits, called
its shares. The schedule broadcasts the root shares at the end.
The share computations and polynomial identities below use \(\F_2\).
The sum and products of the Boolean checks in \eqref{eq:transcript}
are over the integers.

To obtain \eqref{eq:transcript} from the protocol, each designated
sender checks its own messages by recomputing each bit from its view
and the proposed prefix. For a fixed input, define the actual
transcript successively by the schedule. It passes every message
check. Any other transcript fails at its first differing bit,
where the proposed prefix still agrees with the actual one. One
fixed player also checks that the root shares XOR to one. The
actual transcript contributes one to the sum exactly when
\(F(x,z)=1\), and every other transcript contributes zero.
We first construct the referee decompositions, then use them to
split functions of short lists, and finally apply that splitting
in the recursion on gate levels.

\subsection{Effective use of the referee identity}

We first turn Lemma~\ref{lem:uniform-referee} into a procedure
that constructs the required decompositions. Let \(U\) be its
parameter. For each tuple length \(\lambda\le\lfloor n^{1/8}\rfloor\),
pad each of its two map outputs with zeros to length \(\lambda U\).
Extend the second map to ignore the added coordinates of the first
mask in its input \((x,w)\). The original coordinates of each
recipient's padded view then recover that recipient's original
view. The recipient can use its original function on those
coordinates for every assignment of the added mask bits. Thus
padding preserves \eqref{eq:referee}.

Enumerate \(1\le k_{\mathrm{ref}}\le U\). At a fixed arity and length,
enumerate pairs of bilinear coefficient arrays. For each candidate
pair, form a matrix \(L\) over
\(\F_2\) with one row \(u\) for each assignment of the formal bits
\(x,y,w,w_*\). A column \((i,v)\) specifies a recipient \(i\),
with \(i=0\) for the referee, and a bit string \(v\) of the length of
that recipient's view. Its entry is
\[
 L_{u,(i,v)}=\ind_{\operatorname{view}_i(u)=v}.
\]
Thus a column is the truth table of one indicator in \(H_i\), and
the columns span the right side of \eqref{eq:referee}.

For each value \(b\) of the pair \((x,y)\), let \(d_b(u)\) be
the indicator that this pair equals \(b\) in row \(u\). Use
Gaussian elimination to solve \(Lc^{(b)}=d_b\) and record one
solution for every \(b\). Reject the candidate maps if any of
these systems has no solution. For an arbitrary truth table
\(f\) on \((x,y)\), set \(c_f=\sum_b f(b)c^{(b)}\) over
\(\F_2\). Then \(Lc_f=\sum_b f(b)d_b\) is the truth table of
\(f\) on the formal assignments. The entries of \(c_f\) with
first index \(i\) give recipient \(i\)'s local table, evaluated
at its visible tuple \(v\).

For a bilinear map there is one coefficient per output coordinate
and per pair of input coordinates. The output lengths are
\(\lambda U\), and the two input length pairs are
\((\lambda,k_{\mathrm{ref}}\lambda)\) and
\((\lambda,\lambda+\lambda U)\), so the arrays use at most
\(O(\lambda^3U^3)\) bits. The formal input of \(L\) has
\((k_{\mathrm{ref}}+1)\lambda(1+U)=O(\lambda U^2)\) bits.
Each view has length at most this size, so there are at most
\(2^{O(\lambda U^2)}\) rows and columns, including the choice of
recipient. The number of right-hand sides is bounded by the same
quantity. Constructing each matrix and solving the systems by
elimination take time polynomial in these table sizes, including
on fixed tapes using sequential scans.

Accept an arity if for every required length some candidate pair
passes all its linear tests. The pairs may depend on the length.
Lemma~\ref{lem:uniform-referee} guarantees a common arity, so the
search terminates. Retain the accepted arrays and their solution
tables. Since \(\lambda\le n^{1/8}\) and \(U=n^{o(1)}\), searching
the arrays takes \(2^{n^{3/8+o(1)}}\) time, while the retained data
for all the accepted lengths have size \(2^{n^{1/8+o(1)}}\).

\subsection{Simultaneous splitting of short lists}

Consider \(q\) players with \(n^\eta\le q\le n^{C_0}\) for fixed
positive \(\eta,C_0\). Each player can evaluate a designated subset
of polynomially many formal bits when the broadcast begins, and
each bit is missed by at most a fixed constant \(\Delta\) of the
players. The formal bits can be functions of earlier data and
may take dependent values. There are polynomially many lists of
affine forms in these bits, each of length at most \(m\le n^{1/10}\).
We show that a broadcast of \(qm n^{o(1)}\) bits makes every
function of every list an XOR of local functions. The schedule
and message rules are determined by the lists and visibility sets.
The broadcast can be used for every requested function because its
messages publish data that depend only on the values of the formal
bits. We use square-free polynomials throughout this construction.

\paragraph{Matching coefficients on unseen monomials.}
A monomial is visible throughout a team if every member sees all its
factors. A monomial that is missed by the team has at least one
member who misses a factor. We use the following construction to
match coefficients at all teams that miss a monomial.
Suppose there is one degree-at-most-\(D_*\) polynomial \(P_\tau\)
per team in a pairwise disjoint family of teams. A monomial
of degree at most \(D_*\) is missed by some member of at most
\(s=\Delta D_*\) of those teams, by a union bound over its
factors. Pick vectors \(v_\tau\) over \(\F_2\) such that any
subfamily of at most \(s\) is independent. For \(s>0\), greedily
avoid the spans of at most \(s-1\) previously chosen vectors.
There are at most \(\sum_{i=0}^{s-1}\binom qi2^i\) forbidden
vectors at each step, so \(O_s(\log n)\) coordinates suffice.
For \(s=0\) use the empty vector. The dimension of the vectors
is also the length of a common polynomial list \(C\). For each
monomial of degree at most \(D_*\), take its vector of coefficients
in \(C\) as the unknown. For each team \(\tau\) that misses the monomial,
equate the dot product with \(v_\tau\) to the monomial's coefficient
in \(P_\tau\), using zero for a missing term. The at most \(s\)
equations have independent rows and hence a solution for every
right-hand side. For definiteness use a fixed rule to solve the
systems, taking the zero vector when there is no constraint. This gives
\[
 P_\tau=P_\tau^\circ+P_\tau^\bullet,\qquad
 P_\tau^\circ=v_\tau\cdot C,
\]
with \(P_\tau^\bullet\) visible term by term throughout team
\(\tau\). The construction is applied coordinatewise to padded
lists. We use the degree bound of the polynomials being
interpolated each time, including for the masks below.

\smallskip
\begin{samepage}
\noindent\textit{Example of one coefficient system.}
Take three teams with \(v_1=(1,0)\), \(v_2=(0,1)\), and
\(v_3=(1,1)\). Any two of these vectors are independent.
Suppose a monomial is missed by teams 1 and 3 and has
coefficients \(1\) and \(0\) in their respective polynomials
\(P_1\) and \(P_3\). If its coefficient vector in \(C\) is
\((c_1,c_2)\), the equations are
\[
c_1=1,\qquad c_1+c_2=0.
\]
The solution is \(c_1=c_2=1\). The common part now has coefficient
one for team 1 and zero for team 3, so neither residual contains
the unseen monomial. The common part for team 2 has coefficient
one. Team 2 sees the monomial, so it can correct any difference
between that coefficient and its coefficient in \(P_2\) locally.\par
\end{samepage}

\paragraph{Merging lists by subdivision.}
Pad the family with zero lists to an array with side length
\(b_0=\lfloor\sqrt q\rfloor\) and a constant number of
coordinates. The number of coordinates can be constant because
\(q\ge n^\eta\) and the number of lists is polynomial in \(n\).
Merge one coordinate at a time, forming batches of \(b_0\)
lists indexed by a common suffix. At the start of a merge let
\(D_0\) be a common bound on the list degrees. Pad the lists in
each batch to a common positive length by adjoining zero coordinates
as needed. A function on an entering list ignores its padding.
Within the batch assign the lists
pairwise disjoint teams of size \(k_{\mathrm{ref}}^j\), where \(j\ge1\) is the
least integer with \(2^j>\Delta D_0\). This requires at most
\(b_0 k_{\mathrm{ref}}^j\le q\) players for large \(n\), since \(j\) is
constant and \(k_{\mathrm{ref}}\le U=n^{o(1)}\). Each team is subdivided
into \(k_{\mathrm{ref}}\) equal children and then subdivided \(j-1\) more
times. Teams associated to the same subdivision path in
different lists of the batch remain pairwise disjoint.

At subdivision depth \(a\), let \(s_a=\lfloor\Delta D_0/2^a\rfloor\).
The current list \(\Gamma\) has degree at most \((1+2a)D_0\).
Each monomial in it is missed by at most \(s_a\) members of the
current team, and each monomial of degree greater than \(D_0\)
is visible throughout the team. At \(a=0\), these conditions
follow from the degree bound on the entering lists and the fact
that a monomial with at most \(D_0\) factors is missed by at most
\(\Delta D_0\) players.

For each child \(i\), form a list \(Z_i\) of the same length as
\(\Gamma\). In each coordinate retain exactly those terms of
\(\Gamma\) whose monomial is missed by more than \(s_a/2\) members
of child \(i\). The coefficient is inherited from \(\Gamma\).
A monomial in \(\Gamma\) can be retained by at most one child,
since the children are disjoint and at most \(s_a\) members of
the parent miss it. Each \(Z_i\) has degree at most \(D_0\).

The split is designed to halve the miss bound for each child.
Interpolate the selected lists across the disjoint parent teams
at this subdivision path in the batch, using \(y_i=Z_i^\circ\)
in each parent. Consider a monomial missed by more than \(s_a/2\)
members of child \(i\). It is missed in the parent, so in every
\(y_{i'}\) its coefficient equals that in \(Z_{i'}\). If the
monomial occurs in \(\Gamma\), only \(Z_i\) retains it and its
coefficient cancels in \(x=\Gamma+\sum_{i'}y_{i'}\). If it is
absent from \(\Gamma\), all the corresponding coefficients are
zero. In either case it is absent from \(x\) and from every
\(y_{i'}\) with \(i'\ne i\). Thus every monomial in \(x\) and
\(y_{-i}\) has at most \(\lfloor s_a/2\rfloor\) misses in the child.

With these choices, the masks are the parts of the map outputs
visible throughout the parent team.
\[
 y_i=Z_i^\circ,\qquad x=\Gamma+\sum_i y_i,\qquad
 w=A(x,y)^\bullet,\qquad w_i=A'(y_i,(x,w))^\bullet .
\]
The decompositions of \(A(x,y)\) and \(A'(y_i,(x,w))\)
are made across the same parent teams, after \(x,y\), and then
\(w\), have been defined. In particular, all masks are
visible throughout the parent. When the referee identity is
applied after this substitution, its transformed masks are
\[
\begin{aligned}
 \zeta=w+A(x,y)&=A(x,y)^\circ,\\
 \zeta_i=w_i+A'(y_i,(x,w))&=A'(y_i,(x,w))^\circ.
\end{aligned}
\]
In each equation the visible part used as a mask cancels over
\(\F_2\). Thus the referee's data consist of \(y_i=Z_i^\circ\)
and these common parts, all of which are functions of the common
interpolation lists at this step.

A function of \(\Gamma=x+\sum_i y_i\) is a function of \((x,y)\)
on the abstract inputs and can be decomposed by \eqref{eq:referee}.
Applying the substitutions gives one referee function of the
common interpolation data and one function of the child list
\((x,w,w_*,y_{-i})\) for each child \(i\). The cancellation bounds
the misses in \(x\) and \(y_{-i}\),
and the masks are visible throughout the parent. The degree of \(x\)
is at most \((1+2a)D_0\). Each \(y_i\) has degree at most \(D_0\)
because it is obtained by coefficientwise interpolation of
selected lists of that degree. These are total degrees in the
formal bits of the short-list construction. In a bilinear map,
each term multiplies one entry from each argument. Taking a
visible part in the interpolation changes coefficients and
preserves the degree bound. Thus
\[
\begin{aligned}
 \deg w
 &\le \deg A(x,y)
 \le (1+2a)D_0+D_0=(2+2a)D_0,\\
 \deg w_i
 &\le \deg A'(y_i,(x,w))
 \le D_0+(2+2a)D_0=(3+2a)D_0,
\end{aligned}
\]
where the degree of a list is the largest degree of its entries.
The monomials of degree greater than \(D_0\) are either inherited
from \(\Gamma\) or introduced in the masks. Both kinds are visible
throughout the parent. The child's degree bound is
\((3+2a)D_0=(1+2(a+1))D_0\), and its miss bound is
\(s_{a+1}=\lfloor s_a/2\rfloor\). This proves the invariant.

At depth \(j\) the invariant gives zero misses. Each leaf of the
subdivision has one player, who can evaluate every coordinate of
its list. Concatenate the common interpolation lists over all
subdivision paths in the batch to form its replacement list. For
any entering function, the referee summands over its subdivision
tree together give one function of the replacement list. Its
remaining summands are local to the singleton teams. In the next
merge, decompose only the function of the replacement list and
keep the local summands already obtained.

\smallskip
\noindent\textit{Example of successive batch indices.}
Suppose the padded array has three coordinates
\((i_1,i_2,i_3)\), each ranging over \([b_0]\). The first merge
fixes \((i_2,i_3)\) and replaces the \(b_0\) lists indexed by
\(i_1\) with one list for that pair. The second fixes \(i_3\)
and replaces the \(b_0\) lists indexed by \(i_2\) with one
list for \(i_3\). The third merges those last \(b_0\) lists.
Within each batch, subdivision acts on the teams assigned to
its lists. Local summands obtained during a batch stay with
their players, and only the replacement list goes to the
next merge.

\paragraph{Size and final publication.}
For a list of length \(\lambda\) at a subdivision position, the
child list consists of \(k_{\mathrm{ref}}\) blocks of length
\(\lambda\) and \(k_{\mathrm{ref}}+1\) masks of length at most
\(\lambda U\). The same bound on the sum of block lengths applies
to the selected lists and map outputs at that position, and each
coordinate contributes at most \(O(\log n)\) polynomials to the
common interpolation lists. There are at most \(k_{\mathrm{ref}}^a\)
positions at depth \(a\) in a batch, with a separate set of
polynomials at each position. Thus both a subdivision step and the
concatenation into a replacement list increase the length by at
most a fixed power of \(1+U+\log n\). The degree of the replacement
list is at most \((1+2j)D_0\). Starting with degree at most one,
these degree bounds and the constant number of merges keep both
the degrees and subdivision depths bounded. Hence every interim
length is at most \(m n^{o(1)}<n^{1/8}\) for large \(n\).
These upper bounds can be computed before requesting the maps,
so every requested length is in the range of
Lemma~\ref{lem:uniform-referee}.

When one replacement list remains, publish its entries by
assigning each monomial to one player that sees all its
factors. Such a player exists, because the degree is constant
and each formal bit is missed by at most \(\Delta\) players.
Each player broadcasts its partial XOR for each entry.
This costs at most \(qm n^{o(1)}\) bits. The final function
of the common data is assigned to one fixed player, completing
the splitting.

All the team choices, polynomial operations, and allocations
to viewers can be compiled without any formal bit values.
Polynomials have constant degree in polynomially many bits, so
their monomials can be stored explicitly and all the interpolation
systems solved with polynomial overhead. For evaluation, start
from the truth table of a requested function \(f\) of \(\Gamma\)
and form the table of \(f(x+\sum_i y_i)\) on the abstract
referee inputs. Apply the stored linear decomposition. Compose
each referee function with its linear expressions in the
replacement list and recurse on the child functions. After the
last merge, evaluate the final function of the published list
and the requested local summands. For every summand this
composition uses only its designated player's formal bits
and the broadcast values. The number of merges and
subdivision depths is constant, and all expansions and
truth-table operations have size polynomial in \(n\) and in
the largest referee truth-table size. None of the schedules
needs the truth tables for all possible public transcripts.

\subsection{Sharing a level of gates}

For the recursion, consider a family of gate occurrences in
a forest, using the same \(n\) input bits. The root call requests
only the root gate. At each call, a current player sees a
designated subset of the input coordinates. The goal is to
produce one share per current player for each requested gate
after the call's messages have been sent, with the shares
XORing to that gate's value. The recursive groups below keep the
player count between fixed powers of \(n\) and keep a constant
upper bound on how many players miss each input bit. Insert unary
identity gates above shallower leaves until all leaves lie at the
same depth, at most \(h\). A tree consisting of a single leaf
can be treated as a one-input identity gate. Extra argument
positions up to \(m\) may be set to zero and ignored by the
gate. They require no child subtrees. Padding costs at most a
factor depending on \(h\) in the number of vertices. In the
bounds below use \(B\) large enough to bound the padded vertex
count by \(n^B\), increasing the fixed original exponent if needed.
Within a recursive call, the requested child occurrences are roots
of disjoint subtrees of the padded tree. If a subtree is requested
in several different calls, each such call is counted separately.
At the bottom, each argument list consists of variables or constants,
so the short-list construction splits the application of the gate's
truth table into the required shares.

The recursion changes which teams act as players. At every level
the public board is available, and a team uses the intersection
of its members' views.
\begin{center}
\begin{tabular}{@{}p{0.24\linewidth}p{0.65\linewidth}@{}}
\textbf{Player or team} & \textbf{View and role} \\
\hline
Original player \(i\) &
Sees \(z,x_{-i}\) and sends bits on the public board. \\
Current player &
Uses the designated input coordinates of the current call.
At the root these are the original views. At a child call
each current player represents a team from its parent call. \\
Child team \(U_b(S,s)\) &
Acts as one player in the recursive call for slot \(S\) and
restriction \(s\). After that call every member can evaluate the
share indexed by \(b\) for the requested child argument. \\
Projected team &
Uses the products of child shares that every member can evaluate.
The short-list broadcast lets it evaluate its assigned local
terms in functions of the corresponding argument lists.
\end{tabular}
\end{center}

A nonbottom call proceeds in four steps.
\begin{enumerate}
\item \textbf{Obtain child shares.} Label the gate occurrences and
players, form the child teams, and recurse to obtain shares of the
requested gate arguments.
\item \textbf{Recover the arguments.} Use the matching identity to
express each argument as the XOR of two sums, as in
\eqref{eq:row-recovery}.
\item \textbf{Publish the first sum and split the second.} Broadcast
the first sum using products with common viewers. For the second,
group the remaining products by projection and use the short-list
construction to split functions of their sums among projected teams.
\item \textbf{Combine the shares.} Evaluate the gate's truth table as
an XOR of local terms by assigning each expanded product to a player
who can evaluate all its factors.
\end{enumerate}

We use the disjoint matching identity proved in
Section~\ref{sec:matching}. For a positive integer \(r\),
a power of two \(D\), \(\rho=D-1\), and \(\kappa=rD+\rho\),
let a slot \(S\) be an \(r\)-subset of \([\kappa]\).
Let \(\mathcal M\) range over matchings of \(D\) disjoint
slots, with \(I_{\mathcal M}\) the set of coordinates
outside their union. There are coefficients
\(g_{\mathcal M}\in\F_2\) such that, for bit tuples
\((z_S)_S\), \((\alpha_j)_{j\in[\kappa]}\) and a bit \(\sigma\),
\[
\begin{split}
G(z,\alpha)&=\sum_{\mathcal M}g_{\mathcal M}
              \alpha^{I_{\mathcal M}}\prod_{S\in\mathcal M}z_S,\\
G((z_S+\sigma\alpha^S)_S,\alpha)+G(z,\alpha)
 &=\sigma\alpha^{[\kappa]}.
\end{split}
\tag{3}\label{eq:matching-use}
\]
As before, \(\alpha^S=\prod_{j\in S}\alpha_j\).

\paragraph{Example with three coordinates.}
For \(r=1\) and \(D=2\), one has \(\kappa=3\).
Give each two-slot matching weight one. Each singleton slot lies
in two matchings, and the empty matching lies in all three. With
\(z_i=z_{\{i\}}\), the polynomial is
\[
G(z,\alpha)=\alpha_3z_1z_2+\alpha_2z_1z_3+\alpha_1z_2z_3.
\]
Under the substitution \(z_i\mapsto z_i+\sigma\alpha_i\), each
mixed term containing one \(z_i\) and one factor of \(\sigma\)
occurs twice and cancels over \(\F_2\). The three terms with two
factors of \(\sigma\) sum to
\(\sigma\alpha_1\alpha_2\alpha_3\), since \(\sigma^2=\sigma\).
The added copy of \(G(z,\alpha)\) cancels the terms with no
\(\sigma\), yielding the right-hand side of
\eqref{eq:matching-use} in this case.

\paragraph{1. Obtain child shares.}
For a nonbottom call with \(q\) current players, use fixed
large positive integers \(r,v,M,D\), with \(v\ge2\) and
\(D\) a power of two. The communication estimates below specify
their sizes. Let \(d\) be the least integer such that
\(q^d\ge n^{8B}\) and put
\[
 J=D(M-1)+1,\qquad
 a=\left\lfloor\frac{\log q}{2\kappa vM}\right\rfloor,\qquad
 K=\F_{2^a},\quad E=\F_{2^{ar}},\qquad
 u=2^{\lfloor a/J\rfloor}.
\]
Use Lemma~\ref{lem:field-construction} to construct \(E\)
as a degree-\(r\) extension of \(K\), with a fixed quotient
basis \((e_1,\ldots,e_r)\). Fix \(J\) distinct points of \(K\).
Their existence and the player-count bounds needed in the
recursive calls are checked below.

Label each gate occurrence, called a row, by a different
\(\kappa\)-tuple \(\zeta\) of polynomials in \(K[X,Y,Z]\)
whose individual degrees in \(X,Y,Z\) are below \(d,v,M\),
respectively. For large \(q\),
\(a\ge(\log q)/(4\kappa vM)\).
There are \(2^{a\kappa dvM}\ge q^{d/4}\ge n^{2B}\)
available row labels. Label a subset of the current players
by all tuples \((c,f_1,\ldots,f_\kappa)\) with \(c\in K\)
and \(f_j\in K[Y,Z]\) of individual degrees below \(v,M\).
There are \(|K|^{1+\kappa vM}\le q\) player labels, by
the upper bound on \(a\) and \(1+\kappa vM\le2\kappa vM\).
Unlabeled players may be assigned zero shares.

For \(S=\{j_1<\cdots<j_r\}\), pack an \(S\)-tuple \(s\)
of polynomials by
\(H_S(s)=\sum_{\ell=1}^r e_\ell s_{j_\ell}\).
Write \(H_S(\zeta)\) when applying this to \(\zeta|_S\).
Packing is coefficientwise injective over \(K\), and
commutes with specialization of a variable to an element
of \(K\). In the four-element example from
Section~\ref{sec:conventions}, a two-coordinate slot with
\(K=\F_2\) and basis \(1,\omega\) is packed as
\(s_{j_1}+\omega s_{j_2}\). Each coefficient of the resulting
polynomial stores the two original coefficients as its two
basis coordinates.
For each \(S\), each restriction \(s=\zeta|_S\)
that occurs, and each \(b\in E\), define a team \(U_b(S,s)\).
A labeled player \((c,f)\) belongs to this team if for at least
one of the chosen \(\beta\in K\) the polynomial
\[
 H_S(f)(Y,\beta)-H_S(s)(c,Y,\beta)
\]
is nonzero as a polynomial in \(E[Y]\) and vanishes at \(Y=b\).
The nonzero condition excludes identically zero differences, for
which every \(b\in E\) would pass the vanishing test.
With \(S,s\) fixed, a labeled player belongs to at most
\(J(v-1)\) such teams. Indeed, each nonzero difference has
degree at most \(v-1\) in \(Y\). To see that every team is
nonempty, fix a \(c\in K\) and unpack
\(H_S(s)(c,Y,Z)+(Y-b)\) on the coordinates in \(S\).
The resulting labels have the allowed degrees and give
difference \(Y-b\). The unused \(f_j\)'s can be set to zero.

For a fixed \(S,s\), regard the teams indexed by \(b\in E\)
as \(|E|\) new players. For an input bit missed by
\(\Delta'\) current players, a new player misses it only
if its team contains one of those players. At most
\(J(v-1)\Delta'\) of the new players therefore miss it by taking
the union of the teams containing any of the \(\Delta'\) players.
Recurse once on all the real child occurrences of the rows
with restriction \(s\), obtaining local shares indexed by \(b\)
for each of their argument values. A zero argument is given
all-zero shares. In a fixed argument position of a source
row \(\zeta'\), use \(a_{\zeta'}\) for the argument value
and \(\sigma_{S,b}(\zeta')\) for its share from this call with
\(s=\zeta'|_S\). Thus
\(\sum_{b\in E}\sigma_{S,b}(\zeta')=a_{\zeta'}\).
The share returned to the new player \(b\) is computable from
its input view and the previous board bits. Every member of
\(U_b(S,s)\) has that input view and the same board and can
therefore evaluate the share. Complete all child calls before
proceeding to the parent broadcasts.

\paragraph{2. Recover the arguments.}
Fix the target row \(\zeta\) and one argument position.
For each source row \(\zeta'\), let
\(\alpha_j=\ind_{\zeta_j=\zeta'_j}\). For this pair of
rows define
\[
 z_S=\sum_{\substack{b\in E:\\
              H_S(\zeta)(X,b,Z)=H_S(\zeta')(X,b,Z)}}
       \sigma_{S,b}(\zeta'),\qquad
 z'_S=z_S+a_{\zeta'}\alpha^S .
\]
The test under the sum is polynomial equality in \(E[X,Z]\).
The slot values \(z_S,z'_S\) here refer to the fixed pair of rows.
If the two restrictions to \(S\) agree, then \(z_S=a_{\zeta'}\)
and \(z'_S=0\). If they differ, then \(z'_S=z_S\).
Applying \eqref{eq:matching-use} with \(\sigma=a_{\zeta'}\)
and summing over all source rows gives
\[
 a_\zeta=\sum_{\zeta'}G(z,\alpha)+\sum_{\zeta'}G(z',\alpha).
 \tag{4}\label{eq:row-recovery}
\]
Here \(z,z',\alpha\) in each summand refer to that source row.
Only the term with \(\zeta'=\zeta\) has
\(\alpha^{[\kappa]}=1\), by uniqueness of the labels.

\paragraph{3. Publish the first sum and split the second.}
To publish the first sum, group the source rows by the key below
for each matching \(\mathcal M\) with \(g_{\mathcal M}=1\)
and each tuple \((b_S)_{S\in\mathcal M}\).
\[
 \bigl(\zeta'|_{I_{\mathcal M}},
       (H_S(\zeta')(X,b_S,Z))_{S\in\mathcal M}\bigr).
\]
The full key also records \(\mathcal M\) and the tuple of \(b_S\)'s.
For each key and each argument position, publish the XOR of
\(\prod_{S\in\mathcal M}\sigma_{S,b_S}(\zeta')\) over the
rows with that key. To publish a product, one viewer can be
designated in the intersection of the teams for all its
shares. Fix \(c\in K\) and, for each slot \(S\), unpack
\(H_S(\zeta')(c,Y,Z)+(Y-b_S)\) on its coordinates. This
specifies a valid player because the slots are disjoint.
The differences used in the team test are \(Y-b_S\) in
all those slots. For example, consider the factors from two
slots \(S_1,S_2\) of the product. Choosing the coordinates for
\(Y-b_{S_1}\) in \(S_1\) leaves the coordinates in \(S_2\)
free for \(Y-b_{S_2}\). The same player therefore lies in both
child teams and can evaluate both shares. Choosing the remaining
slots in the same way gives a viewer for the entire product.
Assign each product to such a viewer and have each current player
publish its partial XOR per key and argument position, with zero
for an empty contribution. Thus the schedule specifies the same
positions for every assignment.
For a fixed \(\zeta\), read the sum for its key at every
matching and root tuple. The schedule stores only keys attained
by source rows, and a lookup with no stored key returns zero,
the sum over the empty set of rows. Equality on the complement encodes
\(\alpha^{I_{\mathcal M}}\). Equality of the remaining key
coordinates encodes precisely the roots selected in \(z_S\).
Their sum is therefore the first sum in
\eqref{eq:row-recovery}.

\smallskip
\noindent\textit{Second sum.}
Expand \(G(z',\alpha)\) over matchings of weight one and root tuples.
The product occurrences that need to be retained have different
restrictions on every slot, equal evaluated polynomials at
the chosen \(b_S\) for each slot, and agreement on
\(I_{\mathcal M}\). This follows from \(z'_S=0\) at
agreeing slots and \(z'_S=z_S\) at differing slots. For
each retained occurrence, let
\(P_S=H_S(\zeta)-H_S(\zeta')\) in a slot \(S\) of its
matching. The coefficientwise injectivity of \(H_S\) ensures
\(P_S\ne0\). Choose a nonzero coefficient of \(P_S\)
when it is written in \(X,Y\). This coefficient is a
polynomial in \(Z\) of degree at most \(M-1\). Hence at most
\(M-1\) choices of \(\beta\) can make \(P_S(X,Y,\beta)\)
zero as a polynomial. There are \(D\) slots and \(J>D(M-1)\)
chosen points, so assign the occurrence to the first \(\beta\)
at which all these differences stay nonzero. Retaining
occurrences with their multiplicities implements the
\(\F_2\)-sum, even if distinct occurrences give the same product.

Since \(u^J\le|K|\), fix a single surjection
\(\theta:K\to[u]^J\) for the call, with coordinates indexed by
the chosen points. Fix a point \(\beta\) and group target rows
by their projected label \(s=(\zeta_j(X,Y,\beta))_j\).
Within group \((\beta,s)\),
define the projected team indexed by \(l\in[u]\) to consist
of the players satisfying
\[
 \theta(c)_\beta=l,\qquad f_j(Y,\beta)=s_j(c,Y)
 \quad\text{for each }j.
\]
The teams in this group are pairwise disjoint because each
\(c\) has one value of \(\theta(c)_\beta\). Each team is nonempty
by surjectivity and the choice \(f_j(Y,Z)=s_j(c,Y)\).

For each slot of a retained occurrence, the three evaluations
used in the team test are
\[
\begin{aligned}
P_S(X,Y,\beta)&\ne0 &&\text{in }E[X,Y],\\
P_S(c,Y,\beta)&\ne0 &&\text{in }E[Y]\text{ for good }c,\\
P_S(c,b_S,\beta)&=0 &&\text{for every }c\in K.
\end{aligned}
\]
The choice of \(\beta\) ensures the first condition. To obtain
the second, take a nonzero coefficient in \(Y\) of
\(P_S(X,Y,\beta)\). It has degree at most \(d-1\) in \(X\),
so at most \(d-1\) values of \(c\) can make the whole
polynomial in \(Y\) vanish. The last condition comes from
the earlier root choice, which gives
\(P_S(X,b_S,Z)=0\) as a polynomial in \(E[X,Z]\).
Every player of a projected team uses the target's
specialization \(f_j(Y,\beta)=\zeta_j(c,Y,\beta)\).
To follow the same two factors in a retained product, the
team membership test for each \(S\in\{S_1,S_2\}\) now uses
the difference
\[
H_S(f)(Y,\beta)-H_S(\zeta')(c,Y,\beta)=P_S(c,Y,\beta).
\]
If \(c\) avoids the bad values in both slots, each difference
is nonzero as a polynomial and vanishes at its respective
\(b_S\). Thus the player belongs to both child teams and can
evaluate both shares. Avoiding the bad values in every slot
gives membership in every \(U_{b_S}(S,\zeta'|_S)\) needed
for the product. Only the projected team indices
hit by \(\theta(c)_\beta\) for these bad values can miss
the product at any member. There are at most \(D(d-1)\)
such teams.

Use the short-list construction on the \(u\) projected teams
of each group, treating its product occurrences as formal bits.
For each target row, its list has one coordinate per argument
position, containing the XOR of the terms assigned to that
point. All lists have length \(m\); their entries are linear
forms in the formal product bits. The polynomials and visibility
conditions were fixed by the labels and previous subcall
descriptions. A projected team shares a product only when all
its members can evaluate it, as just proved. The number of
products is polynomial in \(n\) and \(D(d-1)\) is constant.
The output of this step is a common broadcast that allows
any function of any one such list to be split among the
projected teams.

\paragraph{4. Combine the shares.}
For a given row \(\zeta\), let \(g_\zeta:\F_2^m\to\F_2\)
be the gate's truth table, \(b_{\mathrm{pub}}\) the published
vector of first sums, and \(L_\beta\) the argument list for
projection point \(\beta\). By \eqref{eq:row-recovery},
the argument vector is \(b_{\mathrm{pub}}+\sum_\beta L_\beta\).
The point-indicator expansion of the gate output is
\[
 \sum_{(v_\beta)\in(\F_2^m)^J}
 g_\zeta\!\left(b_{\mathrm{pub}}+\sum_\beta v_\beta\right)
 \prod_\beta \ind_{L_\beta=v_\beta}.
\]
For any input, the product of indicators is one for exactly one
tuple, given by \(v_\beta=L_\beta\) at every point. The truth-table
entry at that tuple is therefore the value of the gate. Replace each indicator
by its XOR split into at most \(u\) local terms, one per
projected team. Distributing the product gives at most \(u^J\)
products for each of the \(2^{Jm}\) tuples, hence at most
\(2^{Jm}u^J\) expanded products per row. For fixed \(\zeta\), any
tuple of projected teams appearing in a resulting product
has a common viewer. The selected team indices, one per chosen
point, form a vector in \([u]^J\). Choose \(c\) mapping to this
vector under \(\theta\), and take
\(f_j(Y,Z)=\zeta_j(c,Y,Z)\). This player belongs to
every selected projected team for the row. The choice depends only
on the row and the tuple of team indices, so it can be stored for
the at most \(u^J\le |K|\) tuples per row. During evaluation,
assign each expanded product to its chosen player and XOR the
products at each player to obtain its share. This completes the
induction on gate levels.

\subsection{Communication, uniformity, and the local checks}

Let \(\delta=1/64\) and \(A_0=8B+1\). At the root,
\(n^\delta/2\le T\le n^\delta\). At a nonbottom call
\(d\log q\le8B\log n+\log q\) by the minimality of \(d\).
The definitions of \(|E|\) and \(u\) give \(|E|,u\le q\), so
all populations are at most \(T\) and \(d\log q\le A_0\log n\).
For the lower bounds, if \(\log q\ge4\kappa vM(J+1)\), then
\[
 a\ge\frac{\log q}{4\kappa vM},\qquad
 \left\lfloor\frac aJ\right\rfloor
 =\left\lfloor\frac{\log q}{2\kappa vMJ}\right\rfloor
 \ge\frac{\log q}{4\kappa vMJ}.
\]
In particular \(|K|\ge J\), and \(|E|,u\ge q^\nu\) for
\(\nu=(8\kappa vMJ)^{-1}\). For sufficiently large \(n\), the
root has at least \(n^{1/128}\) players. Applying the lower bound
through at most \(h\) child steps and one projection gives at
least \(n^\eta\) players in every call for
\(\eta=\nu^{h+1}/128\). To justify the induction, take \(n\)
large enough that \(\eta\log n\ge4\kappa vM(J+1)\). The bound
\(d\log q\le A_0\log n\) then gives \(d\le A_0/\eta\).

At the root each private input bit is missed by one player and
each public bit is seen by all players. The bound for input-bit
misses multiplies by at most \(Jv\) at each child step. At the
projected calls a product bit is missed by at most \(D(d-1)\)
teams. Thus all short-list calls have at least \(n^\eta\) players
and a constant miss bound.

The table bounds three counts per call up to factors depending
only on the fixed parameters. To express the bounds as powers
of \(n\), use \(a\le(\log q)/(2\kappa vM)\),
\(\kappa\ge rD\), and \(\rho/\kappa\le1/r\).
\begin{center}
\begin{tabular}{@{}p{0.24\linewidth}p{0.31\linewidth}p{0.35\linewidth}@{}}
\textbf{Count per call} & \textbf{Field-size bound} &
\textbf{Exponent of \(n\), at most} \\
\hline
Child calls & \(\lvert K\rvert^{rdvM}\) &
\(\dfrac{A_0}{2D}+o(1)\) \\[0.45em]
Public keys & \(\lvert K\rvert^{\rho dvM}\lvert E\rvert^{D+DdM}\) &
\(\delta+\dfrac{A_0}{2r}+\dfrac{A_0}{2v}+o(1)\) \\[0.45em]
Projected groups & \(\lvert K\rvert^{\kappa dv}\) &
\(\dfrac{A_0}{2M}+o(1)\)
\end{tabular}
\end{center}
For a child call, fixing a slot leaves \(r\) degree-bounded
polynomials to specify. A public key includes the matching
and roots. For each fixed matching it contains \(\rho\) full
coordinates, the \(D\) roots, and \(dM\) coefficients over
\(E\) for each evaluated slot polynomial. The root tuple
alone contributes at most \(q\le n^\delta\).
For projected groups, specializing \(Z\) leaves \(dv\)
coefficients per coordinate.

Let \(\tau=1/(1000(h+1))\). Choose \(D,r,v,M\) so that each of
\(A_0/(2D), A_0/(2r), A_0/(2v), A_0/(2M)\)
is at most \(\tau\). For example, take \(r=v=M=1000(h+1)A_0\)
and the least power of two \(D\ge r\). The choices are fixed as
\(n\) varies. The first row of the table gives at most
\(n^{h\tau+o(1)}\) gate-recursion calls in total. Each call
has at most \(n^{\delta+2\tau+o(1)}\) public keys costing at
most \(mq\) bits each, and at most \(n^{\tau+o(1)}\) projected
list calls costing \(mq n^{o(1)}\) bits each, where \(q\) is
the number of current players in the gate call. A bottom call
costs \(mq n^{o(1)}\) bits. Since \(m\le n^{1/10}\) and
\(q\le n^\delta\), the resulting bound before the root broadcast is
\[
 n^{1/10+2\delta+(h+2)\tau+o(1)}
 \ \le\ n^{1/10+2\delta+1/100+o(1)}.
\]
The exponent on the right is strictly below \(1/3\), and the
final root broadcast adds \(T\le n^\delta\) bits. Hence the full
schedule has \(p\le n^{1/3}\) bits for sufficiently large \(n\).

All choices in the construction are effective. Fields
and bases are obtained by the finite search in
Lemma~\ref{lem:field-construction}. Labels, restrictions,
roots, and projected groups are enumerated in fixed orders
over spaces of polynomial size. The coefficients of
\eqref{eq:matching-use} are computed in a constant-size
linear system, as in Section~\ref{sec:matching}. The
structural lists and assignments to viewers can be compiled
in polynomial time by enumerating the product occurrences. For
example, an occurrence in the second sum is specified by a target
and source row, an argument position, a matching, and a root tuple.
Per call there are at most \(n^{2B}\) row pairs, \(m\) argument
positions, a constant number of matchings, and at most
\(|E|^D\le q\) root tuples. Short-list monomial degrees are bounded
by constants. Choose a representative of each team in a fixed
order and descend through the chain of representatives until an
original player is specified. This assigns a sender to every
message position, even when the same original player represents
several teams.

When evaluating a message or a share, read the relevant earlier
board bits from the supplied prefix. The child calls precede
the parent broadcasts. A member of a team used for a product
has the input views required by the prescribed lower share
functions. It can evaluate those functions using the earlier
board bits even for a proposed prefix containing incorrect
messages. Likewise, each monomial used by the short-list
procedure evaluates only formal bits declared visible to its
viewer. The recursive requests that evaluate these bits end at
input coordinates in the original sender's view. The algebraic
proof of correctness uses the actual board, while the rules for
evaluating each position are defined on every prefix.

The accepted referee tables and the tables used in short-list
decompositions are indexed by abstract tuples of length at most
\(O(\lambda U^2)\) or by replacement lists of length \(m n^{o(1)}\).
Their sizes are at most \(2^{n^{1/8+o(1)}}\).
At a gate, the indicator expansion uses at most
\(2^{Jm}u^J\) products per row. These bounds also control the
work and number of recursive requests at a stage, including
sequential scans of the retained tables. The depth of nested
requests is bounded by a constant, since the gate height and
the number of merges and subdivision levels in a short-list
call are bounded. Multiplying the work bounds over these
stages gives \(2^{n^{1/8+o(1)}}\) time for a prescribed message
given its prefix and the compiled data. The initial search for
the referee arrays costs \(2^{n^{3/8+o(1)}}\), which bounds
the total compilation time. Both bounds allow fixed polynomial
overhead on a fixed number of tapes. The evaluation reads only
the supplied prefix, regardless of the number of possible
transcripts.

Finally broadcast the \(T\) root shares. For a proposed
transcript \(\pi\), let \(Y_i\) check every position where
original player \(i\) is the designated sender. It
recomputes the bit using its own view and the proposed
prefix and accepts that position exactly if the bit matches.
One fixed player also checks that the XOR of the final
\(T\) bits of \(\pi\) is one. These checks are defined for
every proposed prefix. The full check for a player costs
at most a polynomial factor times the per-message time,
since there are at most \(n^{1/3}\) positions. Both
compilation and the full checks therefore fit in
\(2^{\sqrt n}\) time for large \(n\). The first-differing-bit
argument following the lemma then gives \eqref{eq:transcript}.

\section{The disjoint matching identity}\label{sec:matching}

We prove the identity \eqref{eq:matching-use} used to recover
gate arguments in Section~\ref{sec:transcript}. Expanding the
identity gives a system of coefficient conditions on unordered
matchings. We solve it by first assigning weights to ordered
matchings, with a consistency equation for deletion at each
position. The existence of these weights follows by filling
cycles in a complex of colored matchings. All chain coefficients
and weights in this section are over \(\F_2\).

\begin{lemma}[Disjoint matching identity]\label{lem:disjoint-matching}
Let \(r\) be a positive integer, let \(D\ge1\) be a power of two, and put
\(\kappa=rD+D-1\). A slot is an \(r\)-subset of \([\kappa]\),
and a matching is a collection of pairwise disjoint slots.
For the bit tuples \(z=(z_S)_S\), indexed by slots, and
\(\alpha=(\alpha_i)_{i\in[\kappa]}\), write
\(\alpha^A=\prod_{i\in A}\alpha_i\) with \(\alpha^\varnothing=1\).
There are coefficients \(g_{\mathcal M}\in\F_2\) indexed by
matchings of size \(D\) such that
\[
 G(z,\alpha)=
 \sum_{|\mathcal M|=D}g_{\mathcal M}\,
 \alpha^{[\kappa]\setminus\bigcup_{S\in\mathcal M}S}
 \prod_{S\in\mathcal M}z_S
\]
satisfies
\[
 G((z_S+\sigma\alpha^S)_S,\alpha)+G(z,\alpha)
       =\sigma\alpha^{[\kappa]}
\]
for all such \(z,\alpha\) and all bits \(\sigma\).
The coefficients can be found by
solving a finite linear system over \(\F_2\) depending only on
\(r,D\).
\end{lemma}

\paragraph{Coefficient conditions.}
It suffices to give the size-\(D\) matchings total weight one and
to make the sum of the weights extending each nonempty proper
submatching zero. In a single equation, for each matching
\(\mathcal L\) of size less than \(D\), we require
\begin{equation}\tag{C}\label{eq:matching-coefficients}
 \sum_{\substack{|\mathcal M|=D\\\mathcal M\supseteq\mathcal L}}
     g_{\mathcal M}=\ind_{\mathcal L=\varnothing}.
\end{equation}
The empty matching gives the total-weight condition.

In the first copy of \(G\), a summand indexed by \(\mathcal M\)
expands by choosing either \(z_S\) or \(\sigma\alpha^S\) for
each \(S\in\mathcal M\). The choice retaining every \(z_S\)
cancels the summand from the second copy. If the slots for which
we retain \(z_S\) form a proper submatching \(\mathcal L\), the
remaining monomial is
\[
 \sigma^{D-|\mathcal L|}
 \alpha^{[\kappa]\setminus\bigcup_{S\in\mathcal L}S}
 \prod_{S\in\mathcal L}z_S .
\]
The \(\alpha\)-indices supplied by the omitted slots and the
indices outside all slots of \(\mathcal M\) are disjoint. Their
union is the complement of \(\bigcup_{S\in\mathcal L}S\).
Thus each size-\(D\) matching extending \(\mathcal L\) supplies
the same monomial once, with weight \(g_{\mathcal M}\). Its
coefficient is their sum.
Under \eqref{eq:matching-coefficients}, every nonempty proper
submatching has coefficient zero, leaving
\(\sigma^D\alpha^{[\kappa]}\) from the empty one.
For a bit \(\sigma\), this is \(\sigma\alpha^{[\kappa]}\).

The colored matching complex will supply weights that satisfy
\eqref{eq:matching-coefficients}. In that complex, a boundary
equation can express the sum of weights over the ways of adding
a missing color. We first prove the filling property needed to
solve those boundary equations.

\paragraph{Chains and unions.}
A simplicial complex here is a finite collection of vertex sets,
called faces, that contains the empty face and is closed under
taking subsets. The dimension of a face is its cardinality minus
one. For a complex \(K\), a \(q\)-chain is a formal sum of its
\(q\)-dimensional faces with coefficients in \(\F_2\). These
chains form a vector space \(C_q(K)\) with the faces as a basis.
In dimension \(-1\) the empty face is the single basis vector,
and the zero chain is the sum with no terms. Set \(C_{-2}(K)=0\).

The boundary map \(\partial:C_q(K)\to C_{q-1}(K)\) sends a
nonempty face to the sum of the faces obtained by deleting one
vertex, and sends the empty face to zero. Each term obtained
by deleting two distinct vertices occurs twice, so
\(\partial^2=0\). A \(q\)-chain \(c\) is a cycle if \(\partial c=0\),
and a \((q+1)\)-chain \(b\) fills \(c\) if \(\partial b=c\). Say that
\(K\) \emph{fills through dimension \(s\)} if every cycle in
dimension \(-1\le q\le s\) has a filling. The boundary of any
vertex is the empty face. Consequently, filling through \(-1\)
is equivalent to having a vertex.

\begin{lemma}[Filling a union]\label{lem:matching-union}
Let \(t\ge-1\) be an integer, and let \(L_1,\ldots,L_m\) be a nonempty
finite family of subcomplexes of a common complex. Suppose
that for \(1\le b\le\min(m,t+2)\), every intersection of
\(b\) members fills through \(t+1-b\). Then their union
fills through \(t\).
\end{lemma}

\begin{proof}
First consider two complexes \(P,Q\) which fill through
\(t\ge0\), and whose intersection fills through \(t-1\).
For a cycle \(c\in C_q(P\cup Q)\), \(0\le q\le t\),
assign each face in its support to one of the two
complexes containing it and write \(c=c_P+c_Q\).
Then \(\partial c_P=\partial c_Q\), since \(\partial c=0\)
and the coefficients are over \(\F_2\). Every face with nonzero
coefficient in this common boundary lies in both complexes, and
\(\partial^2=0\) makes it a cycle in \(P\cap Q\). Its dimension is
\(q-1\), in the range \([-1,t-1]\).
By the intersection hypothesis there is a chain
\(b\in C_q(P\cap Q)\) with \(\partial b=\partial c_P\).
The chains \(c_P+b\) and \(c_Q+b\) are cycles in \(P\)
and \(Q\), respectively, so each has a filling. The sum of
those fillings has boundary \((c_P+b)+(c_Q+b)=c\). In degree
\(-1\), a vertex of \(P\) fills the empty face in the union.

\smallskip
\noindent\textit{Example of gluing two triangular fillings.}
Take \(P\) and \(Q\) to consist of the triangles \(123\) and
\(134\) and their respective faces, sharing the edge \(13\).
Write \(12\) for the unordered edge with endpoints \(1,2\),
and likewise for the other edges. Split the square cycle into
\(c_P=12+23\) and \(c_Q=34+14\).
Both paths have boundary \(1+3\), which is the boundary of
the shared edge \(b=13\). Thus
\[
c_P+b=\partial(123),\qquad c_Q+b=\partial(134).
\]
Adding these boundaries cancels the two copies of \(13\),
so the sum of the two filled triangles has the square cycle
as its boundary.

For the general assertion, use induction on \(t\), with a
second induction on the number \(m\) of complexes at each
fixed \(t\). When \(t=-1\), the hypothesis provides a vertex
in each member. For \(t\ge0\) and \(m=1\) the assertion is
the hypothesis for one complex. In the remaining case put
\(P=\bigcup_{i<m}L_i\) and \(Q=L_m\). The two inductions
provide the two ingredients for gluing.
\begin{enumerate}
\item \textbf{Fewer complexes at dimension \(t\).}
The family defining \(P\) inherits the intersection hypotheses
at dimension \(t\), so the induction on \(m\) gives filling through
\(t\) for \(P\). The hypothesis for one complex gives filling through
\(t\) for \(Q\).
\item \textbf{Lower dimension in the intersection.}
Write \(P\cap Q=\bigcup_{i<m}(L_i\cap L_m)\). For a set
\(B\subseteq[m-1]\) of size \(b\),
\[
 \bigcap_{i\in B}(L_i\cap L_m)
    = L_m\cap\bigcap_{i\in B}L_i .
\]
There are \(b+1\) original complexes on the right. For
\(1\le b\le\min(m-1,t+1)\), the hypothesis therefore gives
filling through \(t+1-(b+1)=t-b\), which is exactly
\((t-1)+1-b\) for the family of intersections on the left.
The outer induction at dimension \(t-1\) now gives filling
through \(t-1\) for their union \(P\cap Q\).
\end{enumerate}
With these bounds on \(P\), \(Q\), and \(P\cap Q\), the
two-complex argument gives filling through \(t\) for \(P\cup Q\).
\end{proof}

\begin{lemma}[Filling colored matchings]\label{lem:matching-filling}
For positive integers \(r,j,N\), let \(K(j,N)\) have vertices
\((i,A)\) with \(i\in[j]\) and \(A\subseteq[N]\),
\(|A|=r\). Its faces have distinct colors \(i\) and
pairwise disjoint underlying sets \(A\). If the integer \(s\) satisfies
\(-1\le s\le j-2\) and \(N\ge rj+s+1\), then
\(K(j,N)\) fills through dimension \(s\).
\end{lemma}

\begin{proof}
Induct on \(j\). The case \(s=-1\) holds because
\(N\ge rj\ge r\), which gives a vertex. This covers all
allowed \(s\) when \(j=1\). Suppose \(s\ge0\), so \(j\ge2\).

\smallskip
\noindent\textit{Filling a single star.}
For a vertex \(v\), its star consists of the faces
\(\tau\) for which \(\tau\cup\{v\}\) is a face. Define a linear
map \(P\) on the star's chains by adjoining \(v\) to each basis
face that omits it and sending each face that contains it to zero.
If \(v\notin\tau\), removing \(v\) from \(\tau\cup\{v\}\) gives
\(\tau\), while removing each other vertex gives the terms of
\(P\partial\tau\). Hence \(\partial P\tau=\tau+P\partial\tau\).
This also holds for the empty face. If \(v\in\tau\), then
\(\partial P\tau=0\) and the only term of \(\partial\tau\) on
which \(P\) is nonzero is \(\tau\setminus\{v\}\), which \(P\)
sends back to \(\tau\). Thus \(\partial P+P\partial\) is the
identity, so every cycle \(c\) in the star is filled by \(Pc\).

The stars of the color \(j\) vertices cover \(K(j,N)\).
A face that uses color \(j\) belongs to the star of that
vertex. A face without color \(j\) uses at most
\(r(j-1)\) ground elements, leaving at least \(r\)
elements from which to choose a compatible vertex of color \(j\).
Attach these stars in the lexicographic order of the sorted lists
of their underlying sets \(A\). The first star fills through \(s\).
To apply the two-complex argument at each subsequent attachment,
we show that the new star meets the preceding union in a complex
that fills through \(s-1\).

A face in this intersection has no color \(j\) vertex.
A face in the star that contains such a vertex must contain
\((j,A)\), and then it belongs to no other color \(j\)
star. A face without color \(j\) belongs to the intersection exactly
when its underlying sets are disjoint from \(A\) and from some
earlier \(r\)-set \(A'\). At the first position where their sorted
lists differ, the entry \(x\) of \(A'\) is smaller than the entry
of \(A\). It cannot be in \(A\), since the earlier entries
agree and the later entries of \(A\) are larger. In particular,
\(x<\max A\). Thus every face in the overlap avoids \(A\) and
at least one such \(x\). Conversely, for any \(x\notin A\)
with \(x<\max A\), the set \((A\setminus\{\max A\})\cup\{x\}\)
is earlier than \(A\). A face avoiding both \(A\) and \(x\)
therefore belongs to the overlap. This gives the union
description
\[
 \operatorname{st}(j,A)\cap\bigcup_{A'<A}\operatorname{st}(j,A')
   =\bigcup_{\substack{x\in[N]\setminus A\\x<\max A}}L_x,
\]
where \(\operatorname{st}(j,A)\) denotes the star of \((j,A)\),
and \(L_x\) is the complex with colors in \([j-1]\) and ground
set \([N]\setminus(A\cup\{x\})\), with the same disjointness
rule for faces. There is at least one eligible \(x\) whenever
\(A\) is other than the first set.

\begin{samepage}
\noindent\textit{Example of a star overlap.}
Take \(r=2\) and \(A=\{2,4\}\). The eligible extra
elements are \(1\) and \(3\). Replacing \(4\) by these elements
gives the earlier sets \(\{1,2\}\) and \(\{2,3\}\), respectively.
The pieces \(L_1,L_3\) forbid \(\{1,2,4\}\) and \(\{2,3,4\}\).
A face belonging to both must therefore avoid \(\{1,2,3,4\}\).
For \(j=2\) and \(N=5\), these two pieces each contain the empty
face and one vertex, \((1,\{3,5\})\) and \((1,\{1,5\})\),
respectively. Their union has vertices and thus fills through
\(-1\), as needed when \(s=0\).\par
\end{samepage}

In general, an intersection of \(b\) pieces excludes the \(r\)
elements of \(A\) and the \(b\) distinct extra elements.
After relabeling the remaining ground elements, it is
\(K(j-1,N-r-b)\). For \(1\le b\le s+1\), we have
\[
 -1\le s-b\le (j-1)-2,
 \qquad N-r-b\ge r(j-1)+(s-b)+1.
\]
It therefore fills through \(s-b\) by induction on \(j\).
For \(t=s-1\), Lemma~\ref{lem:matching-union} asks for intersections
of up to \(t+2=s+1\) pieces to fill through \(t+1-b=s-b\).
The preceding bounds therefore show that the overlap fills
through \(s-1\). Since each star fills through \(s\), the
two-complex argument shows inductively that the union after each
attachment fills through \(s\). The stars cover \(K(j,N)\),
which completes the induction on \(j\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:disjoint-matching}]
Let \(\mathcal T_j\) be the set of ordered \(j\)-tuples of
pairwise disjoint \(r\)-subsets of \([\kappa]\), for
\(0\le j\le D\). Thus \(\mathcal T_0\) contains only the empty
tuple. We construct weights \(w_j:\mathcal T_j\to\F_2\) with
\(w_0(\varnothing)=1\). For each \(1\le j\le D\), let
\(\operatorname{del}_i\) delete position \(i\) and retain the
order of the other entries. We require the following identity
for every \(B\in\mathcal T_{j-1}\) and every \(i\in[j]\).
\[
 \sum_{\substack{A\in\mathcal T_j\\
                  \operatorname{del}_i A=B}} w_j(A)
       =w_{j-1}(B)\qquad (i\in[j]).
 \tag{M}\label{eq:matching-deletion}
\]
Inductively assume the weights have been constructed through level
\(j-1\). Form a \((j-2)\)-chain \(c_j\) in \(K(j,\kappa)\).
Each face of this dimension has \(j-1\) vertices, so it omits
one color. Give it coefficient \(w_{j-1}(B)\), where \(B\)
lists its underlying sets in increasing color order. For \(j=1\),
this means the empty face of weight one.

The chain \(c_j\) is a cycle. For \(j=1\), the boundary of
the empty face is zero. For \(j\ge2\), fix a \((j-3)\)-face
whose ordered list of slots is \(B\). It has \(j-2\) vertices
and omits two colors. To compute its coefficient in \(\partial c_j\),
consider adjoining a vertex of either omitted color. For one fixed
choice of color, its rank among the resulting \(j-1\) colors determines
a fixed insertion position \(i\). The compatible choices of a
new slot are in bijection with the tuples \(A\in\mathcal T_{j-1}\)
with \(\operatorname{del}_i A=B\). The sum of their weights is
\(w_{j-2}(B)\) by \eqref{eq:matching-deletion} at level \(j-1\).
The other color gives the same weight, potentially at a different
insertion position. The two contributions cancel in \(\F_2\).

Since \(\kappa=rD+D-1\ge rj+j-1\), Lemma~\ref{lem:matching-filling}
with \(s=j-2\) gives a \((j-1)\)-chain in \(K(j,\kappa)\) that fills
\(c_j\). Every \((j-1)\)-face uses all \(j\) colors
and corresponds to an ordered tuple \(A\in\mathcal T_j\), with
position equal to color. Set \(w_j(A)\) to its coefficient in the
filling. The boundary coefficient at a face omitting color \(i\)
is the sum of these weights over the extensions obtained by adding
color \(i\). For the ordered tuple \(B\) of that face, this is
exactly the left side of \eqref{eq:matching-deletion}, while the
coefficient in \(c_j\) is \(w_{j-1}(B)\). Finally, for a fixed
deletion position, each tuple \(A\) has one image \(B\). Summing
\eqref{eq:matching-deletion} over \(B\) therefore shows that the
total weight equals the total weight at the preceding level,
which is one by induction from \(w_0\).

\smallskip
\noindent\textit{Deletion in the three-coordinate example.}
Take \(r=1,D=2,\kappa=3\) as in the matching example in
Section~\ref{sec:transcript}. Identify a singleton slot with
its unique coordinate. Give each of the three singletons
weight one under \(w_1\). These weights sum to one over
\(\F_2\), as required by deletion to the empty tuple.
Give the ordered pairs \((1,2),(2,3),(3,1)\) weight one
under \(w_2\), and all other ordered pairs weight zero.
Deleting the first position leaves \(2,3,1\) once each,
and deleting the second leaves \(1,2,3\) once each. In
\(K(2,3)\) these ordered pairs are three edges, each joining
a color-1 vertex to a color-2 vertex. Every colored vertex
appears once in their boundary, so the boundary is the
chain \(c_2\) prescribed by \(w_1\). Forgetting the order
gives weight one to each of the three unordered pairs.

For a matching \(\mathcal M\) of size \(D\), set
\[
 g_{\mathcal M}=\sum_{A\text{ an ordering of }\mathcal M}w_D(A).
\]
The sum of all \(g_{\mathcal M}\) is one.
Fix a nonempty matching \(\mathcal L\) of size \(j<D\).
In an ordered \(D\)-tuple containing \(\mathcal L\), the slots
of \(\mathcal L\) occupy a unique \(j\)-set of positions \(I\).
They appear in some order \(B\) when read in increasing position.
Fix \(I\) and \(B\). To sum the weights of the tuples consistent
with these choices, delete the positions outside \(I\) in decreasing
order. At each deletion, for every fixed remaining tuple the sum
over the possible deleted slots is its weight at the preceding
level by \eqref{eq:matching-deletion}. All kept slots retain
their relative order. After \(D-j\) deletions, the remaining tuple
is exactly \(B\), so the sum is \(w_j(B)\) for every choice of
\(I\). Grouping all the ordered tuples by \(I\) and \(B\) yields
\[
 \sum_{\substack{|\mathcal M|=D\\\mathcal M\supseteq\mathcal L}}g_{\mathcal M}
   =\binom Dj\sum_{B\text{ an ordering of }\mathcal L}w_j(B)
   =0.
\]
The last equality holds because \(D\) is a power of two. Repeated
squaring in \(\F_2[X]\) gives \((1+X)^D=1+X^D\), so the
coefficient \(\binom Dj\) is zero in \(\F_2\) for \(0<j<D\).

\smallskip
\noindent\textit{Example of the position factor.}
For \(D=4\) and a submatching with two slots, fix one
order \(B\) of those slots. Place the two slots in any of
the \(\binom{4}{2}=6\) pairs of positions, putting them in
the order prescribed by \(B\). For instance, when the slots of \(B\)
occupy positions 1 and 3, sum first over position 4 and then
over position 2. The first sum gives a level-three weight, and
the second gives \(w_2(B)\). The same result holds for each of
the six position choices, so their sum is zero over \(\F_2\).
The other order of the two slots has the same sixfold factor.

The total weight handles the empty matching in
\eqref{eq:matching-coefficients}, and the position count handles
each nonempty proper submatching. This proves the identity,
including \(D=1\), when only the empty matching condition is
required. For the algorithmic claim, use one unknown per size-\(D\)
matching and one equation \eqref{eq:matching-coefficients} per
smaller matching. The constructed weights establish consistency.
Enumerate these matchings in a fixed order and solve the system
over \(\F_2\) by Gaussian elimination, setting free variables to
zero. The resulting coefficients satisfy the same identity. The
system and its solution time depend only on \(r,D\), as required
for Section~\ref{sec:transcript}.
\end{proof}

\section{Exact summation by subset convolution}\label{sec:summation}

\begin{lemma}\label{lem:sum}
Let \(t\ge 0\), \(T=2^t\), \(L\ge1\), \(b\ge1\), and \(M_0\ge2\)
be integers, and let \(x=(x_1,\dots,x_T)\) with \(x_i\in\{0,1\}^L\).
Write \(x_{-i}\) for the tuple with word \(i\) deleted.
Given the tables of the functions
\[
Y_i(x_{-i},\lambda)\in R=\mathbb Z/M_0\mathbb Z,
\qquad \lambda\in\{0,1\}^b,
\]
with one entry for every pair \((x_{-i},\lambda)\), one can
compute the entire table
\[
S(x)=\sum_{\lambda\in\{0,1\}^b}\prod_{i=1}^T Y_i(x_{-i},\lambda)
\]
over \(R\), with one entry for each \(x\), in
\(2^{TL}\poly(TL,\log M_0)\) time, provided
\(L\ge 2^{16}T^{11}b\). The algorithm is deterministic. The number
of tapes and the exponent of the polynomial overhead are independent
of the instance parameters.
\end{lemma}

\begin{proof}
All table operations are over \(R\). We reduce the number of words
by pairing them. At a pairing step, a prefix of the first word encodes
a subset \(C\), called a selector. The selector tells us how to decode
each paired word into two original suffixes. The convolution will
combine a left factor using selector \(C_1\) and shared index \(\lambda\)
with a right factor using selector \(C_2\) and index \(\mu\). For an
output selector \(C\) satisfying the admissibility condition below,
the terms fall into three cases.
\begin{center}
\begin{tabular}{@{}l p{0.58\linewidth}@{}}
\textbf{Indices and selectors} & \textbf{Contribution} \\
\hline
\(\lambda\ne\mu\) &
Admissibility of \(C\) excludes the product from the convolution. \\
\(\lambda=\mu,\ C_1\ne C_2\) &
The product can occur. A recursive call computes the sum of these
terms, which is subtracted. \\
\(\lambda=\mu,\ C_1=C_2\) &
The subset conditions force \(C_1=C_2=C\). These terms give the
desired sum.
\end{tabular}
\end{center}
The coordinate permutations ensure that every correction term still
omits a common set of bits in each paired word. This is what lets the
correction use the same recursion.

\paragraph{Recursive instances and the base case.}
An instance has a power-of-two number \(K\) of words of length \(l\),
an index \(\lambda\in\{0,1\}^a\) with \(a\ge1\), and one factor
for each word.
The output table has \(2^{Kl}\) entries, each the sum over \(\lambda\)
of the product of the \(K\) factors at that tuple of words. For each
index the instance specifies \(S_\lambda\subseteq[l]\) of size at
least \(s\). At that index the \(i\)-th factor omits the coordinates
in \(S_\lambda\) of its own word. Its table is indexed by the other
\(K-1\) words and by the remaining coordinates of word \(i\).
The omission set may vary with the index, but at a fixed index the
same set of positions works in every factor's own word. At the root
\((K,l,a,s)=(T,L,b,L)\), with \(S_\lambda=[L]\) for every
\(\lambda\). The bounds along a branch below ensure
\(s\ge 2^{14}a\) throughout the recursion.

For a table \(f\) indexed by subsets of a finite set \(E\), write
\(\widehat f(Q)=(\mathcal Zf)(Q)=\sum_{U\subseteq Q}f(U)\)
for its zeta transform.
For each \(j\in E\), add the entry at \(Q\setminus\{j\}\) to the
entry at \(Q\) whenever \(j\in Q\). After processing a set of
positions, the entry is the sum of the original values at sets
obtained by deleting any subset of those positions from \(Q\).
Undo the passes in reverse order, subtracting instead of adding
since each source entry was unchanged during its pass. This gives
the M\"obius transform
\[
(\mathcal Z^{-1}g)(Q)
 =\sum_{U\subseteq Q}(-1)^{|Q\setminus U|}g(U).
\]
This formula follows by expanding the subtraction steps. The
transforms each use at most \(O((1+|E|)2^{|E|})\) ring operations.

When \(K=1\), identify a Boolean word with its set of one positions.
For each \(\lambda\), let \(f_\lambda\) denote the factor table
on subsets of \(E=[l]\setminus S_\lambda\), and put
\(c_\lambda=\mathcal Z^{-1}f_\lambda\) on that coordinate set. At
a full word with set of ones \(Q\), the factor value is
\(f_\lambda(Q\cap E)=\sum_{U\subseteq Q\cap E}c_\lambda(U)\).
Thus a coefficient is included in the sum for that word exactly when its
original coordinate set \(U\) is contained in \(Q\). Group the
coefficients by this subset key and add across \(\lambda\). There
are at most \(2^a2^{l-s}\le2^l\) coefficients before aggregation.
Insert zero for each missing subset key once, after aggregation.
The zeta transform of this single table gives the sum of the
factor values for every full word.

\smallskip
\begin{samepage}
\noindent\textit{Example with two omission sets.}
To illustrate the transforms, take one word with two coordinate
bits \(x_1,x_2\). For the first
index the factor is \(a_0+b_0x_1\), omitting \(x_2\). For
the second it is \(a_1+b_1x_2\), omitting \(x_1\). The first
M\"obius transform gives coefficient \(a_0\) at \(\varnothing\)
and \((a_0+b_0)-a_0=b_0\) at \(\{1\}\). The second gives
\(a_1\) at \(\varnothing\) and \(b_1\) at \(\{2\}\). Embed
the two coefficient tables on the same coordinate set and add.
The entries at \(\varnothing,\{1\},\{2\},\{1,2\}\) are then
\(a_0+a_1,b_0,b_1,0\), respectively. The final zeta transform
sums the entries indexed by subsets of the full word's set of
ones, giving \(a_0+a_1+b_0x_1+b_1x_2\) at that word.\par
\end{samepage}

\paragraph{Selectors and coordinate permutations.}
For \(K\ge2\) set \(D=64(a+1)\), \(d=2D\), and \(r=d-1\).
We will use \(r\)-bit prefixes and identify the first word's prefix
with a selector. First associate a length-\(D\) binary word to each
of the \(2^a\) indices, with any two words at Hamming distance at
least \(D/4\). For a uniform binary word on \(m\) positions, the
distance \(X\) from a fixed word counts independent disagreements
of probability \(1/2\), so \(\mathbb E 2^{-X}=(3/4)^m\). Markov's
inequality gives
\[
\Pr(X<m/4)\le 2^{m/4}(3/4)^m\le 2^{-m/8},
\]
where the last bound uses \(2^{3/8}(3/4)<1\).
For \(m=D\), fewer than \(2^a\) previously chosen words exclude at
most a fraction \(2^a2^{-D/8}<1\) of the candidates. Greedy enumeration
therefore finds the required words.

Partition \([d]\) into \(D\) fixed pairs. For each \(\lambda\), let
\(W_\lambda\subseteq[d]\) contain the position in each pair
specified by the corresponding binary word. Each disagreement
selects different positions in that pair and adds one element to
each directed difference. Hence \(|W_\mu\setminus W_\lambda|\ge D/4\)
for distinct indices.
Call \(C\subseteq[d]\) admissible if it meets every such directed
difference. A uniform subset misses a given difference with
probability at most \(2^{-D/4}\), so the fraction of inadmissible
subsets is at most \(2^{2a-D/4}<1/2\). Choose the first \(2^r\)
admissible subsets in a fixed order to form \(\mathcal C\). Because
\(r=d-1\), exactly half of the \(2^d\) subsets are needed. The
order chosen gives a bijection between \(r\)-bit strings and
\(\mathcal C\).

Let \(E_\lambda=S_\lambda\cap\{r+1,\dots,l\}\) be the omitted
positions that remain after fixing the prefixes. Thus
\(|E_\lambda|\ge s-r\).
For every \(C\in\mathcal C\), choose a binary string \(B_C\) on
\(\{r+1,\dots,l\}\) so that any two of these strings differ in at
least \(|E_\lambda|/4\) positions of \(E_\lambda\), for every
\(\lambda\). In a greedy search, one earlier string and one
\(\lambda\) exclude a fraction at most \(2^{-(s-r)/8}\) of the
candidates by applying the Hamming-distance bound on \(E_\lambda\).
Since \(a\ge1\), we have \(d\le256a\) and \(r<d\). The guard
\(s\ge2^{14}a\) gives \((s-r)/8>r+a\). A union bound over fewer
than \(2^r\) earlier strings and all \(2^a\) indices leaves a positive
fraction of candidates, so exhaustive enumeration finds a string
at each step. With polynomial work per test, the three enumerations
cost at most
\[
\bigl(2^{D+2a}+2^{d+2a}+2^{l+r+a}\bigr)\poly(Kl).
\]
The first enumerates up to \(2^D\) trials for each of the \(2^a\)
words and compares against at most \(2^a\) earlier words. The
second checks up to \(2^d\) subsets against the ordered pairs of
indices. The last counts at most \(2^r\) strings, \(2^{l-r}\)
trials per string, and \(2^{r+a}\) tests per trial. The guard gives
\(d+2a\le l\) and \(r+a\le l\), so all three exponents are at most
\(2l\le Kl\).

\paragraph{Decoding the paired words.}
Order the \(K\) words as \((x_1,y_1,\ldots,x_{K/2},y_{K/2})\).
Fix the length-\(r\) prefixes of all words except \(x_1\) in an
outer loop. For each pair use a new word \(z_i\) with positions
\((e,0),(e,1)\) for \(r<e\le l\). Its length is \(l'=2(l-r)\).
For a selector \(C\), give \(x_1\) the prefix encoding \(C\) and
decode the suffixes by
\[
x_i(e)=z_i(e,B_C(e)),\qquad y_i(e)=z_i(e,1-B_C(e)).
\]
For each \(e\), the two bits of \(z_i\) at that position are used
once each, so the decoding is a bijection between suffix tuples
for the fixed prefixes and \(C\) and tuples of the paired words.
For the rest of the pairing step all factors are evaluated at a
common tuple of paired words, which we suppress in the notation.
Let \(F_i(C,\lambda)\) and \(G_i(C,\lambda)\) be the parent
factors for \(x_i\) and \(y_i\) at the tuple decoded with selector
\(C\). Write \(F(C,\lambda)=\prod_i F_i(C,\lambda)\) and
\(G(C,\lambda)=\prod_i G_i(C,\lambda)\). The target at output
selector \(C\) is \(\sum_\lambda F(C,\lambda)G(C,\lambda)\).

\paragraph{Preparing the convolution.}
For fixed other prefixes, use the following arrays of values at
each tuple of new words:
\[
\begin{aligned}
A(U)&=\sum_{\substack{\lambda,\ C_1\in\mathcal C\\
                       C_1\cap W_\lambda=U}}F(C_1,\lambda),\
B(V)&=\sum_{\substack{\lambda,\ C_2\in\mathcal C\\
                       C_2\setminus W_\lambda=V}}G(C_2,\lambda),
\end{aligned}
\qquad U,V\subseteq[d].
\]
For each \(U\), one child instance with index \((\lambda,C_1)\)
computes the table of \(A(U)\) as the paired words vary. For an
index satisfying \(C_1\cap W_\lambda=U\), its \(i\)-th factor is
\(F_i(C_1,\lambda)\) and omits the coordinates
\((e,B_{C_1}(e))\) of \(z_i\) for \(e\in E_\lambda\), because these
are the omitted coordinates of the original word \(x_i\). For other
indices use zero factors. Likewise each \(V\) gives a child with
index \((\lambda,C_2)\) and factors \(G_i(C_2,\lambda)\) when
\(C_2\setminus W_\lambda=V\), again using zero factors elsewhere.
These omit \((e,1-B_{C_2}(e))\) of \(z_i\) for \(e\in E_\lambda\).
In either case, the omitted positions are common across the child
factors at that index and have size at least \(s-r\).

At each tuple of new words, compute
\[
H(C)=\sum_{U\sqcup V=C}A(U)B(V)
\qquad(C\subseteq[d]),
\]
where \(\sqcup\) specifies disjoint union. For \(0\le h\le d\) set
\(A_h(U)=\ind_{|U|=h}A(U)\) and \(B_h(V)=\ind_{|V|=h}B(V)\).
For each subset \(Q\) multiply
\(\sum_h\widehat A_h(Q)w^h\) by
\(\sum_h\widehat B_h(Q)w^h\) as polynomials over \(R\).
Apply M\"obius inversion to each coefficient as a function of \(Q\).
In the product at \(Q\) the term \(A(U)B(V)\) occurs at rank
\(|U|+|V|\) exactly when both \(U\) and \(V\) are contained in \(Q\).
Thus after inversion at \(C\) its coefficient at that rank is
\[
\sum_{U\cup V\subseteq Q\subseteq C}(-1)^{|C\setminus Q|}.
\]
The sum is zero when the interval is empty. When \(U\cup V=C\),
only \(Q=C\) contributes and the coefficient is one. When
\(U\cup V\subsetneq C\), the alternating signs sum to zero, by
choosing any element of \(C\setminus(U\cup V)\) and pairing terms
that differ by that element. Among pairs with union \(C\), selecting
rank \(|C|\) enforces \(|U|+|V|=|U\cup V|\), which is equivalent
to disjointness. The resulting entry is \(H(C)\).
There are \(O(d)\) coefficient tables in each transform and the
ordinary multiplication costs \(O(d^2)\) ring operations per subset.
The transforms and rank-polynomial multiplications thus take
\(O(d^2 2^d)\) ring operations per tuple and fixed prefix setting.

\begin{samepage}
\smallskip
\noindent\textit{Example of the two filters.}
Take \(C=\{1,2\}\) and track three products before applying the
selector conditions. The output rank is \(\lvert C\rvert=2\).
\begin{center}
\begin{tabular}{@{}l c p{0.52\linewidth}@{}}
\textbf{Product} & \textbf{Rank} & \textbf{Outcome at \(C\)} \\
\hline
\(A(\{1\})B(\{1\})\) & \(2\) &
Inversion cancels the contributions from \(Q=\{1\}\) and
\(Q=\{1,2\}\), which have weights \(-1\) and \(+1\). \\
\(A(\{1,2\})B(\{2\})\) & \(3\) &
Only \(Q=C\) contributes, so the product survives inversion.
Selecting rank \(2\) discards it. \\
\(A(\{1\})B(\{2\})\) & \(2\) &
Only \(Q=C\) contributes, and the rank is \(2\). The product
survives both filters.
\end{tabular}
\end{center}
\end{samepage}

\paragraph{Matching indices and correcting selectors.}
Suppose \(C\in\mathcal C\). In the expansion of \(H(C)\), if the
left index is \(\lambda\) and the right index is \(\mu\), then
\(C=U\sqcup V\subseteq W_\lambda\cup([d]\setminus W_\mu)\).
For \(\mu\ne\lambda\) this excludes \(W_\mu\setminus W_\lambda\),
contrary to admissibility.

\begin{samepage}
\noindent\textit{Example of the admissibility test.}
In \([4]\) take \(W_\lambda=\{1,3\}\),
\(W_\mu=\{2,3\}\), and \(C=\{1,2\}\). The set \(C\) meets
both directed differences for these two indices. The left
contribution with index \(\lambda\) and the right contribution
with index \(\mu\) can cover only
\(\{1,3\}\cup\{1,4\}=\{1,3,4\}\). They miss \(2\), the
element of \(W_\mu\setminus W_\lambda\) that belongs to \(C\).\par
\end{samepage}

Once the indices match, \(U\) is contained in \(W_\lambda\) and
\(V\) in its complement. Since their disjoint union is \(C\),
they must be \(C\cap W_\lambda\) and \(C\setminus W_\lambda\),
respectively. Thus the expanded terms are exactly
\[
F(C_1,\lambda)G(C_2,\lambda),\qquad
C_1\cap W_\lambda=C\cap W_\lambda,\qquad
C_2\setminus W_\lambda=C\setminus W_\lambda.
\]
Each triple occurs once in this expansion, since it determines
\(U\) and \(V\). When \(C_1=C_2\), the equations fix that common
selector on both parts of the partition of \([d]\), so it equals
\(C\). Conversely, \(C_1=C_2=C\) satisfies both equations for
every \(\lambda\) and gives the desired term for that index.

For each \(C\in\mathcal C\) make one correction call with index
\((\lambda,C_1,C_2)\) of length \(a+2r\). Use factors
\(F_i(C_1,\lambda)G_i(C_2,\lambda)\) when both subset conditions
hold and \(C_1\ne C_2\), and zero factors otherwise. This
represents each term of the correction because the ring is
commutative and \(\prod_i(F_iG_i)=(\prod_i F_i)(\prod_i G_i)\).
For a valid index the two factors are evaluated on the same
paired-word tuple. They decode it with \(C_1\) and \(C_2\),
respectively. In its own \(z_i\), the product factor omits the set
\[
 \bigl\{(e,B_{C_1}(e))\,\bigm|\, e\in E_\lambda,\
                         B_{C_1}(e)\ne B_{C_2}(e)\bigr\}.
\]
For each such \(e\), the first factor omits \((e,B_{C_1}(e))\)
and the second omits \((e,1-B_{C_2}(e))\). These are the same
coordinate because the two bits differ. For instance, if
\(B_{C_1}(e)=0\) and \(B_{C_2}(e)=1\),
the two omissions are \((e,0)\) and \((e,1-1)\), the same
position in the paired word. The two selector strings differ
in at least \(\lvert E_\lambda\rvert/4\) positions of
\(E_\lambda\), so these give a common omission set of size
at least \((s-r)/4\). Subtracting the correction from \(H(C)\)
leaves the terms with \(C_1=C_2=C\), which give the desired sum.
Every original tuple has a unique set of prefixes, hence a unique
output selector, and a unique paired-word encoding for those
prefixes. Decoding therefore writes each parent output entry once.

\begin{center}
\fbox{\begin{minipage}{0.90\linewidth}
\textbf{One recursive summation call}\par\smallskip
The input is \(K\) factors on \(K\) words of length \(l\), with
an \(a\)-bit shared index and an omission set of size at least
\(s\) for each index.
\begin{enumerate}
\setlength{\itemsep}{0pt}
\setlength{\parskip}{0pt}
\item For \(K=1\), aggregate the transformed coefficients and apply
one zeta transform to return the output table.
\item For \(K\ge2\), fix the prefixes other than the selector prefix,
and pair the word suffixes. For each prefix setting, compute the
arrays \(A\) and \(B\) and the correction tables by recursive calls
on \(K/2\) paired words of length \(2(l-r)\).
\item Convolve \(A\) and \(B\), subtract the correction at each
admissible \(C\), and decode the paired words and prefixes to
index the output by the original words.
\end{enumerate}
Each internal call halves the word count, and the total number
of entries across its child output tables is five times the size
of its own output table, as counted below.
\end{minipage}}
\end{center}

\paragraph{Bounds along a branch.}
In the calls for \(A\) and \(B\), append \(r\) required zero bits
to reach the correction index length. Each original index has exactly
one valid padding, so the sums are preserved. At all invalid indices,
including nonzero padding, take the factors to be zero and omit all
positions of their own words. For a valid index the omission set
in a call for \(A\) or \(B\) has size at least \(s-r\), and in a
correction call it has size at least \((s-r)/4\). We can therefore
use the same lower bound for all children. At depth \(i\), use
the lower bound \(s_i\) and index length \(a_i\) given by
\[
a_0=b,\qquad s_0=L,\qquad
r_i=128(a_i+1)-1,\qquad a_{i+1}=a_i+2r_i,\qquad
s_{i+1}=(s_i-r_i)/4.
\]
The \(s_i\) need only be real lower bounds on integer omission
counts. Since \(a_{i+1}+1=257(a_i+1)-2\), we have
\(a_{i+1}+1\le257(a_i+1)\).
To unroll the omission bound, multiply the step for \(s_{i+1}\)
by \(4^{i+1}\). Reserving \(r_i\) prefix positions then
subtracts \(4^i r_i\) from \(4^i s_i\). The \(4^i\) factor
and the \(257^i\) bound on the growth of \(r_i\) give the
factor \(1028^i\) in the estimates below.
\[
a_i+1\le257^i(b+1),\qquad
4^i s_i=L-\sum_{m<i}4^m r_m
 \ge L-128(b+1)\sum_{m<i}1028^m
 \ge L-b\,1028^i\ge L/2.
\]
The geometric sum is \((1028^i-1)/1027\), and
\(128(b+1)\le256b\) for \(b\ge1\). Since \(i\le t=\log T\)
and \(1028<2^{11}\),
we have \(1028^i\le T^{11}\). This explains the power
\(T^{11}\) in the initial guard \(L\ge2^{16}T^{11}b\),
which makes the accumulated loss at most \(L/2\). Since
\(a_i\le257^i(b+1)\le2b\cdot257^i\) and \(s_i\ge L/(2\cdot4^i)\),
we obtain
\[
\frac{s_i}{a_i}\ge \frac{L}{4\cdot1028^i b}\ge 2^{14}.
\]
The root has omission sets of size \(s_0=L\). If a constructed
node at depth \(i\) has omission sets of size at least \(s_i\),
then \(l\ge s_i>r_i\), so the prefix and selector construction is
valid and each child has omission sets of size at least \(s_{i+1}\).
The children have half as many words. At depth \(t\), there is one
word and the base case applies, including when \(t=0\) and the root
is a leaf. Correctness now follows back up the recursion, since the
child tables give the required convolution inputs and correction,
whose difference was proved to give the parent table.

\paragraph{Table sizes and time.}
At a node let \(Q_0=2^{Kl}\) be the number of output entries.
A child has \(2^{K(l-r)}\) output entries. For each of the
\(2^{(K-1)r}\) settings of the other prefixes there are
\(2^d\) calls for \(A\), \(2^d\)
for \(B\), and \(2^r\) corrections. The sum of the child output
sizes is exactly
\[
2^{(K-1)r}(2\cdot 2^d+2^r)2^{K(l-r)}=5Q_0,
\]
since \(d=r+1\).
The convolutions run at \(2^{(K-1)r}2^{K(l-r)}\) settings and
use \(2^d\poly(d,\log M_0)\) time per setting before accounting
for tape access. Their product is bounded by
\(Q_0\poly(Kl,\log M_0)\), since \(d=r+1\). A node's factor tables
contain at most \(K2^a2^{Kl-s}\le KQ_0\) entries. Here a factor
entry at a given index specifies at most \(Kl-s\) bits of the
words, since it leaves out the common omission set in its own word.
The omission sets and selector data have at most \(Q_0\poly(Kl)\)
bits because \(a,r,d\le l\) at an internal node and their records
are indexed by the shared indices or by selectors. The same counts
apply to each child with its own parameters.
For each child factor entry, complete its omitted coordinates by
zeros to obtain a paired-word tuple \(\widehat z\).
For a valid correction factor \(F_i(C_1,\lambda)G_i(C_2,\lambda)\),
decode this same tuple with selector \(C_1\) to obtain the input
to the parent factor for \(x_i\). Decode it with selector \(C_2\)
to obtain the input to the parent factor for \(y_i\). The
zero-filled positions lie in the common omission set, so either
parent factor gives the same value for any completion of them.
For each decoded tuple, keep only the coordinates stored in the
corresponding parent factor table and use \(\lambda\) as the
parent index. These are the two lookup keys. Multiply the
returned values for the correction entry. A child factor for
\(A\) or \(B\) uses just its own selector and one lookup.
Invalid child indices are filled with zero directly. This gives
at most two parent factor requests per child entry. The two
requests of a correction entry have distinct destination fields,
so their answers can be combined at that entry.

The sum of output sizes at depth \(i\) is \(5^i2^{TL}\).
Summing across at most \(t+1\) levels adds only a polynomial factor
in \(T\), since \(5^t\le 8^t=T^3\). Also, \(Kl\le TL\) at every
node, since pairing changes the total length to \(K(l-r)\).
Thus a cost of \(Q_0\poly(TL,\log M_0)\) for each node, or a
batched cost of this scale summed over the nodes involved, gives
the claimed bound.

\paragraph{Implementation on a fixed number of tapes.}
Use records with a node key followed by the local table address.
A node key lists its ancestors' choices of other prefixes, call
types, and subsets or selectors. It has at most \(t\) components,
each of length \(O(TL)\). Within a node, the factor address specifies
the factor number, index and visible coordinates. Store coordinate
labels or use zero padding in the omitted positions together with
the omission set. Either representation uses polynomial width in
\(TL\) and \(\log M_0\). Arithmetic with
residues uses binary addition, multiplication and reduction by
integer division, each with polynomial work in the residue width.

To service a batch of requests, write a source and destination
address for each request. Sort the requests and the source table
by source address and merge them. Read a value once and copy it to the
requests sharing its key. Then sort by destination to assemble
the new records. The merge uses polynomial work per record in
the size of its key and value.

For example, in the zeta-transform pass at position \(j=3\),
the update at \(Q=\{1,3\}\) requests the entry at \(\{1\}\).
The request has local source key \(\{1\}\) and destination key
\(\{1,3\}\) within the same table. Sorting by source puts
the request where a sequential scan can attach the value at
\(\{1\}\). Sorting by destination then lines up that value
with the old entry at \(\{1,3\}\) so the scan can add them.
Both values come from the table before the pass. Write the
updated values in a new table, copying entries that do not
change, and use this new table as the source for the next pass.

For sorting, start with runs of length one and
distribute consecutive runs alternately to two tapes. Merge pairs
of runs onto two output tapes in alternation, doubling the run
length on each pass. With counters for the current run lengths
and one buffered record per input run, a pass uses polynomial work
per record in its width and \(\log V\), where \(V\) is the record count.
There are \(O(1+\log V)\) passes, with a fixed number of tapes reused
between batches.

Traverse the levels from the root down to create child descriptions,
omission sets, and factor tables. The dimensions \(K,l,a,r\) depend
only on depth, so the traversal can use one set of tape routines
for all levels. For the greedy searches, scan the node descriptions
in order and copy one node's omission sets onto temporary tapes.
To test a candidate binary word, scan the earlier words. To test
an admissible subset, scan ordered pairs of the sets \(W_\lambda\)
using two copies of their list. To test a suffix string, scan the
earlier strings and the local omission sets for each earlier string.
Hold the candidate and the current records in buffers, and rewind
only the current node's temporary lists. Each scan or rewind can
be charged to the comparisons in the corresponding enumeration
bound. This takes polynomial work per tested pair or triple in
those bounds.

Next label the children by appending their prefix, call type,
and subset or selector choices to the parent key. For each child
index, join the parent omission set and relevant selector strings
using their keys, then form the child omission set and determine
whether the index is valid. There are a constant number of these
lookups per index, and the number of indices of a node is at most
its output size since \(a\le l\). Enumerate each child's factor entries from its
omission sets and issue the parent factor requests described above.
Sorting and merging this batch supplies all factor values at the
next level. Save the descriptions and selector encodings for the
reverse traversal.

On the way back up, group leaf records by node and index. Each
transform pass uses a batch of lookups whose keys differ in the
current position. Use the omission set in each record to skip an
index if the position is omitted. Sort by node and full subset
label to add the resulting coefficients, merge with the list of
full subset labels to insert zeros, and apply the final zeta
transform. At an internal node group child outputs by parent key,
fixed prefixes, paired words, and call type. The ranked transforms
use the same batched lookups on subset keys while holding the rank
fixed. Sort the transformed records so the coefficient arrays for
the two polynomials at each subset are consecutive, and multiply
them using temporary tapes for these arrays. After inversion, join
the entry at rank \(|C|\) with its correction. Recover the first
prefix from the selector encoding, combine it with the other
prefixes, and decode the paired suffixes to obtain the output
address of that tuple in the parent table.

These operations take a polynomial number of passes per level,
with a fixed exponent. The batches, rank copies, and tables
have at most a polynomial factor more records than the output
sizes counted above. The logarithm of the total record count is
polynomial in \(TL,\log M_0\). This gives the stated time bound
without a random-access assumption.
\end{proof}

\section{Deterministic exact counting and satisfiability}\label{sec:sat}

\begin{theorem}\label{thm:circuit-sat}
Fix positive integers \(A,H\). A deterministic algorithm on a fixed
number of tapes counts the satisfying assignments of any supplied
\(n\)-input circuit over the \(\TC\) basis of size at most \((n+1)^A\)
and depth at most \(H\) in time
\[
  2^{n-\lfloor\sqrt n\rfloor}\poly(n).
  \tag{5}\label{eq:circuit-sat-time}
\]
For \(n\ge2\), the same time bound holds for supplied \(n\)-input
circuits of size at most \((n+1)^A\), fan-in at most two, and depth
at most \(H\lceil\log n\rceil\). The size and depth parameters are
fixed in each case. Testing whether the returned count is positive
decides satisfiability within the same bound.
\end{theorem}

\begin{proof}
We use explicit circuit descriptions with binary input and gate
indices and a list of incoming wires for each gate, including
repetitions. The descriptions have polynomial length under the
stated size bounds. We first count for a truth-table tree and then
convert both kinds of circuits to such trees, preserving the original
input positions.

\smallskip\noindent\textit{Counting for a truth-table tree.}
Suppose the function is given by a tree \(F\) as in
Lemma~\ref{lem:transcript}, with fixed height and size bounds.
Each local check omits an entire private block, which limits the
number of checks we have to tabulate. The summation algorithm
sums over the public block and the transcript together, leaving
one subtotal per assignment to the private blocks and the remainder. Use the
following partition and table parameters.
\begin{center}
\begin{tabular}{@{}l l p{0.39\linewidth}@{}}
\textbf{Parameter} & \textbf{Value} & \textbf{Role} \\
\hline
\(s\) & \(\lfloor\sqrt n\rfloor\) & Number of public bits in \(z\). \\
\(T\) & \(2^{\lfloor(\log n)/64\rfloor}\) & Number of private blocks and players. \\
\(L\) & \(\lfloor(n-s)/T\rfloor\) & Length of each private block \(x_i\). \\
\(e\) & \(n-s-TL\) & Number of bits in the remainder \(u\). \\
\(p\) & \(p\le n^{1/3}\) & Length of the compiled transcript \(\pi\). \\
\(b\) & \(s+p\) & Length of the summation index \(\lambda=(z,\pi)\).
\end{tabular}
\end{center}
The definition of \(L\) gives \(0\le e<T\) and \(TL+s+e=n\).
Assign the input positions in a fixed order to the private blocks,
the block \(z\), and the remainder \(u\). Apply
Lemma~\ref{lem:transcript} with \((z,u)\) as the public block and
compile the schedule once for this tree and partition. The same
schedule and transcript length \(p\) work for every assignment.

For each fixed \(u\in\{0,1\}^e\), tabulate the factors
\[
Y_{i,u}(x_{-i},\lambda)=Y_i(x_{-i},(z,u),\pi).
\]
The local check for player \(i\) uses only its view and the proposed
transcript, so the factor omits all of \(x_i\). For fixed \(u,x,z\),
the integer identity \eqref{eq:transcript} says that the sum over
\(\pi\) is the circuit value at that assignment. Summing this
identity over \(z\) gives the subtotal
\[
S_u(x)=\sum_{z,\pi}\prod_{i=1}^T Y_{i,u}(x_{-i},(z,\pi))
      =\sum_{z\in\{0,1\}^s}F(x,z,u).
\]

We have \(n^{1/64}/2\le T\le n^{1/64}\) and
\(L=\Theta(n^{63/64})\). In particular, \(L\ge n^{63/64}/2-1\)
for \(n\ge4\), using \(n-s\ge n/2\) and \(T\le n^{1/64}\).
Since \(p\le n^{1/3}\), we have \(1\le b=s+p\le2\sqrt n\), and hence
\[
T^{11}b\le 2n^{43/64}.
\]
Since \(63/64>43/64\), for all sufficiently large \(n\) we have
\(L\ge 2^{16}T^{11}b\), the length requirement of Lemma~\ref{lem:sum}.
Apply the lemma separately for each \(u\), using the residues of
the Boolean factor values modulo \(M_0=2^{b+2}\). It returns
\(S_u(x)\bmod M_0\) for every \(x\). The integer \(S_u(x)\) lies
between zero and \(2^s\le2^b<M_0\), so the least nonnegative
representative is the exact subtotal. Sum these representatives
over \(x\) and \(u\) using integer addition. This counts each
satisfying assignment once, since \((x,z,u)\) ranges over all
assignments to the original positions.
The accumulator uses at most \(n+1\) bits, including when all
\(2^n\) assignments satisfy the circuit.

\paragraph{Time and tape bounds for counting.}
At fixed \(u\) and \(i\), enumerate \((x_{-i},\lambda)\) in
binary order. There are \(2^{(T-1)L+s+p}\) such entries, since
\(x_{-i}\) has \((T-1)L\) bits and \(\lambda\) has \(s+p\) bits.
Across all \(u\) and \(i\) the number of entries is therefore
\[
 T2^{e+(T-1)L+s+p}=T2^{n-L+p}.
\]
Compute one local check for each entry and write its key and
residue. Keep the compiled schedule and data on a separate tape
so they can be copied for each evaluation. Their length and the
time to compute each local check on the chosen tapes are at most
\(2^{\sqrt n}\) for sufficiently large \(n\), by the bounds in
Section~\ref{sec:transcript}. In particular, a fixed polynomial
simulation overhead on the compiler or a single check is absorbed
by the margin between its \(2^{n^{3/8+o(1)}}\) bound and
\(2^{\sqrt n}\). Copying the compiled data, clearing the work
tapes used by the check, and writing the polynomial-width record
give a total cost of at most \(2^{\sqrt n}\poly(n)\) per entry.
Thus tabulation takes at most
\[
T2^{n-L+p+\sqrt n}\poly(n).
\]
The requirement \(L\ge s+p+\sqrt n+\log T\) holds for sufficiently
large \(n\) because the right-hand side is \(O(\sqrt n)\) and
\(L=\Theta(n^{63/64})\). Under that requirement,
\(n-L+p+\sqrt n+\log T\le n-s\), giving a tabulation bound of
\(2^{n-s}\poly(n)\).

For each \(u\), the fixed-tape implementation of
Lemma~\ref{lem:sum} takes \(2^{TL}\poly(TL,\log M_0)\) time.
Here \(TL\le n\) and \(\log M_0=b+2=O(\sqrt n)\), so the
polynomial overhead is \(\poly(n)\). Process one \(u\) at a time.
After generating and summing its tables, scan the \(2^{TL}\) output
entries to update the accumulator and reuse the same tapes for
the next \(u\). Each accumulator update uses polynomial work in
\(n\), and resetting the table tapes costs at most the time used
to write and process them. Across all \(2^e\) choices of \(u\),
summation and accumulation take \(2^{e+TL}\poly(n)=2^{n-s}\poly(n)\)
time. This bound uses the sequential passes of
Section~\ref{sec:summation} directly. The one-time compiler cost
\(2^{\sqrt n}\) is also within \(2^{n-s}\poly(n)\) for large \(n\).
This proves \eqref{eq:circuit-sat-time} for the trees under
consideration.

\paragraph{Replacing majority and other unbounded gates.}
Let \(d\ge1\) be the number of incoming wires of a majority gate,
counting repeated wires separately. Treat the wire values as a
list of \(d\) nonnegative integers, each zero or one, with
\(w=\lceil\log(d+1)\rceil\) binary positions. Each round
replaces disjoint triples by pairs with the same integer sum and
passes through any unused entries. Number the bit positions from
\(0\) at the least significant end. If \(a_j,b_j,c_j\) are the
three input bits at position \(j\), the replacement words represent
the integers
\[
 P=\sum_{j=0}^{w-1}2^j(a_j\oplus b_j\oplus c_j),\qquad
 Q=\sum_{j=0}^{w-1}2^{j+1}\operatorname{Maj}(a_j,b_j,c_j).
\]
The low bit of \(Q\) is zero. For bits \(a,b,c\) the integer identity
\[
a+b+c=(a\mathbin{\oplus}b\mathbin{\oplus}c)
      +2\operatorname{Maj}(a,b,c)
\]
holds because the XOR gives the parity and the majority is one
exactly when the sum is two or three. Multiplying by \(2^j\) and
summing over \(j\) shows that the three input words sum to \(P+Q\)
as integers. The total sum of the list is at most \(d\) initially.
At each replacement its values remain nonnegative and its total
sum is preserved. Before any truncation, \(P+Q\le d<2^w\), so
each output fits in \(w\) bits. In particular, the prospective
bit of \(Q\) at position \(w\) is zero and can be dropped.

\begin{samepage}
\smallskip
\noindent\textit{Example of a triple replacement.}
Use the four-bit words \(0011,0011,0010\). Their bitwise XOR
is \(0010\), and their bitwise majority is \(0011\).
Shifting that majority word left by one position gives
\(0110\). The outputs have sum \(2+6=8\), equal to the
input sum \(3+3+2\). Each output bit uses only the three
input bits at one position. Carry propagation is reserved
for the final addition of the last two words.\par
\end{samepage}

Each triple replacement has constant depth and uses \(O(w)\)
gates and wires, with gate fan-in at most two. The majority of three is
\((a\land b)\lor((a\lor b)\land c)\), and a three-bit XOR uses two
binary XORs. If the list has \(k>2\) entries, the next list has
\(k'=k-\lfloor k/3\rfloor\). Writing \(k=3q+r\) with
\(0\le r\le2\) gives \(k'-2\le 2(k-2)/3\). The positive integer
excess above two thus falls below one after \(O(1+\log d)\)
rounds. These rounds have total depth \(O(1+\log d)\) and use
polynomially many gates and wires, since each round has at most
\(d\) words of \(w\) bits.

Add the remaining words using a ripple-carry adder, supplying a zero
word if only one remains. Starting with incoming carry zero, at each
position the sum bit is the XOR of the two input bits and the
incoming carry. The outgoing carry is their three-bit majority by
the same integer identity. This has depth \(O(w)\), and the final
carry out is zero because the total is less than \(2^w\). To
compare the result with \(\lceil d/2\rceil\), scan from the most
significant bit, tracking whether the prefixes are equal and whether
the sum's prefix is greater. While the prefixes agree, the next
unequal bit determines their order. Each update uses constant-size
bounded-fan-in logic, so the comparison has depth \(O(w)\).
Output one if the sum is greater than or equal to the threshold.
This agrees with the majority convention of Section~\ref{sec:conventions},
including ties and the cases \(d=1,2\), which need no triple
replacement.

Implement each AND or OR of positive fan-in by a balanced binary
tree of the same operation. Unary gates and constants already
have bounded fan-in, and a nullary AND or OR has its constant
value. Every original gate has fan-in at most the original wire
count, which is polynomial in \(n\). Each replacement therefore has
polynomial size and depth \(O(1+\log n)\). To write it, enumerate
its rounds, bit positions, and wires and connect its terminals
according to the original wire list. This takes polynomial time.
A path through the converted circuit follows a path through at
most \(H\) original gates, so its depth is \(O(1+\log n)\).
The converted circuit has polynomial size and computes the same
function with the same input positions, since each gate replacement
agrees on every tuple of original wire values. Applying this to
each member of a circuit family also gives \(\TC\subseteq\NCone\).

\paragraph{Grouping a bounded-fan-in circuit into a wide tree.}
After the simulation, both circuit classes have polynomial size,
fan-in at most two, and depth \(D_0=O(\log n)\). A circuit already
of fan-in at most two needs no gate replacement. Unfold the circuit
from its output. At each occurrence of a gate, include a separate
child occurrence for each incoming wire and continue to its source.
A gate used more than once is copied at each occurrence. Leaves
are input positions or constants, and an output that is itself an
input or constant gives a one-vertex tree. Since the tree branches
at most twice at each vertex and every path has at most \(D_0\)
edges, its size is at most \(2^{D_0+1}-1\). Each copied input leaf
keeps its original input index. By evaluating from the leaves up,
each occurrence computes its original node's value on every original
input. The tree can be written in polynomial time, since the number
of occurrences is polynomial in \(n\) and each incoming wire can
be found by scanning the circuit description.

For sufficiently large \(n\), take \(g=\lfloor(\log n)/10\rfloor\ge1\).
Starting from the root of the unfolded tree, group up to \(g\)
consecutive layers of internal gates into one gate. Its argument
nodes are the frontier at distance \(g\) and any leaves reached
sooner. Recursively group the subtrees rooted at the internal
frontier nodes. To bound the frontier size, start with the root
and expand one layer at a time, retaining every leaf already
reached. Each step at most doubles the number of nodes on this
list. The final frontier therefore has at most \(2^g\) nodes.

Write the fragment's truth table by giving each frontier occurrence
one argument and evaluating the fragment for each assignment to
these arguments. On the original input, feeding the actual frontier
values to the table reproduces the original fragment value, even
when two or more arguments take the same value. Each fragment
replaces its interior by one gate, so the tree has polynomially
many vertices and fan-in at most \(2^g\le n^{1/10}\). The number
of gate layers is at most \(\lceil D_0/g\rceil\), which is bounded
by a constant since \(g\ge (\log n)/20\) for \(n\ge2^{20}\).
All leaf labels still refer to the original \(n\) positions, and
any unused positions are retained in the assignment space.

\begin{samepage}
\smallskip
\noindent\textit{Example of a shared gate.}
To illustrate unfolding and grouping, take a four-input circuit
with \(G=x_1\land x_2\) and output
\((G\land x_3)\lor(G\land x_4)\). Unfolding makes two
occurrences \(G_{\mathrm L}\) and \(G_{\mathrm R}\), each
with leaves labeled \(x_1,x_2\). The fragment consisting of
the output OR and its two AND gates has a frontier with
four arguments, \(G_{\mathrm L},x_3,G_{\mathrm R},x_4\), in that
order. Its truth table on formal bits \((a,b,c,d)\) is
\((a\land b)\lor(c\land d)\). On an actual input the first and
third arguments both equal \(x_1\land x_2\), so the table gives
the original output. The only input positions are still
\(x_1,x_2,x_3,x_4\).\par
\end{samepage}

Each fragment has at most \(2^{n^{1/10}}\) frontier assignments
and can be evaluated in polynomial time per assignment by an
explicit traversal. Enumerating these assignments for the
polynomially many fragments takes \(2^{O(n^{1/10})}\poly(n)\)
time, including writing the truth tables on tapes. This and the
polynomial-time conversion steps fit in \eqref{eq:circuit-sat-time}.

The wide-tree count applies with a fixed height bound and a fixed
size exponent depending only on the stated circuit bounds. The
circuit conversions can use fixed tapes with sequential scans of
the gate and wire lists. These tapes, the tapes for local checks,
and the fixed table tapes give a fixed tape count for the entire
algorithm. At the finitely many lengths below the thresholds, use
exhaustive assignment enumeration and direct circuit evaluation.
The polynomial size bounds make the worst-case time at each of
those lengths finite, so they can all be included by enlarging
the constant in \eqref{eq:circuit-sat-time}.
\end{proof}

\section{Small accepting witnesses under the circuit assumption}
\label{sec:witness}

\begin{samepage}
We first construct an interactive verifier whose honest strategy
is computable in polynomial space. We then show how a hard truth
table lets a deterministic algorithm test the acceptance predicate
of a fixed strategy circuit. The accepting-witness lemma combines
these two constructions with a universal time-capped language.\par
\end{samepage}

\subsection{Polynomial-space decisions with a circuit supplied as a proof}

\begin{lemma}\label{lem:strategy-proof}
Every polynomial-space language has a polynomial-time interactive
verifier that accepts each yes-input with probability one with its
honest prover. On a no-input the acceptance probability is at most
\(1/3\) for every prover strategy. The honest prover's message bits,
as functions of the input and an encoded transcript prefix, are
computable in polynomial space.
If \(\NEXP\subseteq\mathrm P/\mathrm{poly}\), a circuit of size
polynomial in the instance length can be supplied as the proof
before the verifier draws its random bits. On each yes-input some
such circuit makes the verifier accept on every random string.
On a no-input the verifier accepts with probability at most
\(1/3\) for every supplied circuit.
\end{lemma}

\begin{proof}
Fix a deterministic polynomial-space decider and an input of length
\(n\). Encode configurations in \(s=\poly(n)\) bits, including the
state, tape contents, and head positions. The input remains fixed
throughout the computation. A deterministic halting run cannot
repeat a configuration, so it has at most \(2^s\) steps.
Let \(R_0(u,v)\) assert that \(u,v\) are legal configurations and
that \(u=v\) or there is one legal transition from \(u\) to \(v\).
To write a Boolean formula for the transition check, enumerate the
possible head positions on the fixed number of tapes and the
transition rules. For each choice, a conjunction checks the state
and scanned symbols in \(u\), the new state, head positions, and
written symbols in \(v\), and equality of all untouched cells.
Take the disjunction of these checks and the equality case, and
require both endpoint encodings to be legal.
There are polynomially many head-position tuples and a fixed
number of transition rules, so this formula has size polynomial
in \(s\) and can be written in polynomial time.

Given \(R_{j-1}\), express reachability in at most \(2^j\) steps by
\[
\exists z\ \forall b\ \exists u',v'\ 
  \bigl(E_b(u,v,z,u',v')\land R_{j-1}(u',v')\bigr).
\]
Here \(z,u',v'\) are configuration strings, \(b\) is one bit, and
\(E_b\) forces \((u',v')=(u,z)\) for \(b=0\) and
\((u',v')=(z,v)\) for \(b=1\). A path of length at most \(2^j\)
can be padded by equality steps and split into two halves of length
\(2^{j-1}\). Conversely, the two selector values force both halves
through the same \(z\), so the paths can be concatenated. The
formula has one copy of \(R_{j-1}\) and adds only polynomially
many symbols per level. Use \(j=s\) and substitute the initial
configuration. Existentially quantify the final configuration and
conjoin the test that it is accepting. This formula is true exactly
when the decider accepts. Use fresh bound variables at each level,
so the quantifiers of \(R_{j-1}\) can move past the conjunction
with \(E_b\), whose variables omit those bound inside \(R_{j-1}\).
Moving these quantifiers and the quantifiers inside the final
reachability test to the front gives a prenex formula of
polynomial size in polynomial time.

\paragraph{Forward polynomial computation.}
Arithmetize its quantifier-free matrix over a field \(\F_q\) of
characteristic two, using \(1-f\), \(fg\), and \(f+g-fg\)
for NOT, AND, and OR. Write \(P_b\) for \(P\) with the currently
operated variable \(X_i\) fixed to \(b\in\{0,1\}\).
Consider the following program on polynomials. First multilinearize
each variable by replacing \(P\) with \((1-X_i)P_0+X_iP_1\).
Then eliminate quantifiers from the inside out, replacing \(P\) by
\(P_0+P_1-P_0P_1\) for an existential quantifier and by \(P_0P_1\)
for a universal one. Multilinearize all remaining variables after
each elimination. On a Boolean assignment, multilinearization
preserves the value at the chosen bit. On a Boolean assignment to
the remaining variables, the two elimination rules take the OR
or AND of the values for the two choices of the eliminated bit.
Thus the final constant is the truth value of the formula.
The initial degree in each variable is bounded by the number of
its occurrences in the matrix, hence by the matrix length.
Multilinearizing one variable leaves the degree bounds in the other
variables valid. Elimination at most doubles individual degrees
starting from a multilinear polynomial. Thus every individual
degree is at most \(D_0=\max(2,\text{matrix length})\).
The number \(J\) of operations is polynomial in \(n\).
Write \(P^{(0)},\ldots,P^{(J)}\) for the successive polynomials.
Here \(P^{(0)}\) is the arithmetized matrix, each operation takes
\(P^{(j-1)}\) to \(P^{(j)}\), and \(P^{(J)}\) is the final constant.
If \(J=0\), the verifier evaluates the constant matrix directly.
Otherwise choose \(q\) to be the smallest power of two greater than
\(3D_0J+1\) and construct the field by Lemma~\ref{lem:field-construction}.
Its size is polynomial in \(n\), and a uniform element uses exactly
\(\log q\) random bits via the binary coefficient representation.

\paragraph{Backward verification.}
The verifier starts with the claim \(P^{(J)}=1\).
Suppose the forward operation at stage \(j\) acts on \(X_i\).
The corresponding backward round proceeds as follows.
\begin{enumerate}
\item \textbf{Current claim.} The verifier holds \(c\) and an
assignment \(\alpha\) to all variables that the forward program
has yet to eliminate at stage \(j\), including any on which
\(P^{(j)}\) is constant. The claim is \(P^{(j)}(\alpha)=c\).
\item \textbf{Prover message.} The prover announces \(D_0+1\)
coefficients of a univariate \(Q\) in \(X_i\). It claims that
\(Q\) is \(P^{(j-1)}\) with the other variables fixed by \(\alpha\).
\item \textbf{Operation check.} For a multilinearization, evaluate
\((1-\alpha_i)Q(0)+\alpha_i Q(1)\). For an existential elimination,
evaluate \(Q(0)+Q(1)-Q(0)Q(1)\). For a universal elimination,
evaluate \(Q(0)Q(1)\). The verifier rejects unless the result is \(c\).
\item \textbf{New claim.} The verifier draws a fresh uniform
\(r\in\F_q\) and sets \(X_i=r\), keeping the other coordinates
of \(\alpha\). This restores a coordinate if the forward step
eliminated it and replaces its value otherwise. The new claim is
that \(P^{(j-1)}\) equals \(Q(r)\) at this assignment.
\end{enumerate}
After reaching \(P^{(0)}\), the verifier evaluates the arithmetized
matrix directly at the final assignment and compares it with the claim.

The honest polynomial satisfies the operation check and preserves
a true claim for every choice of the new evaluation point.
On a no-input the initial claim is false. Conditional on any prefix
with a false claim, an announcement that passes the operation check
must differ from the correct restricted polynomial. Their difference
is a nonzero univariate of degree at most \(D_0\). The fresh point is
drawn after the announcement, so the chance that this step turns a
false claim into a true one is at most \(D_0/q\). An accepting run
must make this transition before the final direct check. A union
bound gives acceptance probability at most \(JD_0/q<1/3\).
Malformed coefficient messages are rejected. This soundness argument
applies to every adaptive strategy that sees only past random choices.

\begin{samepage}
\smallskip
\noindent\textit{Example of a false claim in one backward round.}
Use \(\F_4\) to illustrate a universal-quantifier step with
true restricted polynomial \(Q(X)=X\). The correct eliminated
value is \(Q(0)Q(1)=0\). A prover defending the false claim one
can announce the constant polynomial one, whose values at zero
and one have product one. This passes the operation check.
The announced polynomial gives a new claim of one at the fresh
point \(r\). That claim agrees with the true value \(Q(r)=r\)
only for \(r=1\), which occurs with probability \(1/4\).
The root bound applies because the announced polynomial is
fixed before \(r\) is drawn.\par
\end{samepage}

The honest prover can compute the requested univariate by evaluating
the preceding polynomial at \(D_0+1\) distinct field points and
interpolating. Interpolation solves an invertible linear system:
a homogeneous solution of degree at most \(D_0\) would vanish at
\(D_0+1\) points and hence be zero. To evaluate any stage of the
polynomial program at a field assignment, recursively evaluate the
previous stage with the operated coordinate fixed to zero and to one.
Use depth-first evaluation, keeping one assignment and polynomially
many bits of local state at each of the at most \(J\) levels.
The base case evaluates the matrix. This gives a polynomial-space
algorithm for each honest coefficient bit.

Encode the input, transcript prefix, round, and coefficient bit
index, including lengths, and pad each query to a common polynomial
length \(Q(n)\) for all inputs of length \(n\). Fix a polynomial
length bound large enough for the headers, the input, and the longest
possible transcript under the verifier's time bound. Use this bound
to compute \(Q(n)\) from \(n\) and append zeros to reach that length.
On a well-formed prefix the previously drawn
field points determine the current assignment, so the honest query
can be computed by the polynomial-space procedure just described.
To decide the language of query bits, first check that the claimed
lengths fit the received query, and return zero on malformed encodings.
The configuration count for halting polynomial-space computations
puts this language in \(\NEXP\). Under the circuit assumption there
is one polynomial-size circuit for the common query length, and
it answers all the honest queries at that instance length.

A supplied proof is a circuit of this arity and within the size
bound. The verifier checks the description and then uses the same
circuit for every message, one query per coefficient bit. The
transcript portion of each query contains only the prefix already
seen. The circuit for the
honest query language works on every random string for yes-inputs,
and any well-formed supplied circuit defines a strategy covered by
soundness on no-inputs. The number of queries, the time to evaluate
each circuit, and the verifier's other work are polynomial in \(n\).
Choose a polynomial upper bound on \(J\log q\) at each instance
length as the random tape length and ignore any unused bits.
\end{proof}

\subsection{Using a hard truth table to test randomized proofs}

\begin{lemma}\label{lem:hard-table-test}
Let \(A\) be a Boolean circuit of size at most \(S\) on \(m\)
bits and let \(f\) be a Boolean function on \(\ell_0\ge1\) bits,
supplied by its truth table in increasing binary address order.
There is a fixed polynomial \(P(\ell_0,m,S)\) such that if the
minimum circuit size of \(f\), over the bounded-fan-in basis of
Section~\ref{sec:conventions}, exceeds \(P(\ell_0,m,S)\), a
deterministic test accepts when \(A\) has uniform acceptance
probability one and rejects when it has uniform acceptance
probability at most \(1/3\). The test runs in time
\[
  2^{O((\ell_0+1)^2\log^2(m+2))}\poly(S,m,\ell_0).
  \tag{6}\label{eq:seed-test-time}
\]
The test uses a fixed number of tapes.
\end{lemma}

\begin{proof}
When \(m\le\ell_0+1\), evaluate \(A\) on every one of its \(2^m\)
inputs and accept exactly when every value is one. For \(m=0\)
there is one input, the empty string. This fits
\eqref{eq:seed-test-time} and meets both acceptance requirements
for every \(f\). Henceforth assume \(m>\ell_0+1\).
The test evaluates \(A\) on strings generated from the table of
\(f\). To justify this test, we first show that predicting a
bit of the encoded table would give a small exact circuit for
\(f\). We then turn a discrepancy in acceptance probabilities
into such a predictor.

\paragraph{Encoding the truth table.}
Set \(\eps=1/(100(m+1))\), and choose \(Q\) to be the smallest
power of two at least \(10^6(\ell_0+1)\eps^{-4}\). The unique
multilinear extension of \(f\) to \(\F_Q^{\ell_0}\) is
\[
p(z)=\sum_{v\in\{0,1\}^{\ell_0}} f(v)
      \prod_{j:v_j=1}z_j\prod_{j:v_j=0}(1-z_j).
\]
At a Boolean point only the matching term survives. In each
coordinate a polynomial of degree at most one is determined by
its values at zero and one, so applying that fact over all
coordinates proves uniqueness. Use the quotient representation
from Lemma~\ref{lem:field-construction} over \(\F_2\), so a field
element is a string of \(\log Q\) bits. Define \(g(z,u)\) to be
the binary inner product of \(u\in\{0,1\}^{\log Q}\) with this
bit representation of \(p(z)\). A uniform \(\ell_1\)-bit input
to \(g\), where \(\ell_1=(\ell_0+1)\log Q\), thus gives an
independent uniform point \(z\) and string \(u\).

\paragraph{Reconstruction from a predictor.}
A predictor circuit agreeing with \(g\) on at least a
\(1/2+\eps\) fraction of its inputs gives a circuit that computes
\(f\) exactly, of size polynomial in the predictor size,
\(\ell_0\), and \(1/\eps\). The reconstruction first makes a
short list of possible values for \(p(z)\) at each field point.
It then uses curves through a target input to recover \(p\) at
that input.

For a field point \(z\), enumerate the values \(v\in\F_Q\) whose
inner products \(\langle u,v\rangle\) agree with the predictor on
at least a \(1/2+\eps/2\) fraction of \(u\). This list has size at
most \(\eps^{-2}\). Indeed, the functions
\(\chi_v(u)=(-1)^{\langle u,v\rangle}\) are orthonormal under
uniform averaging. For distinct \(v,v'\), flip a coordinate in
which they differ to see that the mean of \(\chi_v\chi_{v'}\)
is zero. The \(Q\) characters form an orthonormal basis on the
\(Q\)-point domain. The signed predictor has squared norm one
and its coefficient along \(\chi_v\) is twice the agreement with
\(\langle u,v\rangle\) minus one. Thus each listed character has
coefficient at least \(\eps\), and the sum of their squared
coefficients is at most one, proving the list-size bound. If a
fraction \(\theta\) of the points \(z\in\F_Q^{\ell_0}\) have
\(p(z)\) in the list, total agreement is at most
\(\theta+(1-\theta)(1/2+\eps/2)\). Comparing with the assumed
agreement \(1/2+\eps\) gives \(\theta\ge\eps/(1-\eps)\ge\eps\).

For a target \(x\in\{0,1\}^{\ell_0}\), consider the curve
\[
C(t)=x+\alpha t+\beta t^2
\]
for independent uniform \(\alpha,\beta\in\F_Q^{\ell_0}\).
At two distinct nonzero parameters \(t_1,t_2\), the map from
\((\alpha,\beta)\) to \((C(t_1),C(t_2))\) is an affine bijection
in each coordinate, since the coefficient determinant is
\(t_1t_2(t_2-t_1)\ne0\). Thus these two points are independent
and uniform. Call a nonzero parameter a hit if its list contains
\(p(C(t))\). The number of hits has mean at least \(\eps(Q-1)\)
and variance at most \(Q\), since the hit indicators are pairwise
independent. The mean exceeds \(\eps Q/4\) by at least
\(\eps Q/4\). Chebyshev's inequality therefore bounds the
probability of at most \(\eps Q/4\) hits by \(16/(\eps^2 Q)\).

Let \(D=2\ell_0\) and \(W=\lfloor\eps Q/4\rfloor\). Find a
nonzero bivariate \(R(t,Y)\) supported on monomials \(t^iY^j\)
with \(i+Dj\le W\), vanishing at all listed pairs \((t,v)\)
for the nonzero parameters. The weight \(i+Dj\) bounds the
degree after substitution: if \(\deg P_*\le D\), then
\[
 \deg_t\bigl(t^iP_*(t)^j\bigr)\le i+Dj\le W .
\]
Thus the entire substituted polynomial has degree at most
\(W\). Each listed pair gives one homogeneous linear equation
in the coefficients of \(R\), for at most \(Q\eps^{-2}\)
equations. For the number of unknowns, the rectangle
\(0\le i\le\lfloor W/2\rfloor\), \(0\le j\le\lfloor W/(2D)\rfloor\)
lies in the allowed region because \(i+Dj\le W/2+W/2\).
It gives at least
\[
(1+\lfloor W/2\rfloor)(1+\lfloor W/(2D)\rfloor)
  > \frac{W^2}{4D} \ge \frac{\eps^2 Q^2}{256D}
  > Q\eps^{-2}
\]
unknowns, since \(W\ge\eps Q/8\) and
\(Q>256D\eps^{-4}\) by the choice of \(Q\). The system therefore
has a nonzero solution. Use fixed orders for the equations and
unknowns and choose a nonzero solution by Gaussian elimination.
A univariate \(P_*(t)\) of degree at most \(D\) that meets
more than \(W\) pairs at distinct parameters gives more than
\(W\) roots of \(R(t,P_*(t))\). By the degree bound above this
polynomial is identically zero. The true restriction \(p(C(t))\)
has degree at most \(2\ell_0=D\), since \(p\) is multilinear and
each coordinate of \(C(t)\) has degree at most two. Whenever the
curve has more than \(\eps Q/4\) hits, the true restriction gives
more than \(W\) zeros of \(R(t,p(C(t)))\) and is a solution of
the identity.

\paragraph{Listing polynomial restrictions.}
To list the solutions of degree at most \(D\), first divide \(R\) by
the largest power of \(t\) common to all its coefficients as a
polynomial in \(Y\). Its specialization at \(t=0\) is then a
nonzero polynomial in \(Y\). Every polynomial solution must have a
constant coefficient \(v\) among the roots of that specialization,
which we enumerate over \(\F_Q\). In the branch for \(v\), write
the unknown solution as \(v+tZ(t)\). Substitute \(Y=v+tZ\) and
normalize again by dividing out the common power of \(t\). The
substitution preserves nonzeroness because it is invertible over
\(\F_Q(t)\). Any solution with the chosen coefficient gives a
solution of the normalized equation for its tail \(Z(t)\). Thus
repeating the procedure finds a branch for every true solution.

\begin{samepage}
\smallskip
\noindent\textit{Example of two coefficient choices.}
Take \(R(t,Y)=Y^2+tY\). At \(t=0\), the only possible constant
coefficient is \(0\), a root of multiplicity two. Substitute
\(Y=tZ\) and divide out the common factor \(t^2\).
\[
R(t,tZ)=t^2(Z^2+Z).
\]
The new polynomial at \(t=0\) is \(Z^2+Z\), with roots \(0\)
and \(1\). These are the two possible coefficients of \(t\)
in a solution \(Y(t)\). In this example the two branches give
the exact solutions \(Y(t)=0\) and \(Y(t)=t\), since
\(R(t,Y)=Y(Y+t)\). The degree two of the normalized polynomial
matches the multiplicity of the parent root.\par
\end{samepage}

If \(v\) has multiplicity \(e\) in the normalized parent
polynomial at \(t=0\), the coefficient of \(Z^e\) after
translation by \(v\) has nonzero constant term in \(t\). The
substitution \(Y=v+tZ\) multiplies that coefficient by \(t^e\),
so the exponent of the common power removed at this step is at
most \(e\).
Each coefficient of \(Z^j\) for \(j>e\) is divisible by
\(t^j\), so it vanishes at \(t=0\) after normalization. Thus
the new specialization has degree at most \(e\). The sum of the
multiplicities of the parent roots is at most the degree of its
specialization. Inductively the sum of the degrees at any level
is at most \(\deg_Y R\), and the number of children of that level
is also at most \(\deg_Y R\). The degree in \(Y\) never increases,
so each substitution increases the degree in \(t\) by at most
\(\deg_Y R\). After \(D+1\) coefficient choices, substitute the
resulting candidate polynomial in the original equation and
keep it exactly when the resulting polynomial in \(t\) is zero.
The depth, degrees, and enumeration of roots over \(\F_Q\) give
polynomial work in \(Q,\ell_0\). Moreover, \(R(t,Y)\) is a
nonzero polynomial in \(Y\) over \(\F_Q(t)\), so it has at most
\(\deg_Y R\le W/D\) distinct polynomial solutions.

\paragraph{Selecting and fixing a restriction.}
To choose the true restriction, sample an anchor \(z_0\) uniformly
in the field cube, a uniform nonzero \(t_0\), and a uniform \(\beta\),
independently. Supply \(p(z_0)\) as advice and solve
\(C(t_0)=z_0\) for \(\alpha\).
\[
\alpha=\frac{z_0-x-\beta t_0^2}{t_0}.
\]
For fixed \(x,t_0,\beta\), this is a bijection from \(z_0\)
to \(\alpha\), since \(t_0\ne0\). Therefore for each \(t_0\)
the pair \((\alpha,\beta)\) is uniform on the product of two
field cubes. The curve has the distribution just analyzed
and is independent of \(t_0\).

Build the candidate list as a deterministic function of the
curve and the predictor alone. The anchor and its advised value
are used only in the selection step. Conditional on the curve,
the list is thus fixed and \(t_0\) is still uniform over the
\(Q-1\) nonzero parameters. Each wrong candidate
differs from the true restriction by a nonzero polynomial of
degree at most \(D\), so it can agree at at most \(D\) parameters.
Since \(p(z_0)=p(C(t_0))\), the chance that any wrong candidate
agrees with the advice at \(t_0\) is at most
\((W/D)\cdot D/(Q-1)=W/(Q-1)\). Except with probability at most
\[
16/(\eps^2 Q)+W/(Q-1)<1/10,
\]
the true restriction is present and is the unique match at the
anchor. Here \(W/(Q-1)\le\eps/2\) since \(Q\ge2\), and the first
term is at most \(16\eps^2/(10^6(\ell_0+1))\). Return the value
of the unique matching candidate at zero as a bit, using a fixed default
bit if the match is ambiguous, absent, or has a non-Boolean value
at zero.

Repeat with \(h=4(\ell_0+1)\) independent choices and use a majority
of the output bits, with a fixed rule for ties. Failure on a fixed
target requires at least \(h/2\) failed repetitions. Summing over
subsets of \(h/2\) repetitions bounds this probability by
\(2^h(1/10)^{h/2}\).
Taking a union bound over all \(2^{\ell_0}\) Boolean inputs gives
\[
 2^{\ell_0}2^h(1/10)^{h/2}
 =2^{\ell_0}(4/25)^{\ell_0+1}
 =\frac{4}{25}\left(\frac{8}{25}\right)^{\ell_0}<1.
\]
Thus there is one collection of anchors \(z_0\), advised
values \(p(z_0)\), and choices of \(\beta,t_0\) that works
on every Boolean input. The reconstruction circuit may hardwire
these data and compute \(\alpha\) anew from its input \(x\) in
each repetition. The data consist of \(h\) pairs of field vectors
and \(h\) pairs of field elements, so they occupy polynomially many
bits in \(\ell_0\) and \(\log Q\). These constants establish the
existence of a circuit for \(f\) in the reconstruction argument.
The deterministic test itself enumerates seeds and evaluates the
supplied table.
The resulting computation uses polynomial time in \(Q,\ell_0\)
and the predictor size. In particular, the lists are found by
enumerating \(u,v\) and evaluating the predictor, and the linear
systems can be solved by elimination. Field arithmetic uses the
representation from Lemma~\ref{lem:field-construction}. Inversion
can enumerate the \(Q-1\) nonzero elements. A deterministic
computation of polynomial time on polynomially many bits can
be made into a circuit by storing its configurations as bit
vectors and applying a Boolean circuit for each successive step.
For tape computations, scanning the stored cells to update the
heads and the symbols takes polynomially many gates per step.
This proves the reconstruction size bound, since \(Q\) is polynomial
in \(\ell_0\) and \(1/\eps\).

\paragraph{Generating and testing the seeds.}
Choose a field of size \(q_0\) a power of two in
\([\ell_1,2\ell_1]\), and fix \(\ell_1\) distinct field elements.
On this domain take the graphs of \(m\) distinct polynomials of
degree at most \(d_0=\lceil\log_{q_0}(m+1)\rceil\). There are
\(q_0^{d_0+1}\ge m\) coefficient tuples, so we can enumerate the
first \(m\) in a fixed order. Since \(q_0\ge2\), we have
\(d_0\le\lceil\log(m+1)\rceil<\ell_1\), using
\(\log Q\ge4\log(m+1)\). Their graphs
\(I_1,\ldots,I_m\) in a universe of \(\ell_1 q_0\) coordinates
have size \(\ell_1\) each. Distinct graphs intersect in at
most \(d_0\) points by the root bound. From a seed \(s\) on
this universe form the \(m\)-bit string whose \(i\)-th bit is
\(g(s|_{I_i})\), reading each graph in the fixed domain order.

\paragraph{From a seed distinguisher to a predictor.}
Suppose the acceptance probabilities of \(A\) on generated and
uniform strings differ by more than \(1/3\). For \(0\le i\le m\),
let the \(i\)-th intermediate distribution take its first \(i\)
bits from one uniform seed and its remaining bits uniformly and
independently of the seed. The endpoint probabilities differ by
the sum of the \(m\) adjacent differences. Therefore some adjacent
difference, between steps \(i-1\) and \(i\), has absolute value
greater than \(1/(3m)\). At this step the first \(i-1\) bits use the
same seed in both distributions, and the only change is that
position \(i\) goes from a fair bit to \(g(s|_{I_i})\).

Choose the sign of this difference and fix both the seed outside
\(I_i\) and the uniform bits after position \(i\) so that the
signed difference remains greater than \(1/(3m)\). Such fixings
exist by averaging. The restriction \(u=s|_{I_i}\) still ranges
uniformly over the \(\ell_1\)-bit inputs to \(g\). Each earlier
generated bit is now a function of at most \(d_0\) coordinates of
\(u\), since these are the coordinates in the corresponding
intersection with \(I_i\). Its truth table of length at most
\(2^{d_0}\le 2(m+1)\) can be hardwired into the predictor circuit.

\begin{samepage}
\smallskip
\noindent\textit{Example of a graph restriction.}
For a two-point domain \(\F_2\), take the graphs of \(y=0\)
and \(y=x\). They are
\(I_1=\{(0,0),(1,0)\}\) and \(I_2=\{(0,0),(1,1)\}\).
When the seed outside \(I_2\) is fixed, its bit at \((1,0)\)
is fixed and its bit at \((0,0)\) is the only free bit read
by the first graph. The earlier generated bit on \(I_1\)
is then a function of this one bit. Its two values can be
stored in a lookup table. In the general construction the
free coordinates read by an earlier graph are precisely its
intersection with the current graph.\par
\end{samepage}

Let \(A_b(u)\) be the acceptance bit after those fixings when the
changed output bit is \(b\). For fixed \(u\), the generated case
gives acceptance \(A_{g(u)}(u)\). An independent fair bit gives
acceptance probability \((A_0(u)+A_1(u))/2\). Averaging the
difference over \(u\) gives
\[
\frac12\mathbb E_u\bigl[A_{g(u)}(u)-A_{1-g(u)}(u)\bigr].
\]
For example, if \(A_0(u)=0\) and \(A_1(u)=1\), using \(g(u)\)
instead of a fair bit changes the acceptance probability by
\(+1/2\) when \(g(u)=1\) and by \(-1/2\) when \(g(u)=0\).
These are exactly the pointwise advantages of predicting \(1\).
Reversing the sign gives the advantages of predicting \(0\).
When the two acceptance bits are equal, the probability gap
is zero and a fair tie bit has zero advantage.

For positive sign, predict the bit giving the larger acceptance
value. For negative sign, predict the bit giving the smaller value.
With a fair tie bit, the pointwise advantage over \(1/2\) is
the chosen sign times \((A_{g(u)}-A_{1-g(u)})/2\).
Fixing one tie bit preserves at least the mean advantage.
This gives a predictor for \(g\) of advantage greater than
\(1/(3m)>\eps\) and size polynomial in \(S,m,\ell_1\).
The reconstruction gives an exact circuit for \(f\) of size
bounded by a fixed polynomial \(P(\ell_0,m,S)\), contrary to
the hardness hypothesis.

\paragraph{Correctness and time of the test.}
The reconstruction and the preceding argument show that the
hardness hypothesis bounds the acceptance gap by \(1/3\). The
test accepts exactly when all seeds produce acceptance. If the
uniform acceptance probability is one, \(A\) accepts every
\(m\)-bit string, including every generated string. If the uniform
probability is at most \(1/3\), the seed acceptance probability is
at most \(2/3\), so some seed is rejected.

In the seed case \(m>\ell_0+1\), the choice of field gives
\(\log Q=O(\log(m+2))\). The seed universe has at most
\(2\ell_1^2\) coordinates. To evaluate one bit \(g(s|_{I_i})\),
scan the \(2^{\ell_0}\) truth-table entries in address order,
accumulating the sum for \(p\) in the field, and then take the
binary inner product. A seed thus takes at most \(m\) scans of the
input table with polynomial work per entry in \(m,\ell_0\),
including the cost of field arithmetic. Constructing the fields
and graph labels and evaluating \(A\) use polynomial work in
\(S,m,\ell_0\). The seed counter, scans, arithmetic, and circuit
evaluation can all use a fixed number of tapes. Multiplying the
per-seed cost by at most \(2^{2\ell_1^2}\) seeds gives
\eqref{eq:seed-test-time}, since \(2\ell_1^2+\ell_0\) is
\(O((\ell_0+1)^2\log^2(m+2))\).
\end{proof}

\subsection{The accepting-witness conclusion}

\begin{lemma}\label{lem:witness}
Assume \(\NEXP\subseteq\mathrm P/\mathrm{poly}\). Fix a deterministic
verifier with time and witness length bounded by \(2^{(n+1)^{O(1)}}\),
where \(n\) is the instance length. There is a polynomial bound in
\(n\) such that every instance with an accepting witness has one
whose bits, as a function of their binary addresses, are computed by
a circuit of size at most that bound. The bound is uniform over
instances of the verifier and the circuit may depend on the instance.
\end{lemma}

\begin{proof}
Suppose there is no common polynomial bound on accepting witness
circuit size. We use instances all of whose accepting witnesses
have high circuit complexity. Given such an instance as advice,
a nondeterministic machine can guess and check an accepting witness,
then use the verified table to test a randomized verifier
deterministically. The test lets the machine decide a polynomial-space
language chosen to have large circuits. Fixing this machine and the
advice in circuits for a universal nondeterministic language will
contradict that size requirement.

The order of choices in the construction below is
\[
 c\ \longrightarrow\ e\ \longrightarrow\ H\
   \longrightarrow\ (m,S)\ \longrightarrow\ k\
   \longrightarrow\ (n,w_n)\text{ at bad lengths}.
\]
The time-cap exponent \(c\) defines the universal language,
whose circuit-size exponent \(e\) determines how hard \(H\)
must be. Once \(H\) is fixed, its verifier determines the
bounds \(m,S\) for the acceptance circuit. The witness-hardness
exponent \(k\) is chosen to exceed the resulting test
requirements. We then choose the bad instances \(w_n\), each
of which has only accepting witnesses above that hardness
bound.

\paragraph{Normalizing the witness table.}
Choose a fixed positive integer \(a\) so that at all sufficiently
large lengths the maximum witness length plus \(\ell_0=(n+1)^a\)
is at most \(2^{\ell_0}\). Normalize the verifier to read a table
of exactly \(2^{\ell_0}\) bits. For a known witness length, put the
witness first and pad with zeros. For variable lengths, put the
length in an \(\ell_0\)-bit header followed by the witness and
zeros. Check that the declared length is within the verifier's bound
and that the witness block fits in the table, then run the verifier
on that block as a string of the declared length. Each original
accepting witness has such an accepted encoding, and each accepted
encoding yields an original accepting witness. The normalized
verification still takes \(2^{(n+1)^{O(1)}}\) time, including a scan
or copy of the padded string if needed.

A circuit for an accepted table gives a circuit for its witness by
extending a witness bit address to \(\ell_0\) bits and adding the fixed
block offset for this encoding before querying the circuit. Binary
addition uses polynomial size in \(\ell_0\). Thus under the contrary
assumption the normalized verifier also has no common polynomial
bound on accepting table circuit size. For every fixed \(k\) there
are infinitely many lengths \(n\) with an \(n\)-bit yes-instance
\(w_n\) for which every accepted table has circuit size greater than
\(n^k\). Otherwise a bound of \(n^k\) would hold past a fixed cutoff,
and the finitely many smaller instances, including any outside the
normalization range, could be included by enlarging the polynomial
bound. We call these lengths bad for the chosen \(k\).

\paragraph{Fixing the universal time cap.}
Write the normalized verifier's time bound as \(2^{O((n+1)^{d})}\).
Fix an integer \(c>\max(2a+4,d)\). Define \(U_c\) on encodings of a
nondeterministic machine, a data string \(y\), and an advice
string. With \(N\) the total encoding length, membership means
that some branch of the encoded machine accepts this pair of
strings within \(2^{N^c}\) simulated steps. Reject malformed
encodings. A universal simulation can represent all visited cells
and the transition table sequentially, check a guessed transition
at each simulated step, and count steps with a binary counter.
Polynomial overhead in the cap and input length gives a total
all-branch time bound of \(2^{O(N^c)}\), so \(U_c\) is in \(\NEXP\).
Consequently its circuits have size \(O(N^e)\) for some fixed
exponent \(e\), which we take to be an integer. Use length
headers and contiguous machine, data, and advice slots. For a
fixed machine and fixed \(n\)-bit advice, all \(n\)-bit data
strings use the same length \(N=O(n)\), and their data bits occupy
the same positions. Fixing the headers, machine and advice inputs
of the length-\(N\) circuit for \(U_c\) gives a circuit of size
\(O(n^e)\) on the data bits. The exponent is independent of the
machine and the advice, since the exponent came from the single
language \(U_c\).

\paragraph{A polynomial-space language with large circuits.}
We need a single polynomial-space language \(H\) requiring
circuit size greater than \(K_n=(n+1)^{e+2}\) at every
sufficiently large length. The following construction works
for each fixed exponent \(e\) independently of the circuit
assumption. There are at most
\(2^{O(K_n\log(n+K_n))}\) descriptions of circuits of this size
on \(n\) inputs, since each gate type and each connection can be
encoded using \(O(\log(n+K_n))\) bits. The number of \(n\)-input
truth tables is \(2^{2^n}\), and \(K_n\log(n+K_n)\) is polynomial
in \(n\). Hence a truth table missed by all such circuits exists
at every sufficiently large length.
Use the lexicographically first missing table for \(H\) at length
\(n\), with bit addresses in increasing binary order.

This table can be accessed in polynomial space. Test the all-zero
table and the lexicographic successor of each table represented by
a circuit within the bound, omitting successors of all-one tables.
For a candidate successor, its bits are obtained by finding the
rightmost zero of its predecessor and applying binary increment:
earlier bits are copied, that zero is set to one, and later bits
are set to zero. Store the predecessor circuit and the address
of its rightmost zero, which can be found with an \(n\)-bit counter.
Test whether a candidate is missing by enumerating all bounded-size
circuits and comparing table bits one by one. To keep the least
missing candidate found, store its description and compare it with
the current candidate at successive addresses until the first
difference. If the first missing table is nonzero, its immediate
predecessor is represented by a bounded-size circuit, so the search
considers the first missing table.
For example, if \(\mathtt{0010}\) is the first missing table in a
four-bit ordering, \(\mathtt{0001}\) must be represented. The rightmost
zero of \(\mathtt{0001}\) is in position three from the left. Its
successor copies the first two bits, sets the third bit to
one, and sets the fourth to zero. The search can generate
any requested bit of \(\mathtt{0010}\) from the circuit for \(\mathtt{0001}\)
and that carry position, using the same procedure on the
longer tables.

If no table is missing at a small length, use the all-zero table
there. Circuit descriptions, evaluations, and counters use
polynomial space.

\paragraph{Deciding the large-circuit language at bad lengths.}
Apply Lemma~\ref{lem:strategy-proof} to \(H\) under the circuit
assumption. Fix the randomized verifier and a polynomial size bound
for its guessed proof circuits. For a fixed input \(y\) of length
\(n\) and a valid guessed proof circuit, its acceptance predicate
on \(m=\poly(n)\) random bits has a Boolean circuit of size at most
\(S=\poly(n)\). Use a common random tape bound \(m\) and a common
circuit size bound \(S\) at each length, including every valid
strategy guess. Construct the acceptance circuit in polynomial
time by writing the configuration update for each step of the
verifier, with \(y\) and the strategy description fixed and the
random tape bits as the circuit inputs. The verifier evaluates the
strategy only on prefixes it has already seen, as in
Lemma~\ref{lem:strategy-proof}.

Choose \(k\) so that \(n^k>P((n+1)^a,m,S)\) for all sufficiently
large \(n\). At the infinitely many lengths with such a yes-instance
\(w_n\), give a fixed nondeterministic machine \(w_n\) as its advice.
The machine uses three separate objects.
\begin{itemize}
\item The advice instance \(w_n\) is fixed for this length. The
machine's data input is \(y\), whose membership in \(H\) is to be
decided.
\item A padded witness table for \(w_n\) is guessed and checked by
the normalized verifier. A branch rejects if this check fails.
On a passing branch, let \(f\) be the Boolean function given by the
verified table. At these lengths \(f\) has circuit size greater
than \(n^k\), so it supplies the hardness required by the test.
\item A strategy circuit for the verifier for \(H\) on input \(y\)
is guessed separately. Holding that circuit and \(y\) fixed yields
the acceptance circuit on \(m\) random bits.
\end{itemize}
Apply Lemma~\ref{lem:hard-table-test} to this acceptance circuit
using \(f\) as its hard truth table. If \(y\in H\), a branch can
use a verified witness table for \(w_n\) and the honest strategy
circuit for \(y\). This circuit makes the verifier accept on every
random string, so the deterministic test accepts. If \(y\notin H\),
every guessed strategy circuit has acceptance probability at most
\(1/3\), so the test rejects on every branch that reaches it.
The hardness promise of the deterministic test holds for every
accepted table at these bad lengths. Thus with \(w_n\) as advice
the machine gives the correct answer for every \(n\)-bit input \(y\).

All branches fit the cap \(2^{N^c}\) for sufficiently large \(n\).
Witness guessing and verification fit by the choice of \(c\).
By \eqref{eq:seed-test-time}, the seed test uses
\(2^{O((n+1)^{2a}\log^2(n+2))}\poly(n)\) time because \(m,S\)
are polynomial in \(n\). This fits the cap even though their
polynomial degrees may depend on \(H\), because \(c>2a+4\)
and \(N\ge n\). Therefore at every sufficiently large bad length
the capped universal computation agrees with the machine on all
data strings of that length. Fix the machine and the chosen advice
in the corresponding circuits for \(U_c\). This gives circuits
for \(H\) of size \(O(n^e)\) at infinitely many lengths, in
contradiction with the lower bound \(K_n=(n+1)^{e+2}\) at all
sufficiently large lengths. The accepting witness circuits must
therefore have a common polynomial size bound.
\end{proof}

\section{From faster SAT to the separation}\label{sec:transfer}

We first express acceptance within a given time horizon as the
existence of a trace certificate that passes local tests. Under the
circuit assumption, we use a small circuit for that certificate
and turn all of its tests into a single SAT instance. Delayed
diagonalization then rules out the resulting speedup on the same
machine model.

\subsection{Local verification of exponential traces}

\begin{lemma}\label{lem:local-trace}
Fix a nondeterministic multitape machine \(M\), an input \(x\) of
length \(n\), and a horizon \(U=2^m\), where \(m\ge1\).
An accepting branch of length at most \(U\) exists exactly when
there is a witness that passes every test below. For a fixed
\(M,n,m\), the witness is a binary table of length
\(2^w\le U\poly(n+m+2)\), with a fixed address width
\(w=m+O(\log(n+m+2))\). The test indices have a common length
\(m+O(\log(n+m+2))\). Given \(x,m\), and a test index, the
test and its bit addresses are computable in time polynomial in
\(n+m+2\), with polynomially many queries to witness bits by
address. Unused test indices always pass.
\end{lemma}

\begin{proof}
Give each accepting halt an absorbing transition that leaves the
state, tape symbols, and head positions unchanged. An accepting
branch of length at most \(U\) can then be padded to exactly \(U\)
transitions, including when its initial state is accepting. Rejecting
halts have no continuing transition. Conversely, stop a padded
accepting branch when it first reaches an accepting state to recover
a branch of the original machine.

\paragraph{Chronological checks.}
For each time \(0\le t<U\), the record stores the current and
next states, the current and next head positions, the symbols
read and written on each tape, and the transition choice.
Use a position range containing every cell reachable in \(U\) steps
and all cells initially occupied by the input or endmarkers. Each
head moves by at most one cell per step, so under the fixed tape
convention a range of \(O(n+U+1)\) consecutive positions per tape
suffices, with signed positions when needed. Its addresses have
\(O(m+\log(n+2))\) bits. The tests check that the field encodings
are valid and that the recorded transition choice, write symbols,
state change, and head moves follow the rule for the recorded state
and read symbols. Head moves use the machine's tape boundary
convention. If a transition leaves a cell unchanged, record its
read symbol as its written symbol. This includes every operation on
a read-only tape.

At time zero test the prescribed initial state and head positions.
For \(t<U-1\) require the next state and positions of record \(t\)
to equal the current state and positions of record \(t+1\).
Require the next state of record \(U-1\) to be accepting.

\paragraph{Tape consistency.}
For each tape, form one record per time, consisting of the current
address, the time, the read symbol, and the written symbol.
Figure~\ref{fig:trace-certificate} shows how the local tests
connect the chronological records to the sorted list.

\begin{figure}[htbp]
\centering
\setlength{\fboxsep}{6pt}
\begin{tabular}{@{}c@{\enspace}c@{\enspace}c@{\enspace}c@{\enspace}c@{}}
\fbox{\parbox[c][24mm][t]{0.235\linewidth}{\centering\small
\textbf{Chronological\\records}\par\smallskip
Record the address and the read and written symbols at each time.}}
&
\(\longrightarrow\)
&
\fbox{\parbox[c][24mm][t]{0.235\linewidth}{\centering\small
\textbf{Switch\\network}\par\smallskip
Match the input records and check each pass or swap.}}
&
\(\longrightarrow\)
&
\fbox{\parbox[c][24mm][t]{0.235\linewidth}{\centering\small
\textbf{Sorted\\records}\par\smallskip
Check address and time order, then check each read symbol.}}
\end{tabular}
\caption{Tape consistency in an accepting trace. The input checks
tie each tape record to its chronological step. The checked
switches certify that the sorted list contains the same records.
In address and time order, the preceding record for the same
address supplies the most recent write.}
\label{fig:trace-certificate}
\end{figure}

Require the list on each tape to be in lexicographic order by
\((\text{address},\text{time})\), checked at adjacent pairs. To
check a read symbol, look at the preceding entry of that list.
If it exists and has the same address, require its written symbol
to equal the current read symbol. Otherwise this is the first
visit to that address, so compare with the initial symbol, which
is determined by \(x\), the tape, and the address under the
initial tape convention.

To certify that the sorted list is a permutation of the original
records, use a network whose wire labels are \(m\)-bit integers.
Number their bit positions from \(0\) to \(m-1\).
The \(2m\) switch stages pair labels that differ in the successive
bit positions
\[
0,1,\ldots,m-1,\ m-1,\ldots,1,0.
\]
A switch passes both records through or swaps them according to
one witness bit. For a stage with pairing bit \(b\), label the
switch by the wire label with bit \(b\) equal to zero. The partner
wire is obtained by flipping \(b\). Number the layers from \(0\)
through \(2m\), with one record per tape and wire in each layer.
Stage \(\ell\) reads its two records from layer \(\ell-1\) and
writes them into layer \(\ell\), which is shared with the next
stage. Local tests compare the complete input and output records of
each switch according to its setting. At layer zero, the record on
wire \(t\) must match the tape data in the chronological record for
step \(t\), with the time field fixed to the integer \(t\). The
records at layer \(2m\), read in wire order, are the list on which
we check sorted order and read symbols.

\smallskip\noindent\textit{Routing every permutation.}
Induct on the number \(m\) of bits in a wire label. A single wire
needs no switches. For the inductive step, pair both inputs and
outputs by bit zero. Form a bipartite multigraph whose vertices
are the input pairs on one side and the output pairs on the other.
For each record draw an edge from its input pair to its prescribed
output pair. Each vertex has degree two because the desired routing
is a permutation. The components are even cycles, with parallel
edges giving cycles of length two. Alternating two colors on each
cycle gives one edge of each color at every pair.

Set the first switch of each pair so that its record of color
\(b\) goes to the wire with bit zero equal to \(b\). Every interior
stage leaves bit zero unchanged. After dropping that bit, the
interior stages in each half are the network on \(m-1\) bits.
Within each half, the edges of its color prescribe a bijection
between input pairs and output pairs, with one record per pair.
Route this bijection by induction. The last switch at each output
pair puts the two records arriving there onto their prescribed
output wires.

\begin{samepage}
\paragraph{Four-wire routing example.}
Use the permutation that exchanges \(01\) and \(10\) and
fixes \(00\) and \(11\). Let \(I_0,I_1\) denote the input pairs
\((00,01)\) and \((10,11)\), and let \(O_0,O_1\) denote the
same pairs at the output. Each edge below is labeled by the
record's input wire and its color in parentheses. The two copies
of \(I_0\) mark the beginning and end of the same cycle.
\[
 I_0\xrightarrow{00\,(0)}O_0
    \xleftarrow{10\,(1)}I_1
    \xrightarrow{11\,(0)}O_1
    \xleftarrow{01\,(1)}I_0 .
\]
The first stage passes the pair \((00,01)\) and swaps
\((10,11)\). The half with bit zero equal to zero then has
records \(00,11\) on wires \(00,10\), and the other half has
records \(01,10\) on wires \(01,11\). At the first middle stage
swap \((01,11)\) and pass \((00,10)\). Pass both pairs at the
second middle stage. Each record is now in its correct output
pair. The last stage passes \((00,01)\) and swaps \((10,11)\),
leaving records \(00,10,01,11\) on wires \(00,01,10,11\) in that
order, as required.
\end{samepage}

\paragraph{Completeness and soundness.}
A valid padded accepting trace supplies the chronological records.
For each tape, choose a permutation that sorts its records by address
and time, route it as above, and fill in the records at all layers.
Every test then passes.

Conversely, suppose all tests pass. Each checked switch preserves
the two records as a pair, and consecutive stages use the same
records at their shared layer. The sorted list on each tape therefore
contains precisely the records from layer zero, with the time fields
fixed by the network-input checks. In the group
for one address, each record after the first is preceded by the
record of the latest visit at a strictly earlier time. Thus the read
checks force every visit to read either the initial symbol or the
symbol written on that latest visit. Starting with the prescribed
initial configuration, induct on chronological time. The checked
read symbols agree with the tape contents at that time, the checked
transition specifies a legal successor, and the next record starts
in the state and head positions of that successor. This recovers
a genuine branch that reaches acceptance by time \(U\).

\paragraph{Addressing and running time.}
Use a rectangular address layout for the chronological records,
the switch settings, and the wire records at each layer of each
tape network. An address consists of an array tag, an \(m\)-bit
slot specifying a time or wire, and fields for tape, stage or layer,
and bit within a record, as applicable. Fix the field widths from
\(M,n,m\), allowing room for every value of each field and padding
unused slots. The number of tapes is fixed, the number of layers is
\(2m+1\), and the record width is polynomial in \(n+m+2\). The total
address width is therefore \(w=m+O(\log(n+m+2))\), so the full
binary table has length \(2^w\le U\poly(n+m+2)\).

Use a separate fixed layout for test indices. A tag specifies
whether the test checks a chronological record, a layer-zero
record, a switch, or an entry of the sorted list. One \(m\)-bit
field specifies the time, wire, designated wire of a switch, or
sorted-list position. A tape and a stage field are included where
needed. This gives a common width of \(m+O(\log(n+m+2))\) bits.
Unused codes pass, while the first or last valid positions use the
appropriate boundary checks. In particular, a switch test uses
only a designated wire whose pairing bit is zero. To form a bit
address for a record, copy the relevant fields from the test index
and supply a bit position within the record. To find a neighbor,
increment or decrement the time or list position when it exists,
or flip the pairing bit for a partner wire.

\begin{samepage}
\smallskip
\noindent\textit{Example of a switch-test address.}
Take \(m=3\) and the second stage, so \(\ell=2\) and the paired
wires differ in bit \(1\). The test index specifies the switch-check
tag, the tape, the stage, and the designated wire \(101\). Flipping
bit \(1\) gives the partner \(111\). The test reads the switch
setting for \(101\) at stage \(\ell\). It reads the records
on both wires at layer \(\ell-1\) and at layer \(\ell\),
using the record-bit field to address their individual bits.
It checks that these two records pass through or exchange
wires according to the setting. Here the wire label is the
\(m\)-bit field. The tag, tape, stage or layer, and record-bit
fields use \(O(\log(n+m+2))\) bits in total.\par
\end{samepage}

Each test handles only a fixed number of records and
uses polynomial time and polynomially many bit queries in
\(n+m+2\). Padding the rectangular address ranges still gives a
witness of length at most \(2^m\poly(n+m+2)\).
\end{proof}

\subsection{Uniform nondeterministic speedup}

The speedup guesses a circuit for the trace certificate and a
helper \(J(i,g)\) for the value of node \(g\) in the circuit \(C\)
that evaluates the local test at index \(i\). Use the convention
that \(C(i)=1\) means the test fails. Write \(\mathcal V(C)\) for
the set of all nodes of \(C\), including input nodes and constants.
Let \(g_{\rm out}\) be the output node, and let \(V_g(i)=1\) flag
disagreement between the helper's answer at node \(g\) and the
defining rule for that node. The circuit given to SAT is
\begin{equation}\tag{6a}\label{eq:trace-violation}
B(i)=J(i,g_{\rm out})\ \lor\ \bigvee_{g\in\mathcal V(C)}V_g(i).
\end{equation}
The first term flags a reported failure of the trace test. The
second flags an inconsistency at any node. In particular, the
input-node checks tie the helper to the specific index \(i\)
under test. The output node itself is checked even if it is an
input or a constant. Unsatisfiability of \(B\) certifies the
guessed trace at every index.

\begin{samepage}
\begin{lemma}\label{lem:exponential-speedup}
If \(\NEXP\subseteq\TC\), there are a fixed tape count \(k_0\)
and a fixed tape alphabet, both independent of the language, with
the following property. Every language in \(\operatorname{NTIME}(2^n)\)
has a nondeterministic decider on these tapes and alphabet with at
most two choices per step. On every branch on inputs of length \(n\)
it halts within
\[
t(n)=2^{n-\lfloor n^{1/3}\rfloor}
\]
steps for all sufficiently large \(n\). The length threshold may
depend on the language.
\end{lemma}
\end{samepage}

\begin{proof}
Fix a machine \(M\) for a language in \(\operatorname{NTIME}(2^n)\).
Choose a fixed integer \(c_M\ge1\) so that \(U=2^{n+c_M}\) covers
its running time on every branch. Use Lemma~\ref{lem:local-trace}
with \(m=n+c_M\). To verify a complete witness table,
enumerate all test indices and answer each bit query by a sequential
scan of the table with a binary address counter. There are at most
\(2^n\poly(n)\) indices, at most \(\poly(n)\) requests per index,
and at most \(2^n\poly(n)\) bits to scan per request. Even with these
scans the verifier runs in \(2^{O(n)}\) time and uses a witness
of length \(2^{O(n)}\).

By the bounded-fan-in simulation in Section~\ref{sec:sat},
the hypothesis implies \(\NEXP\subseteq\mathrm P/\mathrm{poly}\).
Apply Lemma~\ref{lem:witness} to the fixed trace verifier.
On each yes-input, a polynomial-size circuit supplies the bits
of an accepting witness. The table length and its address width
\(w\) are fixed by \(M,n,m\). In the normalization of
Lemma~\ref{lem:witness}, a known-length witness occupies the initial
block of the padded table. Setting any added high address bits to
zero therefore gives a circuit on the original \(w\)-bit addresses.

\smallskip\noindent\textit{The local test circuit.}
On input \(x\), guess a bounded-fan-in witness circuit \(D_x\)
of input width \(w\) within the fixed polynomial size bound.
Take a bounded number of binary guesses for a description with a
length field and padding. Reject a description with an invalid
encoding, input arity, size, or gate order. Let \(\mu\) be the
common test-index width, so \(\mu=n+O(\log(n+2))\) and \(\mu\ge n\).
For the guessed \(D_x\), construct a bounded-fan-in circuit \(C\)
on exactly these \(\mu\) index bits. Hardwire \(x\) and the
description of \(D_x\) in the polynomial-time local test. At a
witness query evaluate \(D_x\) on the computed address. The
combined deterministic computation takes polynomial time in \(n\)
because there are polynomially many queries and \(D_x\) has
polynomial size. Encode its configurations as in
Section~\ref{sec:witness}. Each update uses polynomially many
bounded-fan-in gates, by scanning the stored cells for the head
positions and updating the state, heads, and tape symbols. Writing
one update for each step gives \(C\) in polynomial time, with a
halted computation retaining its result through the remaining steps.
Then \(C(i)=1\) exactly when test \(i\) fails on the supplied table,
and \(C(i)=0\) at every unused index.

\smallskip\noindent\textit{Existence of an honest helper.}
Use the fixed gate-value language of encoded triples consisting
of a bounded-fan-in circuit, an input to that circuit, and a node
index. A triple is accepted when it is well formed and the indexed
node evaluates to one. Indices for input nodes and constants are
valid queries. This language is in \(\mathrm P\) by
topological evaluation of the described circuit, hence in \(\NEXP\).
The circuit assumption gives it a polynomial-size, constant-depth
\(\TC\) family. Encode the triple with length headers and separate
slots for the circuit, its input, and the node index. For fixed
\(C\), all queries about its nodes then have the same length. Fix
the description of \(C\) and the headers in the circuit at that
length, leaving precisely the \(\mu\)-bit index \(i\) and the
fixed-width node address \(g\) as inputs. This yields a helper
\(J(i,g)\) that answers each valid query correctly. Because
all the possible query lengths for legal guesses are polynomial
in \(n\), one polynomial size bound and one constant depth bound
suffice for every such helper. The circuit family gives existence
of the honest helper, which the speedup can guess.

\smallskip\noindent\textit{Checking both guesses.}
Guess a helper within these bounds using a bounded-length binary
description. Check its arity, basis, size, depth, and encoding in
polynomial time, rejecting illegal descriptions. To form \(V_g(i)\)
at an input node, compare \(J(i,g)\) with the corresponding index
bit. At a constant gate compare it with the prescribed constant.
At an internal gate compare it with the specified Boolean operation
applied to \(J(i,g')\) for its one or two predecessor nodes \(g'\).
Each comparison uses
constant-depth logic and a constant number of helper copies with
their gate addresses fixed. The disjunction in
\eqref{eq:trace-violation} uses an unbounded-fan-in OR, so \(B\) is
a polynomial-size \(\TC\) circuit of fixed depth, constructible
from the guesses in polynomial time. There are only polynomially
many checks, since there are at most \(\mu+\operatorname{size}(C)\)
nodes. All helper addresses have
been fixed inside it, leaving precisely the \(\mu\) free index bits.
For any fixed \(i\), if every \(V_g(i)=0\), the input and constant
checks give the starting gate values, and induction over the
topological order forces the correct value at every other gate.
Conversely, the correct gate values make every consistency check
zero. It follows that \(B(i)=0\) exactly when all helper values
at \(i\) are correct and \(C(i)=0\). Thus unsatisfiability certifies
both correctness of the helper and success of every trace test.

\begin{samepage}
\smallskip
\noindent\textit{Example of a false helper report.}
Take \(C(i)=\neg(i_1\land i_2)\) and \(i=(0,1)\), so the
AND gate evaluates to zero and the output to one. Suppose the
helper reports zero at the output. The NOT check flags that
report if the helper reports zero at the AND gate. If it reports
one at the AND gate, the AND check flags the report whenever
both reported input bits are correct. A change to either input
report is itself caught by its input check. Thus a false output
report at this index necessarily activates a consistency flag.\par
\end{samepage}

Apply Theorem~\ref{thm:circuit-sat} and accept on this branch
exactly when \(B\) is unsatisfiable. On a yes-input an accepting
witness circuit and an honest helper give such a branch. On a
no-input no trace passes every test, and the checked gate
identities prevent a helper from hiding a failed test. Each guess
uses only polynomially many binary choices, and a malformed
guess is rejected in polynomial time. The polynomial construction work and
\eqref{eq:circuit-sat-time} give a total bound
\[
\poly(n)+2^{\mu-\lfloor\sqrt\mu\rfloor}\poly(\mu)
 \ \le\ 2^{n-\sqrt n+O(\log(n+2))}
 \ \le\ t(n)
\]
for all sufficiently large \(n\). For the first inequality, use
\(\mu-n=O(\log(n+2))\), \(\lfloor\sqrt\mu\rfloor\ge\sqrt n-1\),
and the polynomial factors in the setup and SAT time. For the
second, the difference \(\sqrt n-n^{1/3}\) dominates every fixed
multiple of \(\log(n+2)\).

\smallskip\noindent\textit{A common tape model.}
The tape count and alphabet can be chosen before \(M\). Use the
following implementations for the three parts of the computation.
\begin{itemize}
\item \textbf{Guessing and circuit construction.}
The description of \(M\), circuit bounds, and work layouts are
stored as binary data. A fixed-tape interpreter performs the
polynomial-time setup with polynomial overhead, using binary
branching to write the guessed descriptions.
\item \textbf{Compilation and local checks.}
For \(\mu\) circuit inputs, the one-time compilation and each
full local check use at most \(2^{\mu^{3/8+o(1)}}\) time
before the relaxation to \(2^{\sqrt{\mu}}\) in
Sections~\ref{sec:transcript} and~\ref{sec:sat}. A fixed
polynomial simulation overhead for the compiler and for a single
check still fits in that relaxation. Tabulation pays that check
cost once per factor entry, as in Section~\ref{sec:sat}.
\item \textbf{Bulk counting.}
The sequential implementation of Section~\ref{sec:summation}
uses a fixed number of tapes. A batch of \(V\) records takes
\(V\poly(n,\log V)\) time, since the record width is polynomial
in \(n\) here and sorting and merging use a polynomial number
of passes in the record width and \(\log V\). The total record
counts are those used in the SAT time bound. Use this implementation
directly on its fixed number of tapes. The fixed implementation's
tape symbols can be encoded in constant-length blocks of a common
alphabet.
\end{itemize}
These parts together use a common finite number \(k_0\) of tapes
and one fixed alphabet and tape convention. The polynomial size
and time parameters may depend on \(M\) without changing that
model. Lengths below the threshold can be handled by a finite
table in the speedup machine's control, which uses the same tapes
and alphabet.
\end{proof}

\subsection{Delayed diagonalization}

On the interior of each interval, the diagonal machine simulates
one branch of a candidate machine at the next unary length. Its
nondeterministic acceptance bit therefore copies the candidate's
capped acceptance bit there. At the right endpoint it has time to
enumerate every branch of the capped computation at the first
length in the interval and return the complement of its answer.

\begin{lemma}\label{lem:exponential-diagonal}
For any fixed tape count \(k_0\) and tape alphabet, there is a
language in \(\operatorname{NTIME}(2^n)\) that has no
binary-branching decider on these tapes and alphabet with an
eventual all-branch time bound of \(t(n)=2^{n-\lfloor n^{1/3}\rfloor}\).
\end{lemma}

\begin{proof}
\textit{Enumeration and interval rules.}
Use the fixed tape count, alphabet, and tape conventions of the
model to be diagonalized. Enumerate descriptions of machines with
at most two successors per step. For code \(j\ge0\), take the
binary expansion of \(j+1\) and delete its leading one. Interpret
strings that fail the description or model checks as a rejecting
machine. At position \(i\ge1\) use code \(\nu_2(i)\), the number of
trailing zero bits in the binary expansion of \(i\). Each code
\(j\) occurs at every position \(2^j(2q+1)\) for integers \(q\ge0\),
so it recurs at arbitrarily large positions. The description at
position \(i\) can be obtained from the binary representation of
\(i\) and has length polynomial in \(i\).

Take \(a_1=16\) and \(a_{i+1}=2^{2^{a_i^2}}\).
Define a nondeterministic machine \(D\) that rejects strings other
than \(1^n\) with \(n>a_1\). On unary length
\(a_i<n<a_{i+1}\), simulate one nondeterministically selected
branch of machine \(i\) on \(1^{n+1}\) for at most \(t(n+1)\)
steps. Accept exactly when the simulated branch accepts within the cap.
On unary length \(n=a_{i+1}\), deterministically check whether
machine \(i\) accepts \(1^{a_i+1}\) on some branch within
\(t(a_i+1)\) steps. Return the complement of this bit.
Each capped simulation checks the initial configuration as well
as the configurations reached through the final allowed step. The
rules assign every unary length above \(a_1\) to exactly one
interval \((a_i,a_{i+1}]\).

\smallskip\noindent\textit{Computing the interval and time caps.}
Compute endpoints with every intermediate value truncated to
\(n+1\). For squaring, form the square of the bounded argument
and truncate the result. To compute a truncated power \(2^v\),
return \(n+1\) if \(v\ge\lceil\log(n+1)\rceil\), and otherwise
write out the power in binary. Truncation may be used between these
operations because squaring and taking powers of two are
nondecreasing on nonnegative integers and both send \(n+1\) to
values at least \(n+1\). Thus the computed endpoint is the minimum
of the true endpoint and \(n+1\). Stop at the first right endpoint
at least \(n\). Its left endpoint is still exact, and the right
endpoint distinguishes equality to \(n\) from exceeding \(n\).
There are at most \(n\) endpoints to compute since the true
endpoints are strictly increasing integers. All these operations
take polynomial time in \(n\). To compute the cap at a length \(j\),
find the largest integer with cube at most \(j\) by binary search,
subtract it from \(j\), and write the corresponding power of two
in binary.

\smallskip\noindent\textit{Time at interior lengths and endpoints.}
At an interior length, the interpreter initializes the simulated
input \(1^{n+1}\) and uses one work tape for each of the fixed
\(k_0\) simulated tapes, keeping each head at its current position.
It stores the state, transition description, and clock separately.
A step reads the symbols under the heads, scans the description to
find the applicable transitions, uses one nondeterministic bit if
there are two choices, and updates the simulated tape data, heads,
and clock. The clock has \(O(n)\) bits. Since the interval index
\(i\) is at most \(n\), the description has polynomial length in
\(n\) and every simulated step takes polynomial time in \(n\). Including
the polynomial setup, the time at interior lengths is bounded by
\[
\poly(n)\,2^{n+1-\lfloor(n+1)^{1/3}\rfloor}=O(2^n),
\]
since \((n+1)^{1/3}\) dominates \(\log n\).
At an endpoint, put \(s=t(a_i+1)\) and enumerate all
\(s\)-bit strings as branch histories. One history determines
one path up to the cap, with unused bits ignored when the
machine takes deterministic steps or halts early. All paths are
covered because there are at most two choices at each step.
Since \(s\le 2^{a_i+1}\) and \(a_i\ge16\), we have
\(s\le 2^{a_i^2}=\log n\) at the endpoint \(n=a_{i+1}\).
Thus the number of histories is at most
\[
2^s\le 2^{2^{a_i+1}}\le 2^{2^{a_i^2}}=n.
\]
Use an \(s\)-bit counter to enumerate the histories. Each history
requires at most \(s\) simulated steps, and resetting the tapes
requires clearing only the input and cells visited during those
steps. The description length and the work for each history are
polynomial in \(n\). Since there are at most \(n\) histories,
the endpoint computation is polynomial in \(n\), so it also fits
the \(O(2^n)\) bound. The machine \(D\) uses its own fixed finite
set of interpreter tapes. Thus \(L(D)\in\operatorname{NTIME}(2^n)\).

\smallskip\noindent\textit{Contradiction on one interval.}
Suppose a machine in the enumerated model decides \(L(D)\) and
halts on every branch within \(t(n)\) for all sufficiently large
\(n\). Take a repeated occurrence \(i\) with \(a_i+1\) beyond
this threshold. Write \(u_j\) for that machine's acceptance bit
on \(1^j\). The actual time bound ensures that the candidate's
capped and uncapped acceptance bits agree at every length used in
this interval. On input \(1^j\) in the interior, some branch of
\(D\) accepts exactly when some simulated branch on \(1^{j+1}\)
accepts. Agreement with \(D\) therefore gives \(u_j=u_{j+1}\) for
\(a_i+1\le j<a_{i+1}\). The interval therefore forces
the following two relations.
\begin{equation}\tag{D}\label{eq:diagonal-interval}
\begin{aligned}
 u_{a_i+1}=u_{a_i+2}=\cdots=u_{a_{i+1}}
   &\qquad \text{(one capped branch at the next length)},\\
 u_{a_{i+1}}=1-u_{a_i+1}
   &\qquad \text{(complement after exhaustive search)}.
\end{aligned}
\end{equation}
The first relation comes from the interior. At the right endpoint,
the search is over the branches on \(1^{a_i+1}\), so agreement
gives the second relation. Together they give the contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-exponential}]
Under \(\NEXP\subseteq\TC\), Lemma~\ref{lem:exponential-speedup}
fixes \(k_0\) and the alphabet uniformly for all languages in
\(\operatorname{NTIME}(2^n)\). Apply Lemma~\ref{lem:exponential-diagonal}
to that tape count and alphabet. Its language belongs to
\(\operatorname{NTIME}(2^n)\), so the speedup gives a decider in
the very model excluded by the diagonal lemma. This contradiction
proves \(\NEXP\not\subseteq\TC\).
\end{proof}

\section{From the exponential separation to
\texorpdfstring{\(\mathrm{NSUBEXP}\not\subseteq\NCone\)}{NSUBEXP versus nonuniform NC1}}
\label{sec:nsubexp}

We extend the argument of Section~\ref{sec:transfer} to a smaller
nondeterministic time class and to polynomial-size, logarithmic-depth
bounded-fan-in circuits. With the time convention of
Section~\ref{sec:conventions}, define
\[
\mathrm{NSUBEXP}=\bigcap_{\epsilon>0}\operatorname{NTIME}(2^{n^\epsilon}).
\]
For each fixed \(\epsilon>0\), the machine may depend on \(\epsilon\).

\begin{theorem}\label{thm:main-subexponential}
\(\mathrm{NSUBEXP}\not\subseteq\NCone\).
\end{theorem}

The local trace tests and the violation circuit from
Section~\ref{sec:transfer} are used with a shorter horizon. The
proof proceeds in the following order.
\begin{enumerate}
\item \textbf{SAT with a growing circuit parameter.}
Find a computable cutoff \(H(k)\) beyond which the SAT bound
holds for every circuit input width at parameter \(k\).
Use these cutoffs to choose a clock \(2^{a(n)}\) and a parameter
that grows with \(n\).
\item \textbf{Accepting witnesses at the new clock.}
Obtain small witness circuits from the
\(\mathrm{NSUBEXP}\subseteq\NCone\) assumption. The proof pads
honest strategy queries so that their language falls within
\(\mathrm{NSUBEXP}\).
\item \textbf{Speedup and diagonalization at the same clock.}
Verify the guessed trace within the faster bound at \(a(n)\)
and use the delayed diagonal construction to contradict that
bound on the same machine model.
\end{enumerate}

\begin{samepage}
\subsection{Effective cutoffs for the satisfiability algorithm}

\begin{lemma}\label{lem:effective-cutoffs}
There is a deterministic SAT algorithm with \(k\ge1\) supplied
as an integer input and with a tape count independent of \(k\).
There is a computable integer function \(H(k)\) such that for
every \(m\ge H(k)\) and every \(m\)-input circuit of fan-in at most
two, size at most \(m^k\), and depth at most \(k\lceil\log m\rceil\),
the algorithm decides satisfiability within
\(2^{m-\lfloor m^{1/3}\rfloor}\) steps. This time includes the
algorithm's setup with parameter \(k\).
\end{lemma}
\end{samepage}

\begin{proof}
We make the parameter choices and large-width estimates in
Sections~\ref{sec:transcript} and~\ref{sec:sat} effective. Write
\(\ell=\lceil\log m\rceil\),
let \(V,U\) be the quantities of Lemma~\ref{lem:uniform-referee}
at input length \(m\), and put \(X=2+U+\ell\). The proof obtains
computable thresholds for the following requirements, each valid
for every length beyond its threshold.
\begin{center}
\begin{tabular}{@{}p{0.30\linewidth}p{0.37\linewidth}p{0.25\linewidth}@{}}
\textbf{Quantity} & \textbf{Required bound} & \textbf{Where it is checked} \\
\hline
Tree size and height & At most \(m^B\) vertices and height at most
\(h\). & Unfolding and padding below. \\
Referee maps & Both logarithmic overheads at most \(\log V\) and
arity at most \(V^3\). & Referee inequalities. \\
Compiler and local checks & At most \(m^{1/3}\) transcript bits and
\(2^{\sqrt m}\) steps for compilation and for each full check. &
\raggedright Compiler parameters and work bounds.\tabularnewline
Summation and total time & \(L\ge 2^{16}T^{11}b\) and at most
\(2^{m-\lfloor m^{1/3}\rfloor}\) steps for SAT. &
Final cutoff comparison.
\end{tabular}
\end{center}
Each threshold below applies at every larger width. Their maximum
therefore gives one cutoff for the construction and its time bound.
The last step also accounts for the time the algorithm spends
computing this preliminary cutoff.

Unfold the binary circuit and group \(\lfloor(\log m)/10\rfloor\)
levels at a time as in Section~\ref{sec:sat}. For \(m\ge 2^{20}\)
the group length is at least \((\log m)/20\). Dividing the depth
bound \(k\lceil\log m\rceil\) by this length and rounding up gives
height at most \(h=40(k+1)\). Each fragment has at most
\(m^{1/10}\) frontier nodes. Before grouping, the unfolded tree
has at most \(2^{k\lceil\log m\rceil+1}\le 2^{k+1}m^k\)
vertices. Grouping does not increase the number of vertices.
Allowing a factor of \(h+2\) for the identity padding of
Section~\ref{sec:transcript}, set \(B=4(k+1)\) and require
\(m^{B-k}\ge 2^{k+1}(h+2)\). This ensures the padded vertex count
is at most \(m^B\) at every larger width as well.

\paragraph{Computable comparisons on a whole tail.}
We use dyadic intervals to turn the numerical estimates into
integer cutoffs. For positive rational \(C,\alpha\) and a
nonnegative integer \(b\), the bound \(C(z+2)^b2^{-\alpha z}\)
has successive ratio
\[
 2^{-\alpha}\left(1+\frac1{z+2}\right)^b.
\]
The ratio is nonincreasing and tends to \(2^{-\alpha}<1\).
Choose a rational number strictly between this limit and one,
then find the first \(z\) past which the ratio is at most that
number. The ratio remains at most that number, so a finite search
for a bound smaller than any prescribed positive rational tolerance
gives a cutoff valid on the whole tail. Comparisons involving rational
powers of two can be made by clearing denominators in the exponents
and comparing integer powers. Bounds of the form \(C/\sqrt z\) can
be made smaller than a prescribed tolerance by squaring. Finite
sums of these bounds can be treated term by term with a share of
the tolerance for each term.

\paragraph{Numerical inequalities for the referee.}
In Lemma~\ref{lem:short}, let \(x=\log\max(16,N_*)\).
The stated coefficient count and goodness bound give logarithmic
overheads at most
\[
 b+q+bh_0\log(q+1),\qquad 5+128b\lceil\log q\rceil(b'+1),
\]
for the output-length ratio relative to \(\max(16,N_*)\) and
for \(32\gamma\), respectively. To measure the ratio relative to
\(N_*\), add at most four to the first logarithm.
For \(y=\log x\ge2\), the parameters satisfy
\[
 q\le1+x/y^2,\qquad b\le(1+y)^2,\qquad
 \lceil\log q\rceil\le y+2,\qquad b'+1\le3(1+y)^2.
\]
Also \(\log(q+1)\le y+1\) and \(x/y^2\le x/y\).
Substituting these bounds and
\(h_0=64(b'+1)\) shows that each logarithm is bounded by
\(2^{10}(1+x/\log x+(1+\log x)^5)\), including the possible
extra four. For input lengths at most \(m^2\) and \(m\ge4\),
we have \(x\le2\ell\). Since \(x/\log x\) is increasing on
\([4,\infty)\), a common upper bound for the logarithms is
\[
 C_{\rm ref}\left(1+\frac{\ell}{\log\ell}+(1+\log\ell)^5\right),
 \qquad C_{\rm ref}=2^{16}.
\]
This also bounds \(\log(18(2\ell)^2)\).

By definition, \(\log V\ge\ell/\sqrt{\log\ell}\) for
\(\ell\ge16\). On \(2^z\le\ell<2^{z+1}\), the ratio of the
common upper bound to \(\log V\) is at most
\(C_{\rm ref}(z^{-1/2}+2(z+2)^6 2^{-z})\). As an example of the
whole-tail comparison, the successive ratio of the second term
without its constant factor is \(\frac12((z+3)/(z+2))^6\).
Once it is at most \(3/4\), the geometric bound with ratio
\(3/4\) applies at every subsequent \(z\). Thus we can compute a
cutoff making the common upper bound at most \(\log V\). This
gives both logarithmic referee inequalities and \(18(2\ell)^2\le V\).

To bound \(X\), use \(s_0\ge\sqrt{\log\ell}/2\) for \(\ell\ge16\).
Then \(\log U=8\lceil\ell/s_0\rceil\le16\ell/\sqrt{\log\ell}+8\),
and \(\log X\le2+\max(\log U,\log\ell)\). For \(\ell\ge64\),
\(\log\ell\le\ell/\sqrt{\log\ell}\), as follows on the dyadic
intervals from \((z+1)^2\le2^z\) for \(z\ge6\). Consequently
\(\log X\le64\ell/\sqrt{\log\ell}\). For
any positive integer \(C\) and rational \(\varepsilon>0\), take
\(\ell\ge2^z\) with \(z\ge6\) and \(128C/\sqrt z\le\varepsilon\).
Then \(C\log X\le\varepsilon(\ell-1)\le\varepsilon\log m\),
giving \(X^C\le m^\varepsilon\) on a computable tail. In
particular, require \(V\le X\le m^{1/16}\). The two referee input
lengths, bounded by \(m^{1/8}V^3\) and \(m^{1/8}(1+V^4)\),
are then below \(m^2\), as required for the uniform overhead
estimates.

\paragraph{Parameters and lower bounds in the compiler.}
Set \(A_0=8B+1\), take \(r=v=M=1000(h+1)A_0\), and take
\(D\) to be the least power of two at least \(r\). These satisfy
the four communication inequalities in Section~\ref{sec:transcript}.
Put \(\kappa=rD+D-1\), \(J_0=D(M-1)+1\),
\(\beta=8\kappa vM J_0\), and
\(\eta=(128\beta^{h+1})^{-1}\).
The root has at least \(m^{1/128}\) players for \(m\ge2^{128}\).
In a call with \(q\) players, require
\(\log q\ge4\kappa vM(J_0+1)\). Write \(a_{\rm f}\) for the
field exponent called \(a\) in Section~\ref{sec:transcript}. Then
\[
 a_{\rm f}\ge\frac{\log q}{4\kappa vM},
 \qquad
 \left\lfloor\frac{a_{\rm f}}{J_0}\right\rfloor
   =\left\lfloor\frac{\log q}{2\kappa vM J_0}\right\rfloor
   \ge\frac{\log q}{4\kappa vM J_0}.
\]
Hence both \(|E|=2^{ra_{\rm f}}\), the child population, and
\(u=2^{\lfloor a_{\rm f}/J_0\rfloor}\), the projected population,
are at least \(q^{1/\beta}\). The same requirement gives
\(a_{\rm f}\ge J_0+1\) and hence \(|K|=2^{a_{\rm f}}\ge J_0\),
so the construction has enough distinct projection points.
Starting from \(m^{1/128}\), at most
\(h+1\) passage steps give populations at least \(m^\eta\).
Taking \(\eta\log m\ge4\kappa vM(J_0+1)\) ensures the
lower-bound calculation applies at every step of this induction.
The populations never exceed the root population \(m^{1/64}\).
The gate-label degree parameter is the least integer \(d\) with
\(q^d\ge m^{8B}\). Thus
\(d\le 8B\log m/\log q+1\le 1+8B/\eta\) and
\(d\log q\le A_0\log m\).
Use the integer upper bound \(d_*=1+\lceil 8B/\eta\rceil\).
A common bound for the miss counts is
\(\Delta=\max(1,(J_0v)^h,Dd_*)\).

For a short-list call, choose \(L_*=1+\lceil4(B+1)/\eta\rceil\)
as a bound on the number of merges. The array side length
\(\lfloor\sqrt q\rfloor\) is at least \(m^{\eta/4}\) once
\(m^{\eta/4}\ge2\). An array with \(L_*\) such coordinates
can hold all \(m^B\) lists before padding, so the construction
needs at most \(L_*\) merges. A bound on all list and mask
degrees is obtained by starting with \(D_0=1\) and iterating
\[
 j_i=\min\{j\ge1:2^j>\Delta D_i\},\qquad
 D_{i+1}=(1+2j_i)D_i
 \quad(0\le i<L_*).
\]
In merge \(i\), the entering degree is at most \(D_i\), the
subdivision depth is at most \(j_i\), and the mask and replacement
degrees are at most \(D_{i+1}\), by the calculation in
Section~\ref{sec:transcript}. Put \(D_{\max}=\max_{0\le i\le L_*}D_i\).
In an interpolation at degree bound \(D_*^{\prime}\), use
\(s=\Delta D_*^{\prime}\le\Delta D_{\max}\). The number of vectors
to avoid is at most
\(\sum_{i=0}^{s-1}\binom qi2^i\le (2q+2)^s\) for \(s\ge1\).
A search of the binary vectors in dimension one greater than the
ceiling of the logarithm of this bound therefore works. As
\(q\le m\), the dimension is at most \(1+s(2+\ell)\), hence
at most \(C_{\rm int}(1+\ell)\) for
\(C_{\rm int}=3(1+\Delta D_{\max})\). The case \(s=0\) uses no
coordinates.

\paragraph{Effective size and work bounds.}
We first bound the lists before invoking the referee maps. In
merge \(i\), a child length grows by a factor at most
\(1+U+(U+1)U=(U+1)^2\le X^2\) per subdivision. If entering lengths
are at most \(m^{1/10}X^{C_i}\), the intermediate lengths are at
most \(m^{1/10}X^{C_i+2j_i}\). There are at most
\((j_i+1)U^{j_i}\) subdivision positions in a batch, at most
\(2U+1\) selected lists and map outputs per position, and at most
\(C_{\rm int}(1+\ell)\) interpolation polynomials per coordinate.
Each map output has at most \(U\) times the local list length.
Thus a replacement list is bounded by
\(3(j_i+1)C_{\rm int}m^{1/10}X^{C_i+3j_i+3}\). Starting with
\(C_0=0\), one can take
\[
 C_{i+1}=C_i+3j_i+3+\lceil\log\bigl(3(j_i+1)C_{\rm int}\bigr)\rceil .
\]
Take \(C\) large enough to dominate these exponents, the
intermediate-list exponents, and all \(j_i\). Then the upper bound
on list lengths is \(m^{1/10}X^C\) and the team size
\(k_{\mathrm{ref}}^{j_i}\) is at most \(X^C\). Requiring
\(X^C\le m^{\min(1/64,\eta/4)}\) keeps the list lengths below
\(m^{1/8}\), and the teams fit since the batch has at most
\(\sqrt q\) lists and each team uses at most \(m^{\eta/4}\le q^{1/4}\)
players. At the final publication, each monomial has a viewer
once \(m^\eta>\Delta D_{\max}\).

For the communication bound, put \(\delta=1/64\) and
\(\theta=1/(1000(h+1))\). The field powers in
Section~\ref{sec:transcript} give at most
\(m^\theta\), \(m^{\delta+2\theta}\), and \(m^\theta\)
for the three counts there before multiplying by the numbers of
slots, matchings, and chosen points, respectively. These last
factors are computable from the parameters. To see the bounds,
use \(d\log q\le A_0\log m\) and
\(a_{\rm f}\le\log q/(2\kappa vM)\) in the three field powers.
In the second power, \(|E|^D\le q\), and the other two
contributions are bounded by \(m^{A_0/(2r)}\) and
\(m^{A_0/(2v)}\). There are at most a computable constant
times \(m^{h\theta}\) recursive gate calls, by summing the
child-call bound over the levels. At each public key or completed
list, count the message slots for at most \(m^{1/64}\) current
players, with at most \(m^{1/10}X^C\) bits per player. These slots
remain separate even when several current players have the same
original representative. Summing the contributions, and enlarging
\(C\) for the computable constant factors, bounds the transcript
length, including the root shares, by
\[
 m^{1/10+2\delta+1/100} X^C .
\]

The compiler and a full local check take time at most
\(2^{m^{3/8}X^C}\) for a computable enlargement of \(C\).
To obtain such an enlargement, count the loops in the constructions
using the following bounds.
\begin{itemize}
\item In structural work, the number of padded lists in a call is
at most \(m^{L_*}\), and a formal product occurrence is specified
by source and target rows, an argument position, a matching,
and a tuple of roots. Since \(|E|^D\le m\), there are at most
a computable constant times \(m^{2B+2}\) such occurrences.
The original input bits are also within this bound. Polynomials
of degree at most \(D_{\max}\) over \(P_0\) formal bits
can be stored using at most \((P_0+1)^{D_{\max}}\) monomials.
Testing viewers, enumerating vectors and their forbidden spans,
and solving the interpolation systems can be done by explicit
enumeration and elimination on these lists. For the vector search,
there are at most \(2^{C_{\rm int}(1+\ell)}\) vectors to try, and
the previous spans can be enumerated by choosing fewer than \(s\)
previous vectors and their binary coefficients. Here \(s\) is
bounded by \(\Delta D_{\max}\). Field construction uses at most
two successive extensions from \(\F_2\), with the enumeration bounds
of Lemma~\ref{lem:field-construction}. The matching system depends
only on the integer parameters chosen from \(k\) and can be solved
in the cutoff computation to obtain a bound on its cost.
\item The referee search tries at most \(2^{O(\lambda^3U^3)}\)
arrays at each arity and length \(\lambda\le m^{1/8}\).
The accompanying tables have size \(2^{O(\lambda U^2)}\).
Truth tables on replacement lists have at most
\(2^{m^{1/10}X^C}\) entries by the list-length bound.
The array dimensions and the corresponding loop bounds are
given in Section~\ref{sec:transcript}. Each elimination,
truth-table substitution, or lookup by sequential scans has
a fixed polynomial work bound in these sizes. At a gate the
indicator expansion uses at most \(2^{J_0 m^{1/10}}q^{J_0}\)
products per row.
\item To bound nested evaluations, multiply the per-level work
bounds along at most \(h\) gate levels and at most
\(\sum_{i<L_*}(j_i+1)\) list stages per gate level. At each
stage the polynomial structural enumerations and the table and
indicator sizes just bounded also bound the number of recursive
requests. Multiply by the number of message positions for a full
local check. This counts evaluation with a supplied transcript
prefix, so there is no loop over transcripts.
\end{itemize}
For an explicit procedure to combine the bounds, fix implementations
of binary arithmetic, sequential array scans, and elimination once.
For each, count the nested loops in the array dimensions, record
widths, and operand lengths to obtain a polynomial upper bound.
Use those bounds when substituting the displayed sizes in the three
rules. Multiply for nested loops and for nested evaluation requests,
and add for sequential calls. The numbers of gate and short-list
stages in these products are bounded by the computable integers
above. Thus all exponents and constant factors in these work
bounds can be computed from \(k\). For example, the logarithm
of a factor \(c m^p X^q\) is bounded by
\(\lceil\log c\rceil+(p+q)X\). For the exponential factors,
the largest power of \(m\) in an exponent is \(m^{3/8}\),
from \(\lambda^3\) in the referee search. Since \(U\le X\),
the product and sum bounds can be dominated by
\(2^{m^{3/8}X^C}\) by enlarging \(C\) by computable integers.
The construction uses the fixed tapes for these routines, and
any fixed polynomial overhead for their simulation can be
included in the same enlargement.

Choose the cutoff for this \(C\) with
\(X^C\le m^{\min(1/64,\eta/4)}\).
The transcript exponent is then at most
\(1/10+2\delta+1/100+1/64<1/3\), and the exponent of \(m\)
in the work bound is at most \(3/8+1/64<1/2\). The guards above
therefore give \(p\le m^{1/3}\) and compilation and full local
checks within \(2^{\sqrt m}\).

\paragraph{Tabulation, summation, and the final time bound.}
Take \(s=\lfloor\sqrt m\rfloor\), \(b=s+p\), and the private
block length \(L\) of Section~\ref{sec:sat}. We have
\(L\ge m^{63/64}/2-1\) and \(T^{11}b\le2m^{43/64}\).
For example, at every \(m\ge2^{64}\) we have \(L\ge m^{63/64}/4\),
which suffices for \(L\ge2^{16}T^{11}b\) because
\(m^{20/64}\ge2^{19}\). The same lower bound on \(L\) is at
least \(4\sqrt m\), which suffices for
\(L\ge s+p+\sqrt m+\log T\). Thus the tabulation and summation
work is bounded by \(2^{m-s}\) times a polynomial in \(m\), by
Section~\ref{sec:sat}. The polynomial exponent is computable:
per check we add polynomial work for copying its compiled data
and writing the entry, and Lemma~\ref{lem:sum} uses fixed
polynomial overhead in its record parameters, with
\(TL\le m\) and \(\log M_0=b+2\). Writing the truth-table tree
costs at most \(2^{m^{1/10}}\) times a polynomial with computable
exponent, using the vertex bound \(m^B\). This and compilation
within \(2^{\sqrt m}\) fit the same total bound. Verifying the
size and depth promises can be done in polynomial time in the
circuit description length, which is polynomial in \(m\) for
fixed \(k\).

Choose a computable integer \(P_k\) large enough so that this
work, together with polynomial-time setup, is bounded by
\(2^{m-s}(m+1)^{P_k}\). For \(m\ge2^{12}\),
\(\lfloor\sqrt m\rfloor-\lfloor m^{1/3}\rfloor\ge\sqrt m/2\).
To absorb the polynomial, on \(2^z\le m<2^{z+1}\) require
\(P_k(z+1)2^{-z/2}\le1/2\). The whole-tail comparison applies
to this bound and gives a computable cutoff. Beyond it,
\(P_k\log(m+1)\le\lfloor\sqrt m\rfloor-\lfloor m^{1/3}\rfloor\),
which gives the required SAT time.

\paragraph{Computing the final cutoff.}
Given \(k\), choose the compiler parameters, compute the work
bounds, and compute a threshold for each required construction and
tabulation inequality. Let \(H_0(k)\) be their maximum. This
preliminary computation is a terminating procedure with \(k\) as
input. The SAT algorithm runs it for at most \(m\) steps of that
procedure, then uses the fast routine if the computation finished,
\(m\ge H_0(k)\), and the circuit meets the size and depth promises.
Otherwise use exhaustive search for a well-formed circuit. Reject
malformed descriptions. The same loops and tape formats are used
for all \(k\).

To compute \(H(k)\), run the preliminary computation to completion
and count its steps \(s_0(k)\). The time-limited call in the SAT
algorithm, including bookkeeping, costs only polynomial time in
the width and the input description length. Include this cost in
\(P_k\) when computing the cutoff that absorbs the polynomial in
the preceding time comparison. Define \(H(k)\) as the maximum of
\(H_0(k)\), \(s_0(k)\), and that final time cutoff. At every promised
width \(m\ge H(k)\) the fast routine is used, and the stated time
bound includes the preliminary computation.
\end{proof}

\subsection{A subexponential clock}

We choose the circuit parameter slowly enough that the cutoff for
that parameter lies below the clock exponent. Run a fixed program
that prints pairs \((j,H(j^3))\) for \(j=2,3,\ldots\), in order.
On input length \(n\ge2\), simulate the first \(n\) steps of this
program. A pair is eligible if it has been printed in full and
\[
 2\le j\le\lfloor\sqrt{\lfloor\log n\rfloor}\rfloor,
 \qquad \lfloor n^{1/j}\rfloor\ge H(j^3),
\]
where the two inequalities test the degree and the cutoff,
respectively. Let \(J(n)\) be the largest eligible \(j\), or one
if there is none, and put \(a(n)=\lfloor n^{1/J(n)}\rfloor\).
For lengths zero and one set \(J(n)=1\) and \(a(n)=n\).
The bounded simulation produces only polynomially many bits in \(n\).
For each completed pair that passes the degree test, compute the
integer root by binary search, saturating tentative powers at
\(n+1\), and compare it with the printed cutoff. The final
root uses the same procedure. Thus \(J(n)\) and \(a(n)\)
are computable in polynomial time in \(n\).

For each fixed \(j\ge2\), let \(s_j\) be the step at which
the program finishes printing the pair \((j,H(j^3))\).
The three eligibility conditions for this \(j\) hold whenever
\[
 n\ge \max\{s_j,\,2^{j^2},\,H(j^3)^j\}.
\]
The first term makes the complete pair available within the
simulation budget. The second is the length needed for
\(\lfloor\log n\rfloor\ge j^2\), and the third ensures
\(\lfloor n^{1/j}\rfloor\ge H(j^3)\).
The simulated output only grows with \(n\), and for fixed \(j\)
the integer root and degree bound are nondecreasing in \(n\).
Thus an eligible pair remains eligible. Every term in the maximum
is finite for fixed \(j\), so each fixed \(j\) becomes eligible
eventually. Consequently \(J(n)\) is nondecreasing and tends to
infinity.
For all sufficiently large \(n\) we have
\[
\begin{gathered}
2^{\sqrt{\log n}}-1\le a(n)\le n,\qquad a(n)=n^{o(1)},\\
a(n+1)\le a(n)+1,\qquad
\log n\le J(n)\log(a(n)+1),\\
a(n)\ge H(J(n)^3)\qquad\text{when }J(n)>1 .
\end{gathered}
\tag{7}\label{eq:slow-clock}
\]
For the lower bound on \(a(n)\), \(J(n)\le\sqrt{\log n}\) gives
\(n^{1/J(n)}\ge 2^{\sqrt{\log n}}\). The bounds
\(1\le a(n)\le n^{1/J(n)}\le n\) and \(J(n)\to\infty\) give
\(a(n)=n^{o(1)}\). For the one-step bound, put \(j=J(n)\)
and \(A=a(n)\). The integer \((A+1)^j\) exceeds \(n\), so
\((A+2)^j>(A+1)^j\ge n+1\). Hence
\(\lfloor(n+1)^{1/j}\rfloor\le A+1\). Since \(J(n+1)\ge j\),
using \(J(n+1)\) at length \(n+1\) can only make this root
smaller. The logarithmic inequality follows from
\(n^{1/J(n)}<a(n)+1\). The last bound holds by eligibility.
In particular, each fixed power of \(\log n\) is
\(o(a(n)^\varepsilon)\) for each fixed \(\varepsilon>0\).

Each bound in \eqref{eq:slow-clock} is used in the speedup or
diagonalization. The relation \(a(n)=n^{o(1)}\) puts languages
decidable in time \(2^{O(a(n))}\) in \(\mathrm{NSUBEXP}\).
The lower bound on \(a(n)\) makes the saving in the exponent
large enough to absorb address and simulation overhead. The
one-step bound controls simulations at the next input length.
For the SAT call, the logarithmic inequality converts size and
depth estimates in terms of \(n\) to estimates in terms of the
circuit's input width \(m\). That width is at least \(a(n)\),
so the cutoff at parameter \(J(n)^3\) applies for all
sufficiently large \(n\).

\subsection{Small witnesses at this clock}

Assume \(\mathrm{NSUBEXP}\subseteq\NCone\),
and hence \(\mathrm{NSUBEXP}\subseteq\mathrm P/\mathrm{poly}\).

\begin{lemma}\label{lem:slow-witness}
Let a fixed deterministic verifier on \(n\)-bit inputs read
witnesses of length \(2^{2a(n)}\) and run in \(2^{O(a(n))}\)
time. Under the circuit assumption, there is a length threshold
such that every yes-instance of length \(n\) beyond that threshold
has an accepting witness table whose bit function on \(2a(n)\)
address bits has circuit size at most \(n^{J(n)}\) over the binary
basis of Section~\ref{sec:conventions}.
\end{lemma}

\begin{proof}
Suppose there are infinitely many lengths \(n\) at which some
yes-instance \(w_n\) has every accepting witness table of circuit
size greater than \(n^{J(n)}\). Call these bad lengths.

\paragraph{Fixing the size bound from a universal language.}
Define a universal language on triples consisting of a
nondeterministic machine description, an \(n\)-bit data string,
and an \(n\)-bit advice string. A legal triple belongs to the
language if some branch of the described machine accepts the
data with that advice within \(2^{a(n)^6}\) simulated steps.
Use length headers and separate slots as in the proof of
Lemma~\ref{lem:witness}. Check the encoding and compute \(a(n)\)
before simulating. For total query length \(N\), these operations
take polynomial time in \(N\), since \(n\le N\) on a legal query.
The simulation uses polynomial overhead in \(N\) and the step
cap, giving total time \(2^{O(a(n)^6+\log(N+2))}\) on every branch.
For every fixed \(\varepsilon>0\), \(a(n)^6\le n^{\varepsilon/2}\)
for all sufficiently large \(n\). The remaining finitely many
data lengths have a bounded step cap. Thus the exponent is
\(O(N^{\varepsilon/2}+\log(N+2))\) on legal queries and the
universal language belongs to \(\mathrm{NSUBEXP}\).
The assumption supplies circuits of size \(O(N^e)\) for one
fixed integer \(e\). Fixing a machine and \(n\)-bit advice fixes
both the corresponding slots and the headers in a circuit at
length \(N=O(n)\). The resulting circuit on the data bits has
size \(O(n^e)\). The exponent \(e\) is fixed by the universal
language before we choose the machine and advice.

Use the construction in Lemma~\ref{lem:witness} to obtain a
polynomial-space language \(H_*\) requiring circuit size greater
than \((n+1)^{e+2}\) at every sufficiently large length.
Lemma~\ref{lem:strategy-proof} gives a verifier with perfect
completeness, soundness \(1/3\), and polynomial-space honest
strategy bits.

\begin{samepage}
\paragraph{Padding the honest strategy.}
The padding and the deterministic test use three size scales.
\begin{center}
\begin{tabular}{@{}p{0.31\linewidth}p{0.59\linewidth}@{}}
\textbf{Scale} & \textbf{Role in the proof} \\
\hline
\(P_n=n^{\lceil\sqrt{J(n)}\rceil}\) &
The padded query length puts the honest strategy language in
\(\mathrm{NSUBEXP}\). \\
\(B_n=n^{\lceil J(n)^{2/3}\rceil}\) &
The size bound for the guessed strategy circuit on the original,
unpadded query slots. \\
\(n^{J(n)}\) &
At a bad length, every accepting witness table has circuit size
greater than this bound. This supplies hardness for the
deterministic test.
\end{tabular}
\end{center}
\end{samepage}

At instance length \(n\), the honest strategy queries have common
unpadded length \(Q(n)=\poly(n)\). Pad them to length \(P_n\). Use a
delimited unary header for \(n\), a length header for \(Q(n)\),
the \(Q(n)\)-bit query, and a zero suffix. Reject malformed
encodings and require the instance length inside the query to
agree with \(n\). Since \(Q(n)\) and the headers have polynomial
length and \(\lceil\sqrt{J(n)}\rceil\to\infty\), the padded
encoding exists for all queries at all sufficiently large \(n\).
Both outer headers are fixed at that \(n\).

To decide the padded language, reject instance lengths below two
and check the headers and the zero suffix in polynomial time in
the received length. The unary header bounds \(n\) by that length,
so computing \(Q(n)\) and \(J(n)\) takes polynomial time in the
received length too. Check the query length against \(Q(n)\).
Compute the prescribed padded length with saturation above the
received length and check equality. For a well-formed query the
polynomial-space strategy computation takes at most \(2^{O(n^d)}\) time for a
fixed \(d\), by the configuration bound used in
Lemma~\ref{lem:strategy-proof}. For every fixed \(\varepsilon>0\),
\[
 P_n^{\varepsilon/2}=n^{(\varepsilon/2)\lceil\sqrt{J(n)}\rceil}
 \ge n^d
\]
for all sufficiently large \(n\), since
\((\varepsilon/2)\lceil\sqrt{J(n)}\rceil\to\infty\). The wrapper
checks and strategy computation therefore give a time bound of
\(O(2^{N^\varepsilon})\) in the received length \(N\). This puts
the padded language in \(\mathrm{NSUBEXP}\).

Under the assumption, the padded language has circuits of size at
most \(P_n^{c_{\mathrm{pad}}}\) for some fixed
\(c_{\mathrm{pad}}>0\) and all sufficiently large lengths.
After fixing the headers and padding, the original query slots
have circuits of size at most
\[
 P_n^{c_{\mathrm{pad}}}=n^{c_{\mathrm{pad}}\lceil\sqrt{J(n)}\rceil}
   \le n^{\lceil J(n)^{2/3}\rceil}=B_n .
\]
To check the inequality including the ceilings, use
\(\lceil\sqrt J\rceil\le2\sqrt J\) for \(J\ge1\) and
\(J^{2/3}/\sqrt J=J^{1/6}\to\infty\). These circuits supply
the honest strategy for all inputs and prefixes of the given
length.

\paragraph{Using a hard witness at a bad length.}
With \(w_n\) in the advice slot, a fixed nondeterministic
machine first guesses exactly \(2^{2a(n)}\) bits and rejects
if the original verifier rejects this table for \(w_n\).
It then guesses a bounded-length description of a strategy
circuit of size at most \(B_n\) with \(Q(n)\) inputs. The
description uses \(O((Q(n)+B_n)\log(Q(n)+B_n+2))\) bits,
including padding. The machine checks the format, circuit
basis, size, and arity and rejects if any check fails.
For the instance \(y\) and this strategy circuit, construct the Boolean
acceptance circuit of the randomized verifier by unrolling its
polynomial-time computation and evaluating the strategy on each
successive prefix. This costs polynomial time in \(n,B_n\), and
the circuit size is at most \(S=n^{O(J(n)^{2/3})}\).
It has \(m_0=\poly(n)\) random input bits: the field, round
count, and random tape depend on the protocol for \(H_*\).
The guess is fixed before those bits are used.

Run Lemma~\ref{lem:hard-table-test} on the acceptance circuit
using the verified witness as \(f\) on \(\ell_0=2a(n)\) bits.
The fixed polynomial hardness threshold
\(P(\ell_0,m_0,S)\) is at most \(n^{O(J(n)^{2/3})}\), since
\(a(n)\le n\). For every fixed multiplier \(C\),
\(C J(n)^{2/3}<J(n)\) eventually, since the ratio is
\(C J(n)^{-1/3}\to0\). The hardness threshold is therefore
eventually less than \(n^{J(n)}\). Thus on every sufficiently
large bad length, any branch that reaches the deterministic
test has a verified table satisfying its hardness requirement.
If \(y\in H_*\), there is a branch with an accepting table for
\(w_n\) and the honest strategy circuit. Its acceptance circuit
accepts every random string, so the deterministic test accepts.
If \(y\notin H_*\), each valid strategy defines a prover that
sees only the past random choices, so its uniform acceptance
probability is at most \(1/3\). The deterministic test rejects
every such branch. This decides \(H_*\) at every sufficiently
large bad length.

\paragraph{Checking the cap on every branch.}
The witness guess and verification cost \(2^{O(a(n))}\).
The strategy guess, its checks, and the acceptance circuit
construction cost \(n^{O(J(n)^{2/3})}\). By
\eqref{eq:seed-test-time}, the deterministic test costs
\(2^{O(a(n)^2\log^2(n+2))}n^{O(J(n)^{2/3})}\).
All these bounds apply on every branch, since the guesses have
bounded lengths and the deterministic test's running time is
bounded by the input sizes. With \(J(n)\le\sqrt{\log n}\) and
\eqref{eq:slow-clock}, both \(a(n)^2\log^2(n+2)\) and
\(J(n)^{2/3}\log(n+2)\) are \(o(a(n)^6)\). Their sum,
including the other terms and fixed constants, therefore gives
a total branch time below \(2^{a(n)^6}\) for all sufficiently
large \(n\). At each sufficiently large bad length the capped
and uncapped decisions agree on every \(y\) with advice \(w_n\).
Fixing the machine and this advice in the universal circuit
gives an \(O(n^e)\)-size circuit for \(H_*\) at each such length.
This contradicts the lower bound \((n+1)^{e+2}\) on infinitely
many lengths.
\end{proof}

\subsection{Speedup and contradiction at the subexponential clock}

The subexponential proof uses the same local trace tests and
violation circuit as Lemma~\ref{lem:exponential-speedup}.
The table compares the two speedups. Each bound in the last row
holds on every branch for all sufficiently large \(n\).
\begin{center}
\begin{tabular}{@{}p{0.23\linewidth}p{0.33\linewidth}p{0.36\linewidth}@{}}
\textbf{Quantity} & \textbf{Exponential proof} &
\textbf{Subexponential proof} \\
\hline
Trace-test index width & \(\mu=n+O(\log n)\) &
\(m=a(n)+O(\log(n+2))\) \\
Time for the SAT call &
\(2^{\mu-\lfloor\sqrt{\mu}\rfloor}\poly(\mu)\)\newline
Theorem~\ref{thm:circuit-sat} &
\(2^{m-\lfloor m^{1/3}\rfloor}\)\newline
Lemma~\ref{lem:effective-cutoffs} at \(k=J(n)^3\) \\
Time per branch &
\(2^{n-\lfloor n^{1/3}\rfloor}\) &
\(2^{a(n)-\lfloor a(n)^{1/4}\rfloor}\)
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{thm:main-subexponential}]
Continue under the assumption \(\mathrm{NSUBEXP}\subseteq\NCone\).
We first give a speedup for every language in
\(\operatorname{NTIME}(2^{a(n)})\), then apply it to a language
that diagonalizes against the improved bound.

\paragraph{Obtaining and checking small traces.}
Fix a machine \(M\) deciding a language in
\(\operatorname{NTIME}(2^{a(n)})\).
Use Lemma~\ref{lem:local-trace} with horizon \(2^{a(n)+c_M}\),
where the fixed integer \(c_M\ge1\) covers the time bound on
every branch. Because \(a(n)\le n\), the witness address width
\(w\) and the test-index width \(m\) are both
\(a(n)+O(\log(n+2))\), with \(m\ge a(n)\). There are at most
\(2^{a(n)}\poly(n)\) test indices and witness bits, and each
test makes at most \(\poly(n)\) queries.
The verifier enumerates the tests and answers each query by
a sequential scan of the witness table. The resulting running
time is \(2^{O(a(n))}\), because \(\log(n+2)=o(a(n))\).
Put the original \(2^w\)-bit table at the beginning of a
\(2^{2a(n)}\)-bit witness and ignore the remaining bits.
If \(w>2a(n)\), reject. By \eqref{eq:slow-clock} this last
case occurs only at finitely many lengths. Apply
Lemma~\ref{lem:slow-witness} to the padded verifier. On a
sufficiently large yes-input, restrict the resulting witness
circuit by fixing the added high address bits to zero. The
restriction rule of Section~\ref{sec:conventions} gives an
accepting trace circuit on \(w\) address bits within the same
size bound, since \(n^{J(n)}\ge1\).

Guess a circuit on the \(w\) address bits of size at most
\(n^{J(n)}\), and check its encoding, arity, and size.
For each possible index \(i\), one deterministic computation
evaluates the local test with that guessed witness. The
computation takes time polynomial in \(n\) and the witness
circuit size, hence \(n^{O(J(n))}\). Unroll it as in
Lemma~\ref{lem:exponential-speedup} to construct a
bounded-fan-in circuit \(C(i)\) of size \(n^{O(J(n))}\) in
time \(n^{O(J(n))}\). It outputs one exactly at the indices
where a test fails.

The fixed gate-value language from
Lemma~\ref{lem:exponential-speedup} is in \(\mathrm P\) and
hence in \(\mathrm{NSUBEXP}\). The assumption gives it
polynomial-size, logarithmic-depth bounded-fan-in circuits.
For a fixed \(C\), the query has length \(n^{O(J(n))}\)
independent of \(i\) and the gate address \(g\). Fix the
description of \(C\) and the headers, leaving \(i,g\) as
the free inputs. This gives an honest helper with size
\(n^{O(J(n))}\) and depth \(O(J(n)\log n)\). The constants
can be chosen uniformly over the legal guesses at every
length for the fixed machine \(M\).

Guess a helper within these size and depth bounds and reject
illegal descriptions. Build the violation circuit
\eqref{eq:trace-violation}, fixing the node addresses in the
helper copies and using a balanced binary OR over the consistency
flags for all nodes and the reported output of \(C\). For each fixed \(i\),
if all consistency flags are zero, induction in the topological
order of \(C\) forces each helper bit to be the true gate value.
The reported output then equals \(C(i)\). Conversely, true helper
bits make every consistency flag zero. Thus the violation circuit
is unsatisfiable exactly when the helper is correct at every
index and the trace passes every test. An accepting trace and
an honest helper give an accepting branch on each sufficiently
large yes-input. No guess can pass on a no-input.

\paragraph{Matching the SAT promises and the time budget.}
Each consistency check uses a constant number of helper copies.
There are \(n^{O(J(n))}\) checks, so their total size is
\(n^{O(J(n))}\) and the balanced OR adds \(O(J(n)\log n)\)
depth. There are exactly \(m\) free input bits, and the
circuit has fan-in at most two. By \eqref{eq:slow-clock} and
\(m\ge a(n)\), for all sufficiently large \(n\) we have
\(\log n\le J(n)\log(a(n)+1)\le 2J(n)\log m\).
Thus the size is at most \(m^{c_1 J(n)^2}\) and the depth at
most \(c_2 J(n)^2\lceil\log m\rceil\), for fixed constants
\(c_1,c_2\). Eventually \(J(n)\ge\max(c_1,c_2,2)\), so
both promises hold at \(k=J(n)^3\). At these lengths
\(m\ge a(n)\ge H(k)\), as required by
Lemma~\ref{lem:effective-cutoffs}.

Run that SAT algorithm and accept the branch exactly when
the circuit is unsatisfiable. Its time bound is
\(2^{m-\lfloor m^{1/3}\rfloor}\), including parameter setup.
Since \(m=a(n)+O(\log(n+2))\) and \(m\ge a(n)\), this is
at most \(2^{a(n)-a(n)^{1/3}+O(\log(n+2))}\).
The guesses have bounded lengths, and the checks and
construction cost at most \(2^{O(J(n)\log n)}\) on every
branch. By \eqref{eq:slow-clock} and \(J(n)\le\sqrt{\log n}\),
\(J(n)\log n\) and \(\log(n+2)\) are both \(o(a(n)^{1/4})\).
Since \(a(n)^{1/3}/a(n)^{1/4}\to\infty\), each time
contribution is eventually at most \(t(n)/2\), where
\[
t(n)=2^{a(n)-\lfloor a(n)^{1/4}\rfloor}.
\]
Hence the whole computation fits in \(t(n)\) steps on every
branch for all sufficiently large \(n\).

\paragraph{A common machine model.}
Use a fixed interpreter for the guesses and construction,
encoding \(M\) and its bounds as binary data. Its polynomial
overhead in the setup time stays within \(n^{O(J(n))}\).
Run the fixed-tape SAT routine directly, using its own tapes
within the speedup machine. A common alphabet can encode the
symbols of the fixed routines with constant overhead, which
fits in the time comparison above. Thus all speedup machines
use one common tape count and alphabet, with at most two
successors per step. For each \(M\), the finite set of input
lengths before the speedup is guaranteed can be handled by
a finite table in the machine's control on the same model.

\paragraph{Delayed diagonalization at the new clock.}
Construct a diagonal machine \(D\) using the repeated enumeration
of the common model from Lemma~\ref{lem:exponential-diagonal}.
Use endpoints \(b_1=16\) and \(b_{i+1}=2^{2^{b_i^2}}\).
On a unary input of length \(b_i<n<b_{i+1}\), \(D\) simulates
one nondeterministically chosen branch of machine \(i\) on
\(1^{n+1}\) and accepts if that branch accepts within \(t(n+1)\)
steps. On input \(1^{b_{i+1}}\), it deterministically tests whether
any branch of machine \(i\) accepts \(1^{b_i+1}\) within
\(t(b_i+1)\) steps, and returns the complement of this answer.
It rejects nonunary inputs and lengths at most \(b_1\).
As in Lemma~\ref{lem:exponential-diagonal}, interval detection
uses arithmetic saturated at \(n+1\) and takes polynomial time.
To compute a cap at length \(j\le n+1\), compute \(a(j)\),
take its integer fourth root, and write the specified power of
two in binary. The cap has \(O(n+1)\) bits and all of this
setup takes polynomial time in \(n+1\).

\textit{Interior lengths.}
Put \(F(x)=x-\lfloor x^{1/4}\rfloor\) for nonnegative
integers \(x\). When \(x\) increases by one, the integer
fourth root increases by zero or one. Hence \(F\) is
nondecreasing and \(F(x+1)\le F(x)+1\). Even when the
clock exponent drops, \eqref{eq:slow-clock} gives
\[
 F(a(n+1))\le F(a(n)+1)\le F(a(n))+1,
 \qquad t(n+1)\le2t(n).
\]
The fixed-tape interpreter of Lemma~\ref{lem:exponential-diagonal}
uses polynomial time per simulated step. Including setup, this
gives a bound of \(\poly(n)(1+t(n+1))\) at an interior length.
Since \(\log(n+2)=o(a(n)^{1/4})\), the saving in \(t(n)\)
absorbs this polynomial factor, and the time is \(O(2^{a(n)})\).

\textit{Right endpoints.}
At \(n=b_{i+1}\), put \(s=t(b_i+1)\). Since \(a(b_i+1)\le b_i+1\),
\[
 s\le 2^{b_i+1}\le 2^{b_i^2}=\log n.
\]
Enumerate all \(2^s\le n\) binary histories of length \(s\).
Each history determines one capped path and all capped paths
are covered, because a step has at most two successors.
Initializing the simulation, testing for acceptance through
step \(s\), and resetting the visited cells take polynomial
time in \(n\) per history. Thus the entire endpoint computation
takes polynomial time in \(n\), which fits in \(O(2^{a(n)})\)
by the lower bound on \(a(n)\) in \eqref{eq:slow-clock}.
Consequently \(L(D)\in\operatorname{NTIME}(2^{a(n)})\), and
\(L(D)\in\mathrm{NSUBEXP}\).

\textit{Contradiction.}
The speedup supplies a decider for \(L(D)\) in the common
model that runs within \(t(n)\) on every branch at all
sufficiently large lengths. Choose an occurrence \(i\) of
this decider with \(b_i+1\) beyond its time threshold.
Write \(u_j\) for its acceptance bit on \(1^j\).
At each length used in this interval the cap covers all
branches, so capped acceptance equals \(u_j\). On each
interior length, \(D\) accepts exactly when some simulated
branch at the next length accepts. Agreement with \(D\)
gives \(u_j=u_{j+1}\) for \(b_i+1\le j<b_{i+1}\).
At the right endpoint agreement gives
\(u_{b_{i+1}}=1-u_{b_i+1}\).
These are the two incompatible relations of
\eqref{eq:diagonal-interval}, with endpoints \(b_i,b_{i+1}\).
\end{proof}

\end{document}